\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[letterpaper,hmargin=1.25in,top=1.1in,bottom=1.12in,headsep=18pt,footskip=30pt]{geometry}
\usepackage{microtype,needspace,etoolbox,xcolor}
\definecolor{linkblue}{rgb}{0.07,0.22,0.48}
\usepackage[colorlinks,allcolors=linkblue,pdfauthor={Dane Wachs},pdfkeywords={Mahler functions, S-numbers, Diophantine approximation, automatic numbers},pdftitle={Transcendental Mahler Values Are S-Numbers}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\C}{\mathbb C}
\newcommand{\A}{\overline{\mathbb Q}}\newcommand{\OK}{\mathcal O_K}
\newcommand{\ord}{\operatorname{ord}}\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\GL}{\operatorname{GL}}\newcommand{\lc}{\operatorname{lc}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\htp}{\operatorname{ht}}\newcommand{\diag}{\operatorname{diag}}
\newcommand{\house}{\mathcal H}

\newcommand{\id}{\mathrm I}
\patchcmd{\abstract}{\Small}{\small}{}{}

\makeatletter
\newcommand{\closingparagraph}{\widowpenalties 4 10000 10000 10000 0\relax}
\renewcommand\paragraph{\@startsection{paragraph}{4}%
  \z@{.75\baselineskip\@plus.25\baselineskip\@minus.1\baselineskip}{-.6em}{\normalfont\itshape}}
\def\@textbottom{\vskip\z@\@plus 4\baselineskip}\let\@texttop\relax
\makeatother
\pretocmd{\section}{\Needspace{5.5\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\pretocmd{\paragraph}{\Needspace{4\baselineskip}}{}{}
\AtBeginEnvironment{theorem}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{lemma}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proposition}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{corollary}{\Needspace{4\baselineskip}}
\AtBeginEnvironment{proof}{\Needspace{3\baselineskip}}
\title[Transcendental Mahler Values]{Transcendental Mahler Values Are $S$-Numbers}
\author{Dane Wachs}
\date{December 1, 2026. Revised December 17, 2026}
\begin{document}
\begin{abstract}
We prove that every transcendental value $\xi=f(\alpha)$ of a Mahler function at a nonzero algebraic point of the open unit disk satisfies $w_n(\xi)\le Cn$ for all $n\ge1$, with $C$ independent of $n$, so that $\xi$ is an $S$-number. This was conjectured by Adamczewski and Faverjon, who proved $w_n(\xi)\le Cn^\tau$ for a transcendence degree $\tau$ attached to $f$. We construct polynomials in one variable of degree $O(n)$, estimate their values at $\xi$ from above and below on the logarithmic scale, and conclude by a resultant argument. The upper bound comes from high-order vanishing along an algebraic orbit on which a suitable function is constantly equal to $\xi$. The main new step is the lower bound. We establish an exact exponential rate of decay along a fixed arithmetic progression using a measure of algebraic independence at a degree fixed for each auxiliary test. The coefficient $C$ is computable. In particular, every irrational real number whose digits in an integer base form an automatic sequence is an $S$-number, proving Becker's conjecture.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{sec:intro}
For an integer $q\ge2$, a $q$-Mahler function is a series $f\in\A[[z]]$ satisfying
$\sum_{i=0}^r a_i(z)f(z^{q^i})=0$, with $a_i\in\A[z]$ and $a_0a_r\ne0$.
A value in the open disk is the finite value of the meromorphic continuation of this germ. Write $H(P)$ for the maximum absolute value of the coefficients of $P$. For a transcendental number $\xi$, let $w_n(\xi)$ be the supremum of $w$ such that
$0<|P(\xi)|<H(P)^{-w}$ for infinitely many integer polynomials of degree at most $n$. The $S$-class is characterized by $0<\limsup_{n\to\infty}w_n(\xi)/n<\infty$.

For a transcendental $M$-value $\xi=f(\alpha)$, Adamczewski and Faverjon \cite[Theorem~2.3 and Corollary~5.2]{AF26} show that
\begin{equation}\label{eq:intro-compare}
 w_n(\xi)\le C_1n^\tau,
 \qquad
 \tau=\trdeg_{\A(z)}\A(z,f(z),f(z^q),f(z^{q^2}),\ldots).
\end{equation}
Their bound excludes $U$-numbers, and already gives an $S$-number when $\tau=1$. For $\tau>1$, it does not exclude $T$-numbers. Their Conjecture~5.1 asks for the $S$-number conclusion in every transcendental case. We prove this conjecture.

\begin{theorem}\label{th:main}
Let $f$ be a $q$-Mahler function and $\alpha\in\A$, $0<|\alpha|<1$, a point at which $f$ has a finite value. If $\xi=f(\alpha)$ is transcendental, there exists $C>0$ such that for every $n\ge1$ there exists $c_n>0$ with
\[
        |P(\xi)|\ge c_n H(P)^{-Cn}\qquad
        (0\ne P\in\Z[T],\quad\deg P\le n).
\]
In particular $\xi$ is an $S$-number.
\end{theorem}

In the exponent of $H(P)$, one coefficient $C$ serves all degrees $n$, while the prefactor $c_n$ may depend on $n$. The bound \eqref{eq:intro-compare} is proved in \cite{AF26} by elimination theory, following Nesterenko, Becker and Nishioka. Here the linear dependence on $n$ comes from a resultant in one variable. The measure of algebraic independence enters at a degree fixed for each auxiliary test. This degree may depend on $n$, but is independent of the orbit index, the truncation depth and the width of the band in the proof. For example, let $\xi_b=\sum_{0\le i<j}b^{-(2^j-2^i)}$, where $b\ge2$ is an integer. Its generating function has $\tau=2$, so \eqref{eq:intro-compare} gives $w_n(\xi_b)\le C_bn^2$. Proposition~\ref{prop:irr} gives a direct proof that $w_n(\xi_b)\le8n$ for every $n\ge1$. The next subsection outlines the argument.

\subsection{Outline of the proof}\label{sec:mechanism}
\paragraph{The value as a constant along an orbit.}
After the reductions of Section~\ref{sec:data}, which replace $\alpha$ by a point of its orbit at which the system is regular, we have a vector $F$ of power series with $F(z)=A(z)F(z^q)$, an integer $e\ge1$, an algebraic number $x_0$ with $0<|x_0|<1$, and a row $v_0$ with algebraic entries such that $\xi=v_0F(x_0^e)$. Put $x_k=x_0^{q^k}$ and $v_{k+1}=v_kA(x_k^e)$. As usual in Mahler's method, iterating the functional equation gives
\begin{equation}\label{eq:intro-row}
 \xi=v_kF(x_k^e)\qquad(k\ge0).
\end{equation}
We read this as follows. The expression $vF(x^e)$ is a linear form in the entries of a row $v$ of variables, with power series in $x$ as coefficients, and it takes the value $\xi$ at every point of the orbit $(x_k,v_k)$ of the rational map $(x,v)\mapsto(x^q,vA(x^e))$. The points $x_k$ tend to $0$, with $|x_k|=\exp(-\gamma q^k)$ and $\gamma=-\log|x_0|$. The entries of $v_k$ lie in a fixed number field $K$ and have logarithmic height $O(q^k)$.

In the rest of this outline the index $k$ is restricted to an arithmetic progression $\mathcal P=b+a\mathbb N_0$, which is fixed once and for all and does not depend on any of the choices made below. Statements for large $k$, and limits as $k\to\infty$, refer to $k\in\mathcal P$. The reason for this restriction is given at the end of the outline.

\paragraph{Auxiliary polynomials in one variable.}
Let $W$ be the Zariski closure of the set of points $(x_k,v_k)$ with $k\in\mathcal P$. Fix an integer $d\ge2$ and let $m$ be a large integer. By linear algebra we find polynomials $P_0,\ldots,P_{d-1}$ in $(x,v)$ over $K$, of degree $m+O(1)$ in $x$ and $O(1)$ in $v$, not all vanishing on $W$, such that the function
\[
 \sum_{j<d}P_j(x,v)\,\bigl(vF(x^e)\bigr)^j
\]
vanishes on $W$ to order at least $N=\lfloor dm/2\rfloor$ along $x=0$. The precise meaning is given in the proof of Proposition~\ref{prop:aux}, and the constants in $O(1)$ depend only on $d$. The dimension of $W$ enters this construction only through the Hilbert function of $W$, and only through the fact that its values at $l$ and at $l+d$ have a ratio which tends to one as $l\to\infty$ (Lemma~\ref{lem:module}). Evaluating at the orbit and using \eqref{eq:intro-row}, we obtain polynomials in one variable,
\begin{equation}\label{eq:intro-aux}
 Q_k(T)=\sum_{j<d}P_j(x_k,v_k)\,T^j\in K[T],\qquad
 Q_k(\xi)=\sum_{j<d}P_j(x_k,v_k)\bigl(v_kF(x_k^e)\bigr)^j .
\end{equation}
For large $k\in\mathcal P$ they are nonzero, of degree less than $d$, with coefficients of logarithmic height at most $b_1mq^k$, where $b_1$ does not depend on $d$, and
\[
 0<|Q_k(\xi)|\le\exp\bigl(-\tfrac13\gamma dm\,q^k+O(1)\bigr).
\]
So the rate of decay of $Q_k(\xi)$ exceeds the rate of growth of the heights by a factor proportional to $d$. The difference from the usual form of the method is this. Evaluating at $\alpha^{q^k}$ a polynomial in $z$ and in the functions of the system gives polynomials in all the values $f_i(\alpha)$, and a statement about a single value then requires elimination. Here the auxiliary function is evaluated along the orbit of the rows $v_k$, and its values are polynomials in $\xi$ alone. (In the general case the orbit also carries a matrix $U_k$, introduced below, and the $P_j$ depend on it as well.)

\paragraph{From two-sided values to a linear exponent.}
Suppose that the size of $Q_k(\xi)$ is known exactly on the logarithmic scale, that is,
\begin{equation}\label{eq:intro-two}
 |Q_k(\xi)|=\exp\bigl(-\lambda q^k+o(q^k)\bigr)
\end{equation}
as $k\to\infty$ in $\mathcal P$, for some real number $\lambda$, which is then at least $\gamma dm/3$. Let $P$ be an irreducible polynomial of degree $s$ with coefficients in the ring of integers of $K$, all of whose conjugates have height at most $H$. Take $d=A_*s$, where the integer $A_*$ is fixed once and for all and so large that $\lambda\ge4[K:\Q]\,s\,b_1m$, and choose $k\in\mathcal P$ with
\begin{equation}\label{eq:intro-scale}
 q^k\asymp\frac d\lambda\log H .
\end{equation}
Such a $k$ exists when $H$ is large, because $q^k$ is multiplied by the fixed number $q^a$ from one element of $\mathcal P$ to the next. This is how $q^a$ enters the final constant.
If $P$ does not divide $Q_k$, then the resultant of $P$ and $Q_k$ is, after clearing denominators, a nonzero algebraic integer, and the upper bound contained in \eqref{eq:intro-two} gives $|P(\xi)|\gg H^{-c_1d}$. If $P$ divides $Q_k$, the lower bound contained in \eqref{eq:intro-two} gives $|P(\xi)|\gg H^{-c_2d}$. Here $c_1$ and $c_2$ do not depend on $s$. The unknown number $\lambda$ has cancelled, because the scale \eqref{eq:intro-scale} was chosen in terms of it; the price is that the implied constants depend on $s$ in a way that we do not control. Since $d=A_*s$, the exponent is linear in $s$, and Theorem~\ref{th:main} follows by factoring a given polynomial over $K$. This step is Proposition~\ref{prop:res}. It is not new in kind: Amou's Lemma~2 \cite{Amou} turns a sequence of polynomials with an exact rate of this type into a bound for $w_s(\xi)$, and it can be used instead, as we show at the end of Section~\ref{sec:transfer}.

\paragraph{The lower bound in the regular case.}
Everything therefore rests on \eqref{eq:intro-two}. Suppose first that the rows $v_k$ are the values $v(x_k)$ of a row $v(x)$ of functions analytic at $0$. This happens, for example, when $e=1$ and $A(0)$ is the identity matrix: then $M(x)=\prod_{i\ge0}A(x^{q^i})$ converges near $0$, and $v(x)=v_0M(x_0)M(x)^{-1}$. In this case
\[
 Q_k(\xi)=h(x_k),\qquad h(x)=\sum_{j<d}P_j(x,v(x))\,\xi^j,
\]
where $h$ is analytic at $0$ and not identically zero. If $\nu$ is its order of vanishing at $0$, then $|Q_k(\xi)|\asymp|x_k|^\nu$, which is \eqref{eq:intro-two} with $\lambda=\gamma\nu$. No upper bound for $\nu$ in terms of $d$ and $m$ is needed, so this argument uses no zero estimate. For example, the Baum--Sweet series satisfies $X(z)=zX(z^2)+X(z^4)$, and two iterations give, for $F=(X(z),X(z^2))^t$,
\[
 F(z)=A(z)F(z^4),\qquad A(z)=\begin{pmatrix}1+z^3&z\\z^2&1\end{pmatrix},
\]
where $A(0)$ is the identity matrix. Here the argument gives $w_n(X(1/\beta))\le16n$ for every integer $\beta\ge2$ (Proposition~\ref{prop:bs}). A variant treats the systems for which $A$ is analytic at $0$, the matrix $A(0)$ is invertible, and the eigenvalues of $A(0)$ are positive numbers multiplied by roots of unity (Proposition~\ref{prop:pos}).

\paragraph{The lower bound in general.}
In general the rows $v_k$ are not the values of an analytic function. By a theorem of Faverjon and Roques \cite{FR} there is a factorization
\[
 A(x^e)=G(x)B(x)G(x^q)^{-1},
\]
in which $G$ is an invertible matrix of convergent Laurent series and $B$ is block upper triangular, with constant invertible diagonal blocks and with polynomials in $x^{-1}$ above them (Lemma~\ref{lem:tri}). Consequently
\[
 v_k=c\,U_kG(x_k)^{-1},\qquad U_k=B(x_0)B(x_1)\cdots B(x_{k-1}),\qquad c=v_0G(x_0).
\]
We adjoin the entries of $U_k$ to the coordinates of the orbit, which becomes the orbit of $(x,v,U)\mapsto(x^q,vA(x^e),UB(x))$, and the $P_j$ are polynomials in $(x,v,U)$. The row $c$ is transcendental in general, and we put $\eta=(\xi,c)$. Replace $G^{-1}$ by a truncation of its Laurent series and expand the last $M$ factors of $U_k$. Up to a negligible error, $Q_k(\xi)$ becomes a finite sum
\[
 \sum_\lambda x_k^{\lambda}\,C_\lambda(U_{k-M},\eta)
\]
with polynomials $C_\lambda$ over $K$ and exponents $\lambda\in q^{-M}\Z$, where $x_k^\lambda$ denotes a power of $x_{k-M}$. The exponents lie in a fixed well-ordered set, which has accumulation points from the left, and terms that are individually very large can cancel. For instance, if $B(x)=\id+(x^{-q}-x^{-1})E_{12}$ with the matrix unit $E_{12}$, then
\[
 (U_k)_{12}=\sum_{j<k}\bigl(x_{j+1}^{-1}-x_j^{-1}\bigr)=x_k^{-1}-x_0^{-1}.
\]
This $B$ equals $H(x)H(x^q)^{-1}$ with $H(x)=\id-x^{-1}E_{12}$, so a change of gauge turns it into the identity matrix, and we use it only because the cancellation is explicit. The proof of Theorem~\ref{th:cut} uses no property of $B$ beyond the shape described above, and so it has to allow for cancellations of this kind. The matrix $B=\id+x^{-1}E_{12}$, on the other hand, cannot be made constant by a change of gauge. Appendix~\ref{app:irregular} carries out the whole argument by hand for a system with this $B$. There the lower bound comes from a comparison of Puiseux expansions, and the result is $w_n(\xi)\le4qn$ for the numbers $\xi=\sum_{0\le i<j}b^{-(q^j-q^i)}$ with integers $q,b\ge2$ (Proposition~\ref{prop:irr}), for which $\tau=2$ in \eqref{eq:intro-compare}.

Theorem~\ref{th:cut} asserts that the limit of $-q^{-k}\log|r_k|$ along $\mathcal P$ nevertheless exists for every expression $r_k=R(x_k,v_k,U_k,\eta)$, with $R$ a polynomial over $K$, that is nonzero for all large $k\in\mathcal P$. Applied to $Q_k(\xi)$, this is \eqref{eq:intro-two}. The proof occupies Section~\ref{sec:cut}, and its main step is the following. Let $\lambda_*$ be the infimum of the numbers $h$ for which the partial sum over the exponents $\lambda<h$ is nonzero for large $k$; this partial sum does not depend on $M$ when $M$ is large. For $\epsilon>0$ consider the \emph{band} formed by the terms with $\lambda_*-\epsilon<\lambda\le\lambda_*$. The terms below the band sum to zero. The band is a power of $x_k$ times the value $P(\eta)$ of a polynomial $P$ whose degree is bounded independently of $M$ and $\epsilon$, and whose coefficients are polynomials of degree at most $\epsilon q^M$ in $x_{k-M}$ and of bounded degree in the entries of $U_{k-M}$. These numbers have logarithmic height $O(q^{k-M})$, so the coefficients of $P$ have logarithmic height at most
\begin{equation}\label{eq:intro-band}
 C(\epsilon+q^{-M})\,q^k+O_M(1),
\end{equation}
with $C$ independent of $\epsilon$ and $M$. Now the coordinates of $\eta$ are linear combinations, with coefficients in $K$, of values of Mahler functions at a regular point. For such values there is a measure of algebraic independence which, at a fixed degree, is linear in the logarithmic height: this is Theorem~\ref{th:fd}, a consequence of \cite[Theorem~1.1]{AF25}. It gives
\[
 \log|P(\eta)|\ge-C'(\epsilon+q^{-M})\,q^k-O_M(1),
\]
where $C'$ does not depend on $\epsilon$ or $M$, because the degree of $P$ does not. Hence the band has absolute value $|x_k|^{\lambda_*}$ up to a factor $\exp(O(\epsilon+q^{-M})q^k)$. The sum of the terms above the band is smaller than this by a factor $\exp(-\delta q^k)$, with $\delta>0$ independent of $\epsilon$ and $M$, once $\epsilon$ is small and $M$ is large. Letting $k\to\infty$, and then $M\to\infty$ and $\epsilon\to0$, we find that the rate is $\gamma\lambda_*$.

\paragraph{The progression.}
It remains to explain the restriction to $\mathcal P$. A polynomial expression in the orbit may vanish for some indices $k$ and not for others, and the argument above needs each partial sum to be either always zero or eventually nonzero. Lemma~\ref{lem:period} provides integers $a\ge1$ and $b\ge0$ such that this alternative holds along $\mathcal P=b+a\mathbb N_0$ for every polynomial in the coordinates of the orbit. Its proof uses $p$-adic interpolation of the orbit at a prime of good reduction, following Ghioca and Xie \cite{GX}.

\subsection{Effectivity and the other results}
The coefficient $C$ can be computed from finite data, although no good numerical size is claimed. An algebraic number is specified by its minimal polynomial and an isolating disk for the chosen root, and a number field $K_0\subset\C$ by a primitive element specified in this way.

\begin{theorem}\label{th:eff}
There is an algorithm with the following input and output. The input consists of
\begin{enumerate}
\item[\textup{(a)}] an integer $q\ge2$ and a number field $K_0\subset\C$;
\item[\textup{(b)}] either a matrix $A\in\GL_r(K_0(z))$ and a row $u\in K_0(z)^{1\times r}$, standing for the system $F(z)=A(z)F(z^q)$ and the function $uF$, or polynomials $a_0,\ldots,a_r\in K_0[z]$ with $a_0a_r\ne0$, standing for the equation $\sum_{i=0}^ra_i(z)f(z^{q^i})=0$ and the function $f$;
\item[\textup{(c)}] a point $\alpha\in K_0$ with $0<|\alpha|<1$;
\item[\textup{(d)}] the initial Taylor coefficients, in $K_0$, of a power series solution $F$ or $f$, in the finite number fixed in Section~\ref{sec:data} and subject to the finitely many consistency equations stated there. They determine the solution.
\end{enumerate}
It is promised that the selected function has a finite value $\xi$ at $\alpha$, in the sense above, and that $\xi$ is transcendental. The algorithm returns a positive integer $C$ such that for every $n\ge1$ there exists $c_n>0$ with
\[
        |P(\xi)|\ge c_n H(P)^{-Cn}\qquad
        (0\ne P\in\Z[T],\quad\deg P\le n).
\]
It also returns integers $a\ge1$ and $b\ge0$ such that the progression $b+a\mathbb N_0$ has the properties stated in Lemma~\ref{lem:period} for the algebraic orbit constructed from the input in Section~\ref{sec:data}.
\end{theorem}

The algorithm does not test the two promises. It computes $C$, the modulus $a$ and the entrance index $b$. It does not compute the prefactors $c_n$, the last zero of a test that survives on the progression, or a modulus of convergence for the rates of Section~\ref{sec:cut}; no running-time bound is claimed. The value of $C$ is given by \eqref{eq:C}. Section~\ref{sec:worked} carries out the algorithm for the Baum--Sweet number at $\alpha=1/2$, obtaining $C=16\,911\,433\,730$, whereas Proposition~\ref{prop:bs} gives the smaller bound $w_n\le16n$ in that case. This is a computability statement, not a bound optimized for size.

Theorem~\ref{th:cut} gives a logarithmic limit for each eventually nonzero algebraic-coefficient test on the computed progression. Theorem~\ref{th:rate} further decides whether a given test vanishes identically there and, if not, computes its rate in $\Z[1/q]$ exactly. It uses, in addition, the algorithm of Adamczewski and Faverjon for linear relations between values of Mahler functions \cite[Algorithme~1.2]{AF18}. No modulus of rate convergence is computed.

\subsection{Relation to the literature and organization}
Theorem~\ref{th:main} is Conjecture~5.1 of Adamczewski and Faverjon \cite{AF26}. Their Theorems~2.1 and~2.3 give the linear bound in the respective regular-system and arbitrary-value settings when the relevant transcendence degree is one. In Theorem~2.1 the degree is $t=\trdeg_{\A(z)}\A(z,f_1,\ldots,f_m)$ for a regular system. In Theorem~2.3 it is $\tau$ for the whole field generated by all forward iterates; the condition $\tau=1$ is not a condition on the single function alone. The fixed-degree arithmetic inequality used here is Theorem~\ref{th:fd}, a consequence of Adamczewski--Faverjon \cite[Theorem~1.1, case $(M_q)$]{AF25}, and an independent proof from the published intersection estimates appears in Appendix~\ref{app:fdproof}. Galochkin treated first-order fractional-linear equations \cite{Gal}, and Amou refined the corresponding transcendence measure \cite[Theorem~1]{Amou}.

The external ingredients are as follows. Nesterenko's projective intersection inequalities \cite{N85,N87}, as formulated by Becker \cite{Becker91}, supply the independent fixed-degree proof. The first Puiseux gauge of Faverjon--Roques \cite[Theorem~18 and (17)]{FR} gives the triangular orbit form. Good reduction and $p$-adic interpolation of iterates, using Poonen \cite[Theorem~1]{Poonen} and a finiteness theorem for unit equations \cite[Theorem~1.1]{ESS}, produce one computable progression for all polynomial tests. The corresponding dynamical Mordell--Lang result of Ghioca--Xie \cite[Theorem~1.2]{GX} is a precedent, not an input to the algorithmic proof here. Filtered ranks use the module structure theorem over $K[x]$ and the Hilbert polynomial theorem \cite{Stacks}. The transfer uses resultants and the product formula, with Amou's Lemma~2 \cite{Amou} providing an alternative. Faverjon--Poulet \cite[Theorem~2 and Algorithm~1]{FP} gives an alternative normalization algorithm. For formal support and its predecessors see Faverjon--Roques \cite[Theorem~17]{FRH}; for the high-contact idea see Adamczewski--Faverjon \cite[Lemma~14]{AF23}.

The paper is organized as follows. Section~\ref{app:fd} states the measure of algebraic independence at a fixed degree. Section~\ref{sec:data} reduces an arbitrary finite value to a value at a regular point and brings the system to triangular form. Section~\ref{sec:zero} constructs the progression $\mathcal P$. Section~\ref{sec:cut} proves Theorem~\ref{th:cut} on the size of polynomial expressions along the orbit and shows how the rate is computed. Section~\ref{sec:contact} constructs the polynomials $Q_k$. Section~\ref{sec:transfer} contains the resultant argument and the proofs of Theorems~\ref{th:main} and~\ref{th:eff}. Section~\ref{sec:consequences} gives the application to automatic numbers and a worked example of the algorithm. Appendix~\ref{app:restricted} treats directly the two regular cases described in Section~\ref{sec:mechanism} and an irregular example. Appendix~\ref{app:fdproof} proves Theorem~\ref{th:fd} from the published intersection inequalities of Nesterenko, independently of \cite{AF25}.

Becker proposed the automatic-number classification in correspondence with Shallit. Adamczewski and Bugeaud record the conjecture and establish the $S$-or-$T$ alternative \cite[Conjecture~4.1 and Theorem~4.2]{AB11}. Theorem~\ref{th:main} and the automatic transcendence theorem \cite[Theorem~2]{AB} give Corollary~\ref{cor:auto}: every irrational real number whose digits in an integer base form an automatic sequence is an $S$-number.

\section{Arithmetic estimates at Mahler points}\label{app:fd}
\begin{theorem}\label{th:fd}
Let $F=(f_1,\ldots,f_n)^t$ consist of algebraic-coefficient power series satisfying a rational invertible Mahler system over $\A$ at base $q$. Let $\alpha\in\A$, $0<|\alpha|<1$, be a regular point, meaning that the transition and its inverse have no poles at any point of its forward orbit. For each $L\ge1$ there are $A_L,B_L$ such that
\[
 \log |P(F(\alpha))|\ge-A_L\log H(P)-B_L
\]
for every $P\in\Z[T_1,\ldots,T_n]$ of total degree $\le L$ with nonzero value.
\end{theorem}
Adamczewski--Faverjon \cite[Theorem~1.1, case $(M_q)$]{AF25} give $C_1(d)H(P)^{-C_2 d^t}$ at a regular point of such a system, where $t=\trdeg_{\A(z)}\A(z,F)$ is the transcendence degree of the functions of the system. At a fixed cap $L$, take the minimum of $C_1(d)$ over $1\le d\le L$ and use $d^t\le L^t$. Their Theorem~1.3 also applies since all components are same-base Mahler functions finite at $\alpha$. See also \cite[Theorem~2.1]{AF26}.

Appendix~\ref{app:fdproof} gives an independent proof of Theorem~\ref{th:fd}. It is a derivation from the published projective intersection inequalities of Nesterenko \cite{N85,N87}, used with Becker's formulation \cite{Becker91}, and it has four steps: the intersection inequalities, with their sources and normalization; the transport of a single auxiliary form along the orbit; an induction on the rank; and a final cut by the given polynomial. No upper bound for a functional multiplicity enters. The same argument gives Nishioka's equality $t_\alpha=t$ between the transcendence degree of the values at a regular point and that of the functions \cite[Theorem~1]{AF23}.

Theorem~\ref{th:fd} is the arithmetic input at fixed degree for the rest of the paper. It is applied in the proof of Lemma~\ref{lem:ar}, to a direct sum of systems, and it enters Sections~\ref{sec:cut} and~\ref{sec:transfer} through the inequality \eqref{eq:fd} obtained there. Three points about the statement matter for that use. Algebraic relations are allowed, both among the functions $f_1,\ldots,f_n$ and among their values at $\alpha$, and the system may be coupled. The degree cap $L$ is fixed before the height $H(P)$ tends to infinity. The constants $A_L$ and $B_L$ may depend on $L$, as well as on the system and the point, and they are not computed here.

\section{Reduction and local normalization}\label{sec:data}
We use the backward orientation $F(z)=A(z)F(z^q)$, $A\in\GL_r(\A(z))$. The scalar companion vector $(f(z),\ldots,f(z^{q^{r-1}}))^t$ has this form by the two nonzero end coefficients.

\paragraph{Finite Taylor data.}
Let $d\in\A[z]$ be the monic least common denominator of the entries of $A$, and write the system in the cleared form
\[
 d(z)F(z)=N(z)F(z^q),\qquad N=dA\in\A[z]^{r\times r}.
\]
Put $t=\ord_0d$ and let $h$ be the least integer with $h>t/(q-1)$. In this paragraph subscripts denote Taylor coefficients. For $j\ge h$ the coefficient of $z^{j+t}$ in the cleared form reads
\[
 d_tF_j=\sum_{m\ge0}N_{j+t-qm}F_m-\sum_{i>t}d_iF_{j+t-i},\qquad d_t\ne0 .
\]
Every index on the right is smaller than $j$, since $qm\le j+t$ and $j>t/(q-1)$ give $m<j$. The coefficients of $z^n$ with $n<h+t$ involve only $F_0,\ldots,F_{h-1}$, since $(h+t)/q<h$. Consequently a power series solution is the same thing as an initial segment $F_0,\ldots,F_{h-1}$ satisfying these finitely many linear equations, and the recursion constructs every later coefficient in the field generated by the initial segment and the coefficients of the system. For the scalar equation put $t=\ord_0a_0$ and use the coefficient of $z^{j+t}$. It isolates $([z^t]a_0)f_j$, and the other terms involve $f_m$ with $m<j$ for the same reason. This determines $f$, and hence its companion vector, from $f_0,\ldots,f_{h-1}$. These initial segments are the data~(d) of Theorem~\ref{th:eff}. In particular a finite number field contains all Taylor coefficients.

Fix the complex embedding. Let $\|\cdot\|$ denote the maximum absolute row sum of a matrix and the maximum modulus of the entries of a vector. Choose rational numbers
\[
 L_F\ge1+|d_t|^{-1}\Bigl(\sum_n\|N_n\|+\sum_{i>t}|d_i|\Bigr),\qquad
 M_F\ge\max_{j<h}\|F_j\|L_F^{-j}.
\]
Induction on the recursion gives $\|F_j\|\le M_FL_F^j$ for all $j$, because every coefficient on the right has index below $j$ and $L_F\ge1$. Hence the germ converges for $|z|<1/L_F$, with
\[
 \sum_{j\ge J}\|F_j\|\,|z|^j\le M_F\frac{(L_F|z|)^J}{1-L_F|z|},
\]
and iterating the rational identity extends it meromorphically throughout the disk. The radius and these tail bounds are computable from the finite data. The same recursion and majorant apply to every cleared system that occurs below.

\begin{lemma}[Finite jets]\label{lem:jet}
If $u\in\A(z)^{1\times r}$ and $u(z)F(z)$ is finite at $\alpha$, its value is $v_0F_0(\beta)$ for an algebraic constant row and a power-series system regular on the whole orbit of $\beta=\alpha^{q^J}$. Here regularity means that the transition and its inverse are defined there. The integer $J$, the row $v_0$, the system and the finite Taylor data of its solution $F_0$ are computable from the input of Theorem~\ref{th:eff}.
\end{lemma}
\begin{proof}
Choose $J$ so that $|\beta|<1/L_F$ and $|\beta|$ is smaller than the modulus of every nonzero pole of the entries of $A$ and of $A^{-1}$. A lower bound for the nonzero roots of the denominators reduces this choice to finitely many certified strict inequalities. The moduli decrease along the orbit, so the whole orbit of $\beta$ is in the disk of convergence and avoids all entry poles of $A,A^{-1}$. Write the iterated rational row as $r(z)=u(z)\prod_{i=0}^{J-1}A(z^{q^i})$, in increasing order. Let $h_0$ be the maximum pole order of its entries at $\alpha$, or zero if it is holomorphic. In the local coordinate $w=z-\alpha$ the desired value equals
\[
 \sum_{j=0}^{h_0} ([w^{-j}]r(\alpha+w))\,[w^j]F((\alpha+w)^{q^J}).
\]
Taylor expansion at $\beta$ involves only derivatives through order $h_0$, with algebraic multipliers. At $\beta\ne0$ ordinary derivatives and the Euler jets $\mathcal D^jF$, $\mathcal D=z\,d/dz$, are related by an invertible triangular matrix over $\A$. For the column of these jets the transition has block $(j,i)$ equal to
$\binom ji q^i\mathcal D^{j-i}A$ for $0\le i\le j$. The diagonal blocks are $q^j A$. Hence the inverse transition is a polynomial in the entries of $A^{-1}$ and of the matrices $\mathcal D^iA$, and its poles are among those of $A$ and $A^{-1}$. Both regularity and analyticity of the solution on the shifted orbit follow. This takes the constant term of a meromorphic identity before evaluating any singular factors. Finiteness of the value is used at this one point, to identify the value with that constant term.

The computation is exact. The row $r$, its Laurent coefficients at $\alpha$ and the multipliers lie in $K_0$, and they give $v_0$. The jet $\mathcal D^jF$ has Taylor coefficients $n^jF_n$, so the finite Taylor data of the jet system, in its own cleared form, are obtained from those of $F$.
\end{proof}

Rename the resulting data $F,A,v_0$. We may move the base point finitely many more steps, multiplying the row by the corresponding rational factors. All such moves precede the choice of any approximation degree.

\begin{lemma}[Ramified triangular orbit]\label{lem:tri}
There are $e\ge1$, an algebraic $x_0$ in the open punctured disk, a number field $K\subset\C$, and a convergent invertible Laurent germ $G$ over $K$ such that, with $x_k=x_0^{q^k}$,
\begin{align}
 A(x^e)&=G(x)B(x)G(x^q)^{-1},\qquad B\in\GL_r(K[x^{-1}]),\label{eq:gauge}\\
 U_0&=\id,\quad U_{k+1}=U_k B(x_k),\quad v_{k+1}=v_k A(x_k^e),\nonumber\\
 v_k&=c U_kG(x_k)^{-1},\qquad c=v_0G(x_0),\qquad
 \xi=v_kF(x_k^e).\label{eq:row}
\end{align}
The matrix $B$ is block upper triangular with constant invertible diagonal blocks. Negative powers occur only above the block diagonal. The integer $e$, the matrix $B$, the field $K$, the point $x_0$, the updated row $v_0$, the Laurent coefficients of $G$ to any order together with a geometric majorant, and a radius $\rho_G\ge|x_0|$ such that $G$ and $G^{-1}$ are holomorphic for $0<|x|\le\rho_G$, are computable.
\end{lemma}
\begin{proof}
Apply Faverjon--Roques \cite[Theorem~18 and (17), arXiv:2512.10661v1]{FR} to the forward matrix $A^{-1}$. In their notation $A_{\rm fwd}=\phi_q(F_1)\Theta F_1^{-1}$, where $\phi_q$ substitutes $z^q$ for $z$. Here $F_1$ is Puiseux and $\Theta$ is block upper triangular with constant invertible diagonal blocks and entries polynomial in nonpositive rational powers. Take one common ramification for these finitely many entries and the Puiseux gauge. With the variable $x$, the first identity in (17) becomes $G(x)=A(x^e)G(x^q)\Theta(x)$ and $B=\Theta^{-1}$. Inverting the block diagonal and using the finite nilpotent geometric expansion gives the asserted shape. Only this first gauge is used.

The existence theorem does not by itself provide the data. We find them by a search with a finite certificate. With column vectorization the identity $G(x)=A(x^e)G(x^q)\Theta(x)$ becomes $g(x)=(\Theta(x)^t\otimes A(x^e))\,g(x^q)$. For an integer $s_0\ge0$ the matrix $\widetilde G=x^{s_0}G$ satisfies, in the same backward orientation, the system with the invertible rational matrix $x^{s_0(1-q)}\,\Theta(x)^t\otimes A(x^e)$. If $s_0$ is at least the pole order of $G$, then $\widetilde G$ is a power series solution of this system, and the paragraph on finite Taylor data applies to its cleared form. Enumerate all tuples formed by an integer $e\ge1$, a block upper triangular matrix $\Theta\in\GL_r(\A[x^{-1}])$ with constant invertible diagonal blocks, an integer $s_0\ge0$, and an initial segment of algebraic vectors of the length required by that cleared form. Reject a tuple whose initial segment violates one of the finitely many consistency equations. For every other tuple the recursion defines a convergent power series $\widetilde G$ for which the identity holds exactly. Compute the Taylor coefficients of $\det\widetilde G$ one after another, interleaving these computations over all tuples, and accept the first tuple for which a nonzero coefficient appears. For an accepted tuple, $G=x^{-s_0}\widetilde G$ is an invertible convergent Laurent germ satisfying \eqref{eq:gauge} with $B=\Theta^{-1}$, so it has every property required above. The tuple given by the existence theorem is accepted after finitely many steps. Hence the search halts, possibly at another tuple, and any accepted tuple serves. The initial segment and the coefficients of $A$ and $\Theta$ generate the coefficient field of $G$. The algorithm of Faverjon and Poulet \cite[Theorem~2 and Algorithm~1]{FP} computes a matrix $\Theta$ and truncations of a gauge directly. It is an alternative to this search, and nothing here depends on it.

Next compute a punctured disk on which $G$ and $G^{-1}$ exist. Let $\|\widetilde G_j\|\le M_GL_G^j$ be the majorant of the recursion and put $\rho_1=1/(2L_G)$. On $|x|\le\rho_1$ the entries of $\widetilde G$ have modulus at most $2M_G$. So $\delta=\det\widetilde G$ satisfies $|\delta|\le M_\delta=r!\,(2M_G)^r$ there, and Cauchy's inequalities bound its coefficients by $|\delta_j|\le M_\delta\rho_1^{-j}$. Let $\delta_\nu$ be the first nonzero coefficient, which the search has found. Choose a rational $\rho_G\le\rho_1/2$ with $4M_\delta\rho_1^{-\nu-1}\rho_G\le|\delta_\nu|$. For $0<|x|\le\rho_G$ the tail $\sum_{j>\nu}\delta_jx^{j-\nu}$ has modulus at most $2M_\delta\rho_1^{-\nu-1}|x|\le|\delta_\nu|/2$, and so $|\delta(x)|\ge|\delta_\nu|\,|x|^\nu/2>0$. Therefore $G=x^{-s_0}\widetilde G$ and $G^{-1}=x^{s_0}\operatorname{adj}(\widetilde G)/\delta$ are holomorphic on $0<|x|\le\rho_G$, and the pole order of $G^{-1}$ at zero is at most $h_G=\max(0,\nu-s_0)$.

Choose one $e$-th root of the shifted point, given by an isolating disk, and advance on its $q$-orbit to a point $x_0$ with $|x_0|\le\rho_G$, updating the initial rational row by the corresponding factors of $A$, which are regular by Lemma~\ref{lem:jet}. All germs and inverses are then defined along the orbit of $x_0$. Iteration gives \eqref{eq:row}.
\end{proof}

Fix $K$ concretely as the compositum generated over $\Q$ by $\alpha$, the equation and selector coefficients, their required initial solution coefficients, the jet row and shifted point, the chosen root, the entries of the updated initial row, the coefficients of $A,\Theta$ and the finite initial Taylor coefficients of $\widetilde G$ in the preceding recursion. Include all entries through the recursion thresholds just described. Coefficients of rational functions here are taken in reduced numerator and monic denominator. This suffices for $F$, all its jets, $G^{\pm1}$ and $B$. Fix an integral basis of $K$ and put $D=[K:\Q]$. Both are computable. The complex row $c$ is not computed as an algebraic number, and no ideal of relations between its coordinates is computed. It will enter the argument through its values in the fixed-degree estimate.

\begin{lemma}[Arithmetic bounds]\label{lem:ar}
Put $y_k=(v_k,\operatorname{vec}U_k)$, $\eta=(\xi,c_1,\ldots,c_r)$. There is $b_0>0$ such that one positive integer $d_k\le\exp(b_0q^k)$ clears all coordinates of $(x_k,x_k^{-1},y_k)$ and the houses of the cleared coordinates are at most $\exp(b_0q^k)$. Every integer $b_0>2DH_0$ has this property for all $k\ge0$, where $H_0$ is the computable number in \eqref{eq:H0}. For each fixed $L$ there is $C_L$ such that
\begin{equation}
 R(\eta)\ne0\quad\Longrightarrow\quad
 \log|R(\eta)|\ge-C_L(1+h)
 \label{eq:fd}
\end{equation}
whenever $\deg R\le L$ and a common positive denominator of its $K$-coefficients and the houses of the cleared coefficients are at most $e^h$.
\end{lemma}
\begin{proof}
For the absolute affine height $h_{\rm aff}$ use the sum of $\log\max(1,|\cdot|_v)$ over normalized places, with the maximum over all coordinates at each place. Regard $y_k$ as a column of length $N=r+r^2$. It satisfies $y_{k+1}=\mathcal T(x_k)y_k$ with the fiber transition
\[
 \mathcal T(x)=\diag\bigl(A(x^e)^t,\ B(x)^t\otimes\id\bigr).
\]
Write $\mathcal T=\mathcal N/\delta_{\mathcal T}$, taking $\delta_{\mathcal T}$ to be the monic least common multiple of the reduced entry denominators. Regularity gives $\delta_{\mathcal T}(x_k)\ne0$ for all $k$. Let $E$ bound the degrees of $\delta_{\mathcal T}$ and of the entries of $\mathcal N$, and let $L_0$ be a rational number exceeding $\log(E+1)$ plus the affine height of the tuple of all their coefficients. Numerator evaluation, denominator evaluation and the product formula give $h_{\rm aff}(\mathcal T(x))\le E\,h(x)+L_0$ wherever $\delta_{\mathcal T}(x)\ne0$. Matrix multiplication adds these heights and an archimedean dimension constant: $h_{\rm aff}(y_{k+1})\le h_{\rm aff}(y_k)+h_{\rm aff}(\mathcal T(x_k))+\log N$. Since $h(x_k)=q^kh(x_0)$ and $k\le q^k$, summation shows that the joint affine height of $(x_k,x_k^{-1},y_k)$ is at most $H_0q^k$ for every rational number
\begin{equation}
 H_0>h_{\rm aff}(y_0)+L_0+\log N+\Bigl(2+\frac{E}{q-1}\Bigr)h(x_0).
 \label{eq:H0}
\end{equation}
The common denominator ideal of the tuple has norm at most $\exp(DH_0q^k)$ because each finite-place maximum contributes its denominator exponent. That positive integer norm belongs to the ideal, and we take it for $d_k$. Each archimedean maximum is at most $\exp(DH_0q^k)$ as well. So the houses after clearing are at most $\exp(2DH_0q^k)$, which gives the assertion for $b_0>2DH_0$. The right side of \eqref{eq:H0} is computed from the data of Lemma~\ref{lem:tri} by ideal arithmetic and certified archimedean approximations. A bound of the same form proved directly for a particular orbit may be used instead.

\closingparagraph
Apply Theorem~\ref{th:fd} to the direct sum of $F(x^e)$, the pole-cleared vectorized gauge $\widetilde G$, and the constant functions for an integral basis of $K$. The transition and its inverse are regular on the chosen orbit, with an additional shift permitted before fixing the data. Indeed, the transition of the direct sum is block diagonal with blocks $A(x^e)$, $x^{s_0(1-q)}\,\Theta(x)^t\otimes A(x^e)$ and the identity. By Lemma~\ref{lem:jet} the matrices $A$ and $A^{-1}$ have no pole on the orbit of $x_0^e$. The matrix $\Theta=B^{-1}$ is polynomial in $x^{-1}$ and its determinant is a nonzero constant, because $\Theta$ is block triangular with constant invertible diagonal blocks. So $\Theta$ and $\Theta^{-1}$ have no pole at a nonzero point, and $x^{s_0(1-q)}$ is a unit there. Since every $x_k$ is nonzero, each block and its inverse are defined at each $x_k$. Substitution of the fixed algebraic linear expressions for $\eta$ changes the clearing and conjugate bounds by constants at fixed $L$. Expand the cleared coefficients in the integral basis. The inverse embedding matrix bounds all integer coordinates by $O_L(e^h)$. Replacing each basis element by its constant-function coordinate increases total degree by at most one. Apply the integer estimate, then divide by the denominator. The number field and the tuple used here precede all the degrees below. The constant $C_L$ is not computed. It will affect only prefactors and thresholds.
\end{proof}

\section{Uniform orbit specialization}\label{sec:zero}
Let $\Phi(x,y)=(x^q,\mathcal T(x)y)$ be the skew-linear map with the fiber transition $\mathcal T$ and the fiber dimension $N=r+r^2$ from the proof of Lemma~\ref{lem:ar}. The combined orbit is $(x_k,y_k)=\Phi^k(x_0,y_0)$. The inverse fiber matrix is $\mathcal T(x)^{-1}=\diag\bigl((A(x^e)^{-1})^t,\ (B(x)^{-1})^t\otimes\id\bigr)$. The entries of $\mathcal T$ and of $\mathcal T^{-1}$ have no pole on the base orbit: for $A(x^e)^{\pm1}$ this is Lemma~\ref{lem:jet}, and $B^{\pm1}$ are polynomial in $x^{-1}$. The conditions below are imposed on the entries of both matrices. The determinant of $\mathcal T$ alone would not control the poles of the entries.

\begin{lemma}\label{lem:period}
There are integers $a\ge1$ and $b\ge0$, computable from the data of Lemma~\ref{lem:tri} and depending only on the combined orbit, with the following properties.
\begin{enumerate}
\item[\textup{(i)}] Let $P$ be a polynomial in $(x,x^{-1},y)$ with complex coefficients and let $i$ be a residue class modulo $a$. Either $P(x_k,y_k)=0$ for every $k\ge b$ with $k\equiv i\pmod a$, or $P(x_k,y_k)=0$ for only finitely many such $k$.
\item[\textup{(ii)}] Put $\mathcal P=b+a\mathbb N_0$. The polynomials in $\C[x,y]$ that vanish at infinitely many of the points $(x_k,y_k)$, $k\in\mathcal P$, form a prime ideal $I_\C$, and $I_\C$ is generated by $I_K=I_\C\cap K[x,y]$. Hence the eventual Zariski closure $W$ of the orbit along $\mathcal P$ is the closure of each infinite subset of that orbit, it is defined over $K$, and it is geometrically irreducible. Moreover $K[x]\cap I_K=0$, and every element of $I_K$ vanishes at $(x_k,y_k)$ for every $k\in\mathcal P$.
\end{enumerate}
One modulus $a$ serves every polynomial and every residue class. Only the finite exceptional set in \textup{(i)} depends on the polynomial.
\end{lemma}
\begin{proof}
\emph{A prime of good reduction.} Write every entry of $\mathcal T$ and of $\mathcal T^{-1}$ as a reduced quotient of polynomials over $K$ with monic denominator, and let $d_*\in K[x]$ be the product of these denominators. Call a prime ideal $\mathfrak P$ of $\OK$, lying over the rational prime $p$, \emph{admissible} if the following three conditions hold.
\begin{enumerate}
\item[\textup{(1)}] The prime $p$ is odd, does not divide $q$, and is unramified in $K$.
\item[\textup{(2)}] The number $x_0$ is a unit at $\mathfrak P$, and all coefficients of the chosen numerators and denominators are integral at $\mathfrak P$.
\item[\textup{(3)}] The reduction of $d_*$ does not vanish at any point of the eventual cycle of the reduction $\bar x_0$ under $x\mapsto x^q$ in the residue field $\mathbb F=\OK/\mathfrak P$.
\end{enumerate}
The orbit of $\bar x_0$ in the finite set $\mathbb F^\times$ is found by iterating until a value repeats. So admissibility is decided by a finite computation. Enumerate the prime ideals of $K$ and take the first admissible one.

\emph{The search terminates.} Roots of unity of order prime to $q$ are periodic under $x\mapsto x^q$, their cycles are pairwise equal or disjoint, and $d_*$ has finitely many roots. Choose such a root of unity $\zeta$ whose cycle contains no root of $d_*$, and work in $K'=K(\zeta)$. Let $S$ be the finite set of places of $K'$ consisting of the archimedean places, the places over $2$, over the primes dividing $q$ and over the primes ramified in $K$, and the places at which $x_0$ is not a unit, a chosen coefficient is not integral, or one of the finitely many nonzero numbers $d_*(\zeta^{q^j})$ is not a unit. Suppose that for no $n\ge0$ the number $x_0^{q^n}-\zeta$ had a prime divisor outside $S$. This number is nonzero because $0<|x_0|<1$, and it is integral outside $S$. So it would be an $S$-unit, and
\[
 \bigl(x_0^{q^n}/\zeta,\ 1-x_0^{q^n}/\zeta\bigr),\qquad n\ge0,
\]
would be infinitely many distinct solutions of $X+Y=1$ in $S$-units of $K'$. This contradicts the finiteness of the set of solutions of the unit equation; see \cite[Theorem~1.1]{ESS}, applied with both coefficients equal to one to the square of the group of $S$-units, which has finite rank. Only finiteness is used, not the size of the bound. Hence there are $n$ and a place $w\notin S$ with $x_0^{q^n}\equiv\zeta$ modulo $w$. Modulo $w$ the orbit of $x_0$ then enters the reduction of the cycle of $\zeta$, on which $d_*$ takes unit values. Let $\mathfrak P$ be the prime of $K$ below $w$. Its residue field is a subfield of that of $w$ and contains the reduced orbit of $x_0$, so the nonvanishing of the reduction of $d_*$ on the eventual cycle is the same statement in either field. Thus $\mathfrak P$ is admissible, and the enumeration reaches an admissible prime. This termination argument needs no effective bound for the unit equation.

\emph{Integral coordinates and the residue cycle.} Let $\mathfrak P$ be the admissible prime found, over $p$, and let $\mathcal O$ be the valuation ring of the completion $K_{\mathfrak P}$, in which $p$ is a uniformizer. Let $b$ be the first index at which $\bar x_b$ lies on its eventual cycle. For $k\ge b$ the matrices $\mathcal T(x_k)$ and $\mathcal T(x_k)^{-1}$ have entries in $\mathcal O$, since the numerators are integral and the denominators are units at $x_k$. Compute $(x_b,y_b)$ exactly in $K$, choose $m\ge0$ with $p^my_b\in\mathcal O^N$, and put $\tilde y_k=p^my_k$ for $k\ge b$. The linear recurrence in the fibers commutes with this constant factor. So $(x_k,\tilde y_k)=\Phi^{k-b}(x_b,\tilde y_b)$ lies in $\mathcal O^{1+N}$ for all $k\ge b$. On the finite set formed by the cycle times $\mathbb F^N$ the reduction of $\Phi$ is a bijection, because the base map permutes the cycle and the fiber maps are invertible. Hence the reduction of $(x_b,\tilde y_b)$ is a periodic point. Let $n_0$ be its period, found by iterating modulo $\mathfrak P$.

\emph{The normalized return map.} Fix $z_*\in\mathcal O^{1+N}$ in the residue class of $(x_b,\tilde y_b)$, and write the points of the residue disk as $z_*+pw$ with $w=(w_0,\ldots,w_N)\in\mathcal O^{1+N}$. Let $\mathcal O\langle w\rangle$ be the Tate algebra of power series over $\mathcal O$ whose coefficients tend to zero. We claim that
\[
 \psi(w)=\frac{\Phi^{n_0}(z_*+pw)-z_*}{p}
\]
has its coordinates in $\mathcal O\langle w\rangle$ and that modulo $p$ it is, coefficient by coefficient, an affine map $w\mapsto\bar c_0+\overline{\Xi}\,w$ with invertible linear part. Consider one step from a point $c=(c_x,c_y)\in\mathcal O^{1+N}$ whose base coordinate reduces into the cycle. The base coordinate of $\Phi(c+pw)$ is $(c_x+pw_0)^q=c_x^q+p\,qc_x^{q-1}w_0+p^2(\cdots)$. Each denominator $\delta$ of an entry of $\mathcal T$ satisfies $\delta(c_x+pw_0)=\delta(c_x)\bigl(1+p\,\varepsilon(w_0)\bigr)$ with $\delta(c_x)$ a unit and $\varepsilon\in\mathcal O[w_0]$, and its inverse is the geometric series $\delta(c_x)^{-1}\sum_{j\ge0}(-p\,\varepsilon)^j\in\mathcal O\langle w_0\rangle$. Collecting terms,
\[
 \Phi(c+pw)=\Phi(c)+p\bigl(\Xi_cw+p\,\rho_c(w)\bigr),
\]
where $\Xi_c$ is the Jacobian matrix of $\Phi$ at $c$, with entries in $\mathcal O$, and $\rho_c\in\mathcal O\langle w\rangle^{1+N}$. Substituting these expressions into one another along the $n_0$ steps from $z_*$ gives the same form for $\Phi^{n_0}$, with the product $\Xi$ of the Jacobians as linear part. As $\Phi^{n_0}(z_*)\equiv z_*$ modulo $p$, the claim follows with $c_0=(\Phi^{n_0}(z_*)-z_*)/p$. The Jacobian at $(x,y)$ is block triangular with diagonal blocks $qx^{q-1}$ and $\mathcal T(x)$. On the cycle both are invertible modulo $\mathfrak P$, since $p\nmid q$, $x$ is a unit and $\mathcal T(x)^{-1}$ is integral. So $\overline{\Xi}$ is invertible. The pair $(\bar c_0,\overline{\Xi})$ is determined by $\Phi^{n_0}(z_*)$ modulo $p^2$ and by the Jacobians modulo $p$. Let $n_1$ be the order of this element of the finite group of affine automorphisms of $\mathbb F^{1+N}$, and put
\[
 a=n_0n_1 .
\]

\emph{Interpolation.} Congruences modulo $p$ in $\mathcal O\langle w\rangle^{1+N}$ are preserved under composition, so the $n_1$-fold composite satisfies $\psi^{n_1}(w)\equiv w\pmod p$. The prime $p$ is odd, so the exponent $1$ of this congruence exceeds $1/(p-1)$, and Poonen's theorem \cite[Theorem~1]{Poonen} provides $g\in\mathcal O\langle w,n\rangle^{1+N}$ with $g(w,n)=\psi^{n_1n}(w)$ for every integer $n\ge0$. In its proof the operator $\Delta f=f\circ\psi^{n_1}-f$ maps $\mathcal O\langle w\rangle$ into $p\,\mathcal O\langle w\rangle$, and the series $\sum_{j\ge0}\binom nj\Delta^jw$ converges because $p$ divides $j!$ at most $j/(p-1)$ times. Let $w_b$ be the coordinate of $(x_b,\tilde y_b)$. Then $\theta_0(n)=z_*+p\,g(w_b,n)$ lies in $\mathcal O\langle n\rangle^{1+N}$, and $\theta_0(n)=(x_{b+an},\tilde y_{b+an})$ for $n\ge0$. For $0\le i<a$ the map $\Phi^i$ is given on the residue disk by series of the kind just described. So $\theta_i=\Phi^i\circ\theta_0$ lies in $\mathcal O\langle n\rangle^{1+N}$ and $\theta_i(n)=(x_{b+i+an},\tilde y_{b+i+an})$. Thus each class modulo $a$, from the index $b$ on, lies on one analytic arc.

\emph{Tests.} Let $P\in K[x,x^{-1},y]$. The base coordinate of $\theta_i$ is a unit of $\mathcal O\langle n\rangle$, and $y=p^{-m}\tilde y$. Hence $n\mapsto P(x_{b+i+an},y_{b+i+an})$ is the restriction to $\mathbb N_0$ of an element of $K_{\mathfrak P}\otimes_{\mathcal O}\mathcal O\langle n\rangle$. By Strassmann's theorem a nonzero element of this algebra has finitely many zeros in $\mathcal O$. Therefore $P$ vanishes at all points of the class from the index $b+i$ on, or at finitely many of them. For $P$ with complex coefficients choose a basis $\omega_1,\ldots,\omega_s$ of the $K$-span of its coefficients and write $P=\sum_j\omega_jP_j$ with $P_j$ over $K$. At an orbit point the numbers $P_j(x_k,y_k)$ lie in $K$, so $P$ vanishes there exactly when every $P_j$ does. This proves \textup{(i)} for all complex polynomials, with the same $a$. The argument gives no bound for the last zero of a polynomial that has finitely many zeros on a class.

\emph{The closure.} By \textup{(i)} on the class of $b$, a polynomial has infinitely many zeros along $\mathcal P$ exactly when it vanishes at every point of the orbit along $\mathcal P$. So $I_\C$ is an ideal. It is prime: it does not contain $1$, and a product of two polynomials outside it has finitely many zeros along $\mathcal P$. Its zero set $W$ is the closure of every infinite subset of the orbit along $\mathcal P$, in particular of every tail. The decomposition $P=\sum_j\omega_jP_j$ shows that $P\in I_\C$ exactly when every $P_j\in I_K$, so $I_\C=I_K\,\C[x,y]$. Thus $W$ is defined over $K$ and geometrically irreducible. A nonzero element of $K[x]$ has finitely many zeros among the distinct $x_k$, so it is not in $I_K$. The numbers $a$ and $b$ were obtained from the orbit alone, before any test is considered.
\end{proof}

\paragraph{Antecedent.}
For a skew-linear self-map $(x,y)\mapsto(g(x),A(x)y)$ over a base map $g$ of degree at least two, Ghioca and Xie prove that an irreducible subvariety of positive dimension which meets a well-defined orbit in a Zariski dense subset is periodic \cite[Theorem~1.2]{GX}. Their proof chooses a place of good reduction \cite[Proposition~3.2]{GX} and interpolates the orbit on a residue disk by Poonen's theorem \cite[\S3.1]{GX}. The proof above carries this method out for the map $\Phi$ in such a way that the prime, the modulus and the entrance index are computed, and that the alternative \textup{(i)} is obtained for every polynomial on every class with a single modulus. Wibmer constructs a Picard--Vessiot extension for the associated difference equations in the sequence ring \cite[Appendix, Theorem~4.2]{GX}.

\section{The size of polynomial expressions along the orbit}\label{sec:cut}
The data of Lemmas~\ref{lem:tri}--\ref{lem:period} are fixed throughout this section: the points $x_k=x_0^{q^k}$, the matrices $U_k$ and the rows $v_k$ with entries in $K$, the complex tuple $\eta=(\xi,c_1,\ldots,c_r)$, the number $\gamma=-\log|x_0|>0$ and the progression $\mathcal P=b+a\mathbb N_0$. Absolute values are taken at the fixed embedding $K\subset\C$. The house of an algebraic number is the largest absolute value of its conjugates.

A \emph{test} is a polynomial $R$ with coefficients in $K$ in the variables $x$ and $x^{-1}$, the entries of $v$ and of $U$, and variables $Z=(Z_0,Z_1,\ldots,Z_r)$ which are evaluated at $\eta$. We study the numbers $r_k=R(x_k,v_k,U_k,\eta)$. By Lemma~\ref{lem:period}\textup{(i)}, either $r_k=0$ for every $k\in\mathcal P$, or $r_k\ne0$ for all sufficiently large $k\in\mathcal P$. In the second case we say that $r_k$ \emph{survives} on $\mathcal P$.

\begin{theorem}[Logarithmic orbit estimate]\label{th:cut}
With the data of Lemmas~\ref{lem:tri}--\ref{lem:period}, let $R\in K[x,x^{-1},v,U,Z]$, where $Z$ has the length of $\eta$, and put $r_k=R(x_k,v_k,U_k,\eta)$. If $r_k$ survives on $\mathcal P$, then
\[
       \lim_{\substack{k\to\infty\\ k\in\mathcal P}}-q^{-k}\log|r_k|=\gamma\lambda_R
\]
for some $\lambda_R\in\Z[1/q]$, where $\gamma=-\log|x_0|$.
\end{theorem}
The progression $\mathcal P$ is the same for every test. The last index at which $r_k$ vanishes and the denominator of $\lambda_R$ depend on $R$, and the proof gives no bound for either. The coefficients of $R$ have to lie in $K$; an example after the proof shows that the statement fails for complex coefficients.

\paragraph{Plan of the proof.}
The proof consists of Lemmas~\ref{lem:cuttrunc}--\ref{lem:cutrate}.
\begin{enumerate}
\item[\textup{(1)}] By \eqref{eq:row} we have $v_k=cU_kG(x_k)^{-1}$, and $c$ is part of $\eta$. Replacing $G^{-1}$ by a truncation of its Laurent series, we replace $r_k$ by $S_k=S(x_k,U_k,\eta)$, where $S$ is a Laurent polynomial in $x$ and no longer involves $v$ (Lemma~\ref{lem:cuttrunc}).
\item[\textup{(2)}] For an integer $M\ge0$ we write $U_k=U_{k-M}B(x_{k-M})\cdots B(x_{k-1})$ and expand the last $M$ factors. Since $x_{k-j}$ is a $q^j$-th root of $x_k$, this expresses $S_k$ as a finite sum $\sum_\lambda x_k^\lambda C_{\lambda,M}(U_{k-M},\eta)$ whose exponents lie in a fixed compact well-ordered set $\Lambda\subset\Z[1/q]$ (Lemma~\ref{lem:cutsupport}).
\item[\textup{(3)}] The terms of this sum may cancel. For a number $h\notin\Lambda$, the partial sum over the exponents $\lambda<h$ does not depend on $M$ once $M$ is large, and along $\mathcal P$ it is either always zero or eventually nonzero. Let $\lambda_*$ be the infimum of the numbers $h$ of the second kind. Then $\lambda_*\in\Lambda$, and for every $\epsilon>0$ the \emph{band} formed by the terms with $\lambda_*-\epsilon<\lambda\le\lambda_*$ is eventually nonzero, while the terms below it sum to zero (Lemma~\ref{lem:cutprefix}).
\item[\textup{(4)}] The band equals $x_k^\mu P(\eta)$, where $|\mu-\lambda_*|<\epsilon$ and $P$ is a polynomial of degree at most $\deg_ZS$ whose coefficients are algebraic numbers of logarithmic height at most $C(\epsilon+q^{-M})q^k+O_M(1)$. By the inequality \eqref{eq:fd}, used at this one degree, $\bigl|\log|P(\eta)|\bigr|\le C'(\epsilon+q^{-M})q^k+O_M(1)$ (Lemma~\ref{lem:cutcost}).
\item[\textup{(5)}] Let $\Delta>0$ be the distance from $\lambda_*$ to the next element of $\Lambda$. When $\epsilon$ is small and $M$ is large, the sum of the terms above the band is smaller than the band by a factor $\exp(-\gamma\Delta q^k/2+O(1))$. Hence $-q^{-k}\log|S_k|\to\gamma\lambda_*$ (Lemma~\ref{lem:cutrate}).
\end{enumerate}
The main point is in step~(4). The depth $M$ and the width $\epsilon$ affect the height of the coefficients of $P$, but not the degree of $P$ in the transcendental numbers $\eta$. So the constant of \eqref{eq:fd} is the same for all $M$ and $\epsilon$, and the loss $C'(\epsilon+q^{-M})$ can be made arbitrarily small after $k$ has tended to infinity. We refer to steps (3)--(5) as the argument by stable cutoffs.

Throughout Lemmas~\ref{lem:cuttrunc}--\ref{lem:cutrate} we fix a test $R$ such that $r_k$ survives on $\mathcal P$.

\begin{lemma}[Relative truncation]\label{lem:cuttrunc}
There is a Laurent polynomial $S\in K[x,x^{-1},U,Z]$, depending on $R$, such that the numbers $S_k=S(x_k,U_k,\eta)$ satisfy $S_k/r_k\to1$ as $k\to\infty$ in $\mathcal P$. In particular $S_k\ne0$ for all sufficiently large $k\in\mathcal P$.
\end{lemma}
\begin{proof}
\emph{A lower bound for $r_k$.} For fixed $k$ the polynomial $R_k(Z)=R(x_k,v_k,U_k,Z)\in K[Z]$ has degree at most $\deg_ZR$, and $r_k=R_k(\eta)$. Let $\rho$ be the total degree of $R$ in $x$, $x^{-1}$ and the entries of $v$ and $U$, and let $a_R\ge1$ be an integer such that $a_RR$ has coefficients in $\OK$. Each coefficient of $R_k$ is a combination, with the coefficients of $R$, of monomials of degree at most $\rho$ in the coordinates of $(x_k,x_k^{-1},y_k)$. By Lemma~\ref{lem:ar}, such a monomial multiplied by $d_k^\rho$ is a product of $\rho$ algebraic integers of house at most $\exp(b_0q^k)$. So $a_Rd_k^\rho\le a_R\exp(b_0\rho q^k)$ is a common denominator of the coefficients of $R_k$, and the houses of the cleared coefficients are at most $\exp(b_0\rho q^k+O_R(1))$. By \eqref{eq:fd} with $L=\max(1,\deg_ZR)$ there is $C_R>0$ such that
\[
 |r_k|\ge\exp(-C_Rq^k)\qquad\text{whenever }r_k\ne0 .
\]

\emph{Truncation of $G^{-1}$.} Put $\Gamma=G^{-1}$. By Lemma~\ref{lem:tri} and its proof, $\Gamma$ is holomorphic for $0<|x|\le\rho_G$, its Laurent coefficients at $0$ lie in $K$, its pole at $0$ has order at most $h_G$, and $|x_k|\le\rho_G$ for all $k$. For an integer $J\ge0$ let $\Gamma_J$ be the sum of the Laurent terms of $\Gamma$ of degree less than $J$. There is a constant $C_J$ such that, for $0<|x|\le\rho_G$,
\[
 \|\Gamma(x)-\Gamma_J(x)\|\le C_J|x|^J,\qquad \|\Gamma(x)\|\le C_J|x|^{-h_G},\qquad\|\Gamma_J(x)\|\le C_J|x|^{-h_G}.
\]
Write $Z'=(Z_1,\ldots,Z_r)$ for the variables that are evaluated at $c$, and define
\[
 S_J(x,U,Z)=R\bigl(x,\ Z'U\,\Gamma_J(x),\ U,\ Z\bigr)\in K[x,x^{-1},U,Z].
\]
Since $v_k=cU_k\Gamma(x_k)$ by \eqref{eq:row}, the number $r_k$ is obtained from $S_J(x_k,U_k,\eta)$ on replacing $\Gamma_J(x_k)$ by $\Gamma(x_k)$. This substitution is the reason for including the row $c$ in $\eta$.

\emph{Comparison.} For complex numbers $\zeta_1,\ldots,\zeta_n$ and $\zeta'_1,\ldots,\zeta'_n$,
\[
 \zeta_1\cdots\zeta_n-\zeta'_1\cdots\zeta'_n=\sum_{i=1}^n\zeta'_1\cdots\zeta'_{i-1}(\zeta_i-\zeta'_i)\zeta_{i+1}\cdots\zeta_n .
\]
Apply this to each monomial of $R$, taking for $\zeta_i$ the entries of $cU_k\Gamma(x_k)$ and for $\zeta'_i$ the entries of $cU_k\Gamma_J(x_k)$ that occur in it. By Lemma~\ref{lem:ar} the entries of $U_k$ have absolute value at most $\exp(b_0q^k)$, and $|x_k|^{-1}=\exp(\gamma q^k)$. Hence, with a new constant $C_J$,
\[
 |\zeta_i|,\ |\zeta'_i|\le C_J\exp\bigl((b_0+\gamma h_G)q^k\bigr),\qquad
 |\zeta_i-\zeta'_i|\le C_J\exp\bigl((b_0-\gamma J)q^k\bigr).
\]
Let $u_R$ be the largest magnitude of a negative exponent of $x$ in $R$, or zero if there is none. A monomial of $R$ contains at most $\deg_vR$ entries of $v$, at most $\deg_UR$ entries of $U$, and a power of $x$ whose value at $x_k$ is at most $\exp(\gamma u_Rq^k)$ in absolute value. Therefore, with
\[
 C'_R=\gamma u_R+b_0\deg_UR+(b_0+\gamma h_G)\deg_vR ,
\]
which does not depend on $J$, we have
\[
 \bigl|S_J(x_k,U_k,\eta)-r_k\bigr|\le C_{R,J}\exp\bigl((C'_R-\gamma J)q^k\bigr).
\] Choose $J$ with $\gamma J>C_R+C'_R$ and put $S=S_J$. For large $k\in\mathcal P$ we have $r_k\ne0$ and
\[
 \Bigl|\frac{S_k}{r_k}-1\Bigr|\le C_{R,J}\exp\bigl(-(\gamma J-C_R-C'_R)q^k\bigr),
\]
which tends to zero.
\end{proof}

\paragraph{Notation for the expansion.}
Let $S$ be the Laurent polynomial of Lemma~\ref{lem:cuttrunc}. Write $L=\deg_US$ and let $J_0\subset\Z$ be the finite set of the exponents of $x$ that occur in $S$. Let $n_B$ be the number of diagonal blocks of $B$, let $\mathcal A$ be the set of the positive integers $u$ such that $x^{-u}$ occurs in an entry of $B$, and put $u_{\max}=\max(\{0\}\cup\mathcal A)$. Thus
\[
 B(x)=\sum_{u\in\{0\}\cup\mathcal A}B^{(u)}x^{-u}
\]
with constant matrices $B^{(u)}$ over $K$. By Lemma~\ref{lem:tri} the matrix $B^{(0)}$ is block upper triangular, and $B^{(u)}$ is strictly block upper triangular for $u\in\mathcal A$. Consequently a product $B^{(u_1)}\cdots B^{(u_n)}$ is zero as soon as $n_B$ of the indices $u_i$ are different from zero: each such factor raises the block index by at least one, and there are only $n_B$ blocks.

We also use fractional powers of $x_k$. For integers $k\ge M\ge0$ and $\lambda\in q^{-M}\Z$ put
\[
 x_k^\lambda=x_{k-M}^{q^M\lambda}\in K .
\]
Since $x_{k-M}=x_{k-M'}^{q^{M'-M}}$ for $M'\ge M$, this does not depend on the choice of $M$. Moreover $x_k^\lambda x_k^{\lambda'}=x_k^{\lambda+\lambda'}$ and $|x_k^\lambda|=\exp(-\gamma\lambda q^k)$. In particular $x_{k-j}^{-u}=x_k^{-u/q^j}$ for $0\le j\le k$.

\begin{lemma}[Finite splitting and support]\label{lem:cutsupport}
Put
\[
 E=\{0\}\cup\{-u/q^j:u\in\mathcal A,\ j\ge1\},\qquad
 \Lambda=J_0+\underbrace{E+\cdots+E}_{L(n_B-1)} ,
\]
where the sum of zero copies is $\{0\}$.
\begin{enumerate}
\item[\textup{(a)}] The set $\Lambda\subset\Z[1/q]$ is compact and well ordered in $\mathbb R$. Its complement is dense in $\mathbb R$, and every element of $\Lambda$ other than $\max\Lambda$ has an immediate successor in $\Lambda$.
\item[\textup{(b)}] For each integer $M\ge0$ there are a finite set $\Lambda_M$ and polynomials $C_{\lambda,M}\in K[U,Z]$, of degree at most $L$ in $U$ and at most $\deg_ZS$ in $Z$, such that for every $k\ge M$
\begin{equation}
 S_k=\sum_{\lambda\in\Lambda_M}x_k^\lambda C_{\lambda,M}(U_{k-M},\eta),
 \qquad \Lambda_M\subset\Lambda\cap q^{-M}\Z .
 \label{eq:split}
\end{equation}
\end{enumerate}
\end{lemma}
We call $\Lambda$ the \emph{support} and the elements of $\Lambda_M$ the \emph{displayed exponents} at depth $M$.
\begin{proof}
\textup{(b)} Write $S$ as a combination, with coefficients $a_{\mathfrak m}\in K$, of monomials
\[
 \mathfrak m=x^i\,\ell_1(U)\cdots\ell_n(U)\,Z^I,\qquad i\in J_0,\quad n\le L,
\]
where each $\ell_t$ is one of the entries of the matrix $U$. Let $k\ge M$. Then $U_k=U_{k-M}B(x_{k-M})\cdots B(x_{k-1})$ and $B(x_{k-j})=\sum_uB^{(u)}x_k^{-u/q^j}$ for $1\le j\le M$. Hence
\[
 U_k=\sum_wx_k^{-|w|}\,U_{k-M}B^w,\qquad
 |w|=\sum_{j=1}^M\frac{w_j}{q^j},\qquad B^w=B^{(w_M)}B^{(w_{M-1})}\cdots B^{(w_1)},
\]
the sum being over the sequences $w=(w_1,\ldots,w_M)$ in $\{0\}\cup\mathcal A$. Call $w$ \emph{admissible} if at most $n_B-1$ of its entries are different from zero. If $w$ is not admissible then $B^w=0$, and if $w$ is admissible then $-|w|$ is a sum of $n_B-1$ elements of $E$. Substituting in $\mathfrak m$ we obtain
\[
 \mathfrak m(x_k,U_k,\eta)=\sum_\omega x_k^{\lambda(\mathfrak m,\omega)}\prod_{t=1}^n\ell_t\bigl(U_{k-M}B^{w^{(t)}}\bigr)\,\eta^I,\qquad
 \lambda(\mathfrak m,\omega)=i-\sum_{t=1}^n|w^{(t)}|,
\]
where $\omega=(w^{(1)},\ldots,w^{(n)})$ runs over the $n$-tuples of admissible sequences of length $M$. We call the pairs $(\mathfrak m,\omega)$ the \emph{terms of depth $M$}. Since $n\le L$ and $0\in E$, every exponent $\lambda(\mathfrak m,\omega)$ belongs to $\Lambda\cap q^{-M}\Z$. Let $\Lambda_M$ be the set of these exponents and put
\[
 C_{\lambda,M}(U,Z)=\sum_{\lambda(\mathfrak m,\omega)=\lambda}a_{\mathfrak m}\prod_{t=1}^n\ell_t\bigl(UB^{w^{(t)}}\bigr)\,Z^I .
\]
This gives \eqref{eq:split} with the stated degrees. The set $\Lambda_M$ depends only on $S$, $B$ and $M$, and some of the polynomials $C_{\lambda,M}$ may be zero.

\textup{(a)} For every $\delta>0$ only finitely many elements of $E$ are smaller than $-\delta$. So $0$ is the only accumulation point of $E$, and it belongs to $E$. Hence $E$ is compact, and every nonempty subset of $E$ has a least element, that is, $E$ is well ordered. Now let $\Lambda'$ and $\Lambda''$ be compact well-ordered subsets of $\mathbb R$. Then $\Lambda'+\Lambda''$ is compact, as the image of $\Lambda'\times\Lambda''$ under addition. It is well ordered: otherwise there would be a strictly decreasing sequence $\lambda'_n+\lambda''_n$ with $\lambda'_n\in\Lambda'$ and $\lambda''_n\in\Lambda''$. A sequence in a well-ordered set has a nondecreasing subsequence, obtained by taking successively the least element of each tail. So we may assume that $\lambda'_n$ is nondecreasing, and then $\lambda''_n$ is strictly decreasing, which is impossible in $\Lambda''$. By induction on the number of summands $\Lambda$ is compact and well ordered. It is contained in $\Z[1/q]$, hence countable, and so its complement is dense. Finally, if $\lambda\in\Lambda$ is not the largest element, the set of the elements of $\Lambda$ greater than $\lambda$ has a least element, which is the successor of $\lambda$.
\end{proof}

\paragraph{Prefixes and cuts.}
For integers $k\ge M\ge0$ and a real number $h$ let
\[
 \Pi_{M,k}(h)=\sum_{\lambda\in\Lambda_M,\ \lambda<h}x_k^\lambda C_{\lambda,M}(U_{k-M},\eta)
\]
be the partial sum of \eqref{eq:split} over the exponents below $h$. A \emph{cut} is a real number $h\notin\Lambda$. Since $\Lambda$ is closed, a cut has positive distance from $\Lambda$.

\begin{lemma}[Stable prefixes and the first band]\label{lem:cutprefix}
The partial sums $\Pi_{M,k}(h)$ have the following properties.
\begin{enumerate}
\item[\textup{(a)}] Let $h$ be a cut and let $M_h\ge0$ be an integer with $Lu_{\max}q^{-M_h-1}<\dist(h,\Lambda)$. Then
\[
 \Pi_{M',k}(h)=\Pi_{M,k}(h)\qquad(k\ge M'\ge M\ge M_h).
\]
\item[\textup{(b)}] Let $h$ be a cut and $M\ge M_h$. Either $\Pi_{M,k}(h)=0$ for every $k\in\mathcal P$ with $k\ge b+M$, or $\Pi_{M,k}(h)\ne0$ for all but finitely many $k\in\mathcal P$. Which of the two cases holds does not depend on $M$. We call the cut $h$ \emph{dead} in the first case and \emph{surviving} in the second.
\item[\textup{(c)}] Let $\lambda_*$ be the infimum of the surviving cuts. Then $\lambda_*\in\Lambda$. Let $\Delta$ be the distance from $\lambda_*$ to its successor in $\Lambda$, or any positive number if $\lambda_*=\max\Lambda$. Every cut $h<\lambda_*$ is dead, and every cut $h$ with $\lambda_*<h<\lambda_*+\Delta$ survives.
\item[\textup{(d)}] Let $\epsilon>0$. There are cuts
\[
 h_-\in(\lambda_*-\epsilon,\lambda_*)\setminus\Lambda,\qquad
 h_+\in(\lambda_*,\lambda_*+\Delta).
\]
For any such cuts and any $M\ge\max(M_{h_-},M_{h_+})$, the following holds for all sufficiently large $k\in\mathcal P$. First, $\Pi_{M,k}(h_-)=0$. Secondly, the \emph{band}
\[
 \mathcal B_{M,k}:=\Pi_{M,k}(h_+)-\Pi_{M,k}(h_-)
   =\sum_{\lambda\in\Lambda_M,\ h_-<\lambda<h_+}x_k^\lambda C_{\lambda,M}(U_{k-M},\eta)
\]
is different from zero, and every displayed exponent of the band belongs to $(\lambda_*-\epsilon,\lambda_*]$. Thirdly,
\[
 S_k=\mathcal B_{M,k}+S^{+}_{M,k},\qquad
 S^{+}_{M,k}:=\sum_{\lambda\in\Lambda_M,\ \lambda\ge\lambda_*+\Delta}x_k^\lambda C_{\lambda,M}(U_{k-M},\eta).
\]
We call $S^+_{M,k}$ the \emph{tail}.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(a)} Every $M\ge M_h$ satisfies $Lu_{\max}q^{-M-1}<\dist(h,\Lambda)$, so it suffices to treat $M'=M+1$. We use the terms $(\mathfrak m,\omega)$ of depth $M$ from the proof of Lemma~\ref{lem:cutsupport} and write
\[
 \tau_{\mathfrak m,\omega}(k)=a_{\mathfrak m}\,x_k^{\lambda(\mathfrak m,\omega)}\prod_{t=1}^n\ell_t\bigl(U_{k-M}B^{w^{(t)}}\bigr)\,\eta^I ,
\]
so that $\Pi_{M,k}(h)$ is the sum of the numbers $\tau_{\mathfrak m,\omega}(k)$ over the terms of depth $M$ with $\lambda(\mathfrak m,\omega)<h$. An \emph{extension} of $(\mathfrak m,\omega)$ is a term $(\mathfrak m,\omega')$ of depth $M+1$ in which each sequence of $\omega'$ is obtained from the corresponding sequence of $\omega$ by appending one entry. Every term of depth $M+1$ is an extension of exactly one term of depth $M$. Let $k\ge M+1$. Since $U_{k-M}=U_{k-M-1}B(x_{k-M-1})=\sum_ux_k^{-u/q^{M+1}}U_{k-M-1}B^{(u)}$, and since the sequences that are not admissible contribute zero,
\[
 \tau_{\mathfrak m,\omega}(k)=\sum_{\omega'}\tau_{\mathfrak m,\omega'}(k),
\]
where the sum runs over admissible extensions of $(\mathfrak m,\omega)$. Each of the at most $L$ appended entries lowers the exponent by at most $u_{\max}q^{-M-1}$, so
\[
 \lambda(\mathfrak m,\omega)-Lu_{\max}q^{-M-1}\le\lambda(\mathfrak m,\omega')\le\lambda(\mathfrak m,\omega).
\]
For each such extension both exponents belong to $\Lambda$, and they differ by less than $\dist(h,\Lambda)$. So they lie on the same side of $h$. Indeed, if $\lambda(\mathfrak m,\omega)<h$ then $\lambda(\mathfrak m,\omega')<h$, and if $\lambda(\mathfrak m,\omega)>h$ then $\lambda(\mathfrak m,\omega)\ge h+\dist(h,\Lambda)$ and therefore $\lambda(\mathfrak m,\omega')>h$. Thus the terms of depth $M+1$ with exponent below $h$ are exactly the extensions of the terms of depth $M$ with exponent below $h$, and summing the last display over these gives $\Pi_{M+1,k}(h)=\Pi_{M,k}(h)$. This is an identity between the values of the two partial sums; it holds whatever cancellation occurs inside them.

\textup{(b)} Fix $M\ge M_h$. For $k\ge M$ we have $\Pi_{M,k}(h)=T(x_{k-M},U_{k-M})$, where
\[
 T(x,U)=\sum_{\lambda\in\Lambda_M,\ \lambda<h}x^{q^M\lambda}\,C_{\lambda,M}(U,\eta)
\]
is a polynomial in $x$, $x^{-1}$ and the entries of $U$ with complex coefficients. When $k$ runs through $\mathcal P$, the index $k-M$ runs through the integers congruent to $b-M$ modulo $a$, and $k-M\ge b$ exactly when $k\ge b+M$. Lemma~\ref{lem:period}\textup{(i)}, which allows complex coefficients and every residue class, gives the alternative. By~\textup{(a)}, $\Pi_{M,k}(h)=\Pi_{M_h,k}(h)$ for $k\ge M$, so the same case holds for every $M\ge M_h$.

\textup{(c)} A cut above $\max\Lambda$ survives, because its partial sum is $S_k$. A cut below $\min\Lambda$ is dead, because its partial sum is empty. So $\lambda_*$ is a real number. Let $h<h'$ be two cuts with no element of $\Lambda$ between them. As $\Lambda_M\subset\Lambda$, we have $\Pi_{M,k}(h)=\Pi_{M,k}(h')$ for all $M$ and $k$, so $h$ and $h'$ are both dead or both surviving. Suppose that $\lambda_*\notin\Lambda$. Since $\Lambda$ is closed, there is an open interval containing $\lambda_*$ and disjoint from $\Lambda$. It contains a surviving cut, by the definition of the infimum, and hence consists of surviving cuts, some of which are smaller than $\lambda_*$. This is a contradiction, so $\lambda_*\in\Lambda$. A cut $h<\lambda_*$ does not survive, by the definition of $\lambda_*$, so it is dead by~\textup{(b)}. The interval $(\lambda_*,\lambda_*+\Delta)$ is disjoint from $\Lambda$. It contains a surviving cut, because there are surviving cuts arbitrarily close to $\lambda_*$ and $\lambda_*$ itself is not a cut. Hence all its points are surviving cuts.

\textup{(d)} The cut $h_-$ exists because the complement of $\Lambda$ is dense, and every point of $(\lambda_*,\lambda_*+\Delta)$ is a cut. By~\textup{(c)}, $h_-$ is dead and $h_+$ survives. So for $M\ge\max(M_{h_-},M_{h_+})$ and all large $k\in\mathcal P$ we have $\Pi_{M,k}(h_-)=0$ and $\Pi_{M,k}(h_+)\ne0$, and therefore $\mathcal B_{M,k}\ne0$. An element of $\Lambda_M$ between $h_-$ and $h_+$ lies in $(\lambda_*-\epsilon,\lambda_*]$, and an element of $\Lambda_M$ above $h_+$ is at least $\lambda_*+\Delta$, because $\Lambda$ has no element in $(\lambda_*,\lambda_*+\Delta)$. Thus $S_k=\Pi_{M,k}(h_-)+\mathcal B_{M,k}+S^+_{M,k}=\mathcal B_{M,k}+S^+_{M,k}$.
\end{proof}
The number $\lambda_*$ is defined by means of cuts. It need not be a displayed exponent at a given depth, and if it is, the term $x_k^{\lambda_*}C_{\lambda_*,M}(U_{k-M},\eta)$ may be zero. For this reason the argument uses the band between two cuts and never a single term.

\begin{lemma}[Arithmetic cost of a surviving band]\label{lem:cutcost}
Let $\epsilon$, $h_-$, $h_+$ and $M$ be as in Lemma~\ref{lem:cutprefix}\textup{(d)}. Let $\mu$ be the smallest displayed exponent at depth $M$ in the interval $(h_-,h_+)$, and put $J_M=\lfloor\epsilon q^M\rfloor$. For $k\ge M$ let
\[
 P_{M,k}(Z)=\sum_{\lambda\in\Lambda_M,\ h_-<\lambda<h_+}x_{k-M}^{q^M(\lambda-\mu)}\,C_{\lambda,M}(U_{k-M},Z)=\sum_Ia_IZ^I\in K[Z],
\]
so that $\mathcal B_{M,k}=x_k^\mu P_{M,k}(\eta)$.
\begin{enumerate}
\item[\textup{(a)}] The polynomial $P_{M,k}$ has degree at most $\deg_ZS$. For every $k\ge M$ there is an integer $D_{M,k}\ge1$ with $D_{M,k}a_I\in\OK$ for every $I$ and
\begin{equation}
 \log\max\!\left\{D_{M,k},\max_{I,\,\tau:K\hookrightarrow\C}
       |\tau(D_{M,k}a_I)|\right\}
 \le C_S(q^{-M}+\epsilon)q^k+C_{S,M}.
 \label{eq:bandcost}
\end{equation}
The number $C_S$ does not depend on $\epsilon$, on the cuts, on $M$ or on $k$, and $C_{S,M}$ does not depend on $k$. The same $D_{M,k}$ and the same bound serve for the polynomial obtained by restricting the sum to any subset of the terms of depth $M$ with exponent in $(h_-,h_+)$.
\item[\textup{(b)}] There is a number $C'_S$, independent of $\epsilon$, of the cuts and of $M$, such that for all sufficiently large $k\in\mathcal P$
\[
 \big|q^{-k}\log|\mathcal B_{M,k}|+\gamma\lambda_*\big|
 \le C'_S(\epsilon+q^{-M})+C'_{S,M}\,q^{-k}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(a)} The band is nonzero for large $k$, so there is a displayed exponent in $(h_-,h_+)$, and $\mu$ exists. Let $\lambda$ be a displayed exponent in $(h_-,h_+)$. Both $\lambda$ and $\mu$ lie in $q^{-M}\Z$ and in $(\lambda_*-\epsilon,\lambda_*]$, and $\mu\le\lambda$. So $q^M(\lambda-\mu)$ is an integer with $0\le q^M(\lambda-\mu)<\epsilon q^M$, hence at most $J_M$. This shows that $x_k^\lambda=x_k^\mu\,x_{k-M}^{q^M(\lambda-\mu)}$, which gives $\mathcal B_{M,k}=x_k^\mu P_{M,k}(\eta)$, and that every coefficient $a_I$ is a sum of numbers of the form
\[
 \varkappa\,x_{k-M}^{\,j}\,u_1\cdots u_n,\qquad 0\le j\le J_M,\quad n\le L,
\]
where $u_1,\ldots,u_n$ are entries of $U_{k-M}$ and $\varkappa$ belongs to a finite subset of $K$ that depends only on $S$ and $M$: by the proof of Lemma~\ref{lem:cutsupport}, $\varkappa$ is a coefficient of $S$ times a product of entries of the matrices $B^w$. The number of summands is also bounded in terms of $S$ and $M$. The degree of $P_{M,k}$ in $Z$ is at most $\deg_ZS$ by Lemma~\ref{lem:cutsupport}. Thus $J_M$, which grows with $M$, enters only the degree of the coefficients $a_I$ in the algebraic number $x_{k-M}$. It does not enter the degree in $Z$.

Let $a_M\ge1$ be an integer such that $a_M\varkappa\in\OK$ for all these $\varkappa$, and put
\[
 D_{M,k}=a_M\,d_{k-M}^{\,L+J_M},
\]
with $d_{k-M}$ as in Lemma~\ref{lem:ar}. Write $\mathbf d=d_{k-M}$. Then
\[
 D_{M,k}\cdot\varkappa\,x_{k-M}^{\,j}\,u_1\cdots u_n=(a_M\varkappa)\,(\mathbf dx_{k-M})^j\,(\mathbf du_1)\cdots(\mathbf du_n)\,\mathbf d^{\,L+J_M-j-n}
\]
is $a_M\varkappa$ times a product of $L+J_M$ algebraic integers, each of house at most $\exp(b_0q^{k-M})$ by Lemma~\ref{lem:ar}. Now
\[
 (L+J_M)\,q^{k-M}\le(L+\epsilon q^M)\,q^{k-M}=(Lq^{-M}+\epsilon)\,q^k .
\]
Hence $D_{M,k}a_I\in\OK$, and both $\log D_{M,k}$ and the logarithms of the absolute values of the conjugates of $D_{M,k}a_I$ are at most $b_0(Lq^{-M}+\epsilon)q^k+C_{S,M}$, where $C_{S,M}$ accounts for $a_M$, for the houses of the numbers $a_M\varkappa$ and for the number of summands. This is \eqref{eq:bandcost} with $C_S=b_0\max(1,L)$. The estimate was made summand by summand, so it holds for every subset of the terms.

\textup{(b)} By~\textup{(a)}, $\log|\mathcal B_{M,k}|=-\gamma\mu q^k+\log|P_{M,k}(\eta)|$, and $P_{M,k}(\eta)\ne0$ for all large $k\in\mathcal P$ by Lemma~\ref{lem:cutprefix}\textup{(d)}. Let $\Omega_k$ denote the right side of \eqref{eq:bandcost}. For the lower bound apply \eqref{eq:fd} to $P_{M,k}$ with the degree $L_Z=\max(1,\deg_ZS)$:
\[
 \log|P_{M,k}(\eta)|\ge-C_{L_Z}(1+\Omega_k).
\]
The constant $C_{L_Z}$ of \eqref{eq:fd} depends only on the degree $L_Z$, that is, only on $S$. It does not depend on $M$, on $\epsilon$ or on $k$. For the upper bound, $|a_I|\le|D_{M,k}a_I|\le\exp(\Omega_k)$, so $\log|P_{M,k}(\eta)|\le\Omega_k+O_S(1)$. Since $|\mu-\lambda_*|<\epsilon$, we obtain
\[
 \bigl|\log|\mathcal B_{M,k}|+\gamma\lambda_*q^k\bigr|\le\gamma\epsilon q^k+\max(1,C_{L_Z})\,C_S(q^{-M}+\epsilon)q^k+O_{S,M}(1),
\]
which is the assertion with $C'_S=\gamma+\max(1,C_{L_Z})\,C_S$.
\end{proof}

\begin{lemma}[From a surviving band to the rate]\label{lem:cutrate}
As $k\to\infty$ in $\mathcal P$, $-q^{-k}\log|S_k|\to\gamma\lambda_*$.
\end{lemma}
\begin{proof}
Let $\epsilon>0$, and let $h_-$, $h_+$ and $M$ be as in Lemma~\ref{lem:cutprefix}\textup{(d)}, so that $S_k=\mathcal B_{M,k}+S^+_{M,k}$ for all large $k\in\mathcal P$.

\emph{The tail.} Let $\lambda\in\Lambda_M$ with $\lambda\ge\lambda_*+\Delta$. Then $|x_k^\lambda|\le\exp(-\gamma(\lambda_*+\Delta)q^k)$. The polynomial $C_{\lambda,M}$ has degree at most $L$ in $U$, and the entries of $U_{k-M}$ have absolute value at most $\exp(b_0q^{k-M})$ by Lemma~\ref{lem:ar}. So $|C_{\lambda,M}(U_{k-M},\eta)|\le\exp(b_0Lq^{k-M}+O_{S,M}(1))$. Summing over the finitely many $\lambda$ we get, with $C''_S=b_0L$,
\[
 |S^+_{M,k}|\le\exp\bigl(-\gamma(\lambda_*+\Delta)q^k+C''_Sq^{-M}q^k+O_{S,M}(1)\bigr).
\]
The same bound holds for the sum over any subset of these exponents, that is, for any part of the tail. If there is no such $\lambda$, then $S^+_{M,k}=0$.

\emph{Comparison with the band.} By Lemma~\ref{lem:cutcost}\textup{(b)}, for large $k\in\mathcal P$,
\[
 |\mathcal B_{M,k}|\ge\exp\bigl(-\gamma\lambda_*q^k-C'_S(\epsilon+q^{-M})q^k-O_{S,M}(1)\bigr).
\]
Therefore
\[
 \Bigl|\frac{S^+_{M,k}}{\mathcal B_{M,k}}\Bigr|\le\exp\Bigl(-\bigl(\gamma\Delta-C'_S(\epsilon+q^{-M})-C''_Sq^{-M}\bigr)q^k+O_{S,M}(1)\Bigr).
\]
The numbers $\Delta$, $C'_S$ and $C''_S$ do not depend on $\epsilon$ or $M$. Suppose that $\epsilon$ and $M$ satisfy
\[
 C'_S(\epsilon+q^{-M})+C''_Sq^{-M}<\gamma\Delta/2 .
\]
Then $S^+_{M,k}/\mathcal B_{M,k}\to0$ as $k\to\infty$ in $\mathcal P$, so $\log|S_k|=\log|\mathcal B_{M,k}|+o(1)$, and Lemma~\ref{lem:cutcost}\textup{(b)} gives
\[
 \limsup_{\substack{k\to\infty\\ k\in\mathcal P}}\bigl|q^{-k}\log|S_k|+\gamma\lambda_*\bigr|\le C'_S(\epsilon+q^{-M}).
\]
The left side does not depend on $\epsilon$ or $M$. The right side is arbitrarily small: choose first $\epsilon$, then the cuts $h_-$ and $h_+$, and then $M$ large. Hence the left side is zero.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:cut}]
By Lemma~\ref{lem:cutrate}, $-q^{-k}\log|S_k|\to\gamma\lambda_*$ along $\mathcal P$. By Lemma~\ref{lem:cuttrunc}, $\log|S_k/r_k|\to0$. So $r_k$ has the same rate, and $\lambda_R=\lambda_*$ belongs to $\Lambda\subset\Z[1/q]$.
\end{proof}

\paragraph{The coefficient field.}
In Theorem~\ref{th:cut} the coefficients of $R$ lie in the number field $K$, and transcendental numbers enter only through the coordinates of $\eta$, to which \eqref{eq:fd} applies. This restriction cannot be dropped. Let $\theta=(3+4i)/5$ and $f(z)=\sum_{n\ge0}\theta^nz^{q^n}$. Then $(f,1)^t$ satisfies the system with $A=\bigl(\begin{smallmatrix}\theta&z\\0&1\end{smallmatrix}\bigr)$, and \eqref{eq:gauge} holds with $e=1$, $G=\bigl(\begin{smallmatrix}1&f\\0&1\end{smallmatrix}\bigr)$ and $B=\diag(\theta,1)$, so $\theta^k$ is an entry of $U_k$. The number $\theta$ has modulus one and is not a root of unity, since its minimal polynomial $5T^2-6T+5$ is not monic. Hence the powers $\theta^k$, $k\in\mathcal P$, are dense in the unit circle. Choose $k_1<k_2<\cdots$ in $\mathcal P$ with $|\theta^{k_{j+1}}-\theta^{k_j}|\le\tfrac12\exp(-q^{k_j})$ and put $\kappa=\lim_j\theta^{k_j}$. Then $|\theta^{k_j}-\kappa|\le\exp(-q^{k_j})$, while $|\theta^k-\kappa|\ge1$ for infinitely many $k\in\mathcal P$ and $\theta^k=\kappa$ for at most one $k$. The test $U_{11}-\kappa$, which has the complex coefficient $\kappa$, is therefore eventually nonzero on $\mathcal P$, and $-q^{-k}\log|\theta^k-\kappa|$ has no limit there. For a coordinate $\eta_j$ of $\eta$ in place of $\kappa$, \eqref{eq:fd} applied to $\theta^k-Z_j$ gives $|\theta^k-\eta_j|\ge\exp(-C(k+1))$ whenever the left side is nonzero, which excludes such approximation.

\paragraph{A telescoping band.}
For a concrete left accumulation, take $0<x_0<1$ rational and
$B(x)=\id+(x^{-q}-x^{-1})E_{12}$ in dimension two. Since $B(x)=H(x)H(x^q)^{-1}$ with $H(x)=\id-x^{-1}E_{12}$, a change of gauge turns this $B$ into the identity matrix. We use it only because its expansion can be written out completely. Write $u_k=(U_k)_{12}$.
The product telescopes to $u_k=x_k^{-1}-x_0^{-1}$. For
$S_k=1+x_k^{-1}(u_k-x_k^{-1})$, splitting at $o=k-M$ gives exactly
\[
 S_k=1+x_k^{-1}u_o-x_k^{-1-q^{-M}} .
\]
This display is obtained after cancellation. The terms of depth $M$ have the exponents $0$, $-1$ and $-1-q^{-i}$ for $0\le i\le M$. For each $i<M$ there are two terms with the exponent $-1-q^{-i}$, and their values are $x_k^{-1-q^{-i}}$ and $-x_k^{-1-q^{-i}}$. These exponents belong to $\Lambda_M$ although they do not appear in the display, and they accumulate at $-1$ from the left as $M$ grows.
For every fixed cutoff below $-1$, the last two displayed terms are both above
it at sufficiently large depth. Just to the right of $-1$ their sum survives.
After the power $x_k^{-1-q^{-M}}$ is factored out the residual is $x_ou_o-1=-x_o/x_0$.
Thus $\log|x_o u_o-1|=-(q^{k-M}-1)\gamma$.
This accounts for the $q^{-M}q^k$ scale in \eqref{eq:bandcost} even with
complete telescoping. In Lemma~\ref{lem:cutcost} the power factored out is $x_k^\mu$, where $\mu$ is the least element of $\Lambda_M$ in the band, whether or not the terms with that exponent cancel. Here $\mu=-1-q^{-i}$ for some $i\le M$ with $q^{-i}<\epsilon$, so $P_{M,k}(\eta)=-x_{k-i}/x_0$ and $\log|P_{M,k}(\eta)|=-(q^{k-i}-1)\gamma$. Hence $\bigl|\log|P_{M,k}(\eta)|\bigr|\le\gamma\epsilon q^k$, as allowed by \eqref{eq:bandcost}. The rate of $S_k$ is $\log x_0=-\gamma$.

\subsection{Computation of the rate}\label{sec:rate}
Theorem~\ref{th:cut} asserts that the rate exists. The next statement computes it. Its proof takes the existence of the limit from Theorem~\ref{th:cut} and does not prove it again.

\begin{theorem}[Computation of the rate]\label{th:rate}
There is an algorithm which, given the input of Theorem~\ref{th:eff} and a test $R\in K[x,x^{-1},v,U,Z]$ with coefficients in the computed field $K$, where $Z$ is evaluated at $\eta$,
\begin{enumerate}
\item[\textup{(i)}] decides whether $r_k=R(x_k,v_k,U_k,\eta)$ vanishes for every $k\in\mathcal P$;
\item[\textup{(ii)}] if it does not, returns the number $\lambda_R\in\Z[1/q]$ for which $-q^{-k}\log|r_k|\to\gamma\lambda_R$ along $\mathcal P$.
\end{enumerate}
By Lemma~\ref{lem:period}\textup{(i)} there is no third case. The algorithm returns the limit exactly. It provides no index beyond which $-q^{-k}\log|r_k|$ is within a prescribed distance of the limit. The statement concerns coefficients in $K$ only. By the example in the paragraph on the coefficient field it does not extend to arbitrary complex coefficients.
\end{theorem}
\begin{proof}
\emph{Step 1: identity on an arc.} Let $R_1\in K[x,x^{-1},y,Z]$ and $j_0\ge b$. We decide whether $R_1(x_k,y_k,\eta)=0$ for all $k\in j_0+a\mathbb N_0$. Multiply $R_1$ by a power of $x$ to make it a polynomial. With $\mathcal T=\mathcal N/\delta_{\mathcal T}$ as in the proof of Lemma~\ref{lem:ar}, consider the polynomial map
\[
 \Phi^\sharp(x,Y,\vartheta,Z)=\bigl(x^q,\ \mathcal N(x)Y,\ \delta_{\mathcal T}(x)\vartheta,\ Z\bigr).
\]
Its orbit of $(x_{j_0},y_{j_0},1,\eta)$ consists of the points $(x_k,\vartheta_ky_k,\vartheta_k,\eta)$ with $\vartheta_k=\prod_{j_0\le i<k}\delta_{\mathcal T}(x_i)\ne0$. Let $V=\vartheta^{\deg_yR_1}R_1(x,Y/\vartheta,Z)$ be the homogenization of $R_1$ in the fiber variables. Then $V$ vanishes at a point of this orbit exactly when $R_1$ vanishes at the corresponding $(x_k,y_k,\eta)$. Let $\Psi$ be the $a$-th iterate of $\Phi^\sharp$. In the polynomial ring $K[x,Y,\vartheta,Z]$, before $Z$ is specialized, form the ideals
\[
 \mathcal I_i=\bigl(V,\Psi^*V,\ldots,(\Psi^*)^iV\bigr),\qquad i\ge0,
\]
and stop at the first $i$ with $(\Psi^*)^{i+1}V\in\mathcal I_i$, tested with a Gr\"obner basis. The chain is ascending, so this occurs by the Noetherian property. Then $\Psi^*\mathcal I_i\subseteq\mathcal I_i$, and every $(\Psi^*)^nV$ lies in $\mathcal I_i$. Hence $R_1$ vanishes on the whole arc exactly when the finitely many generators of $\mathcal I_i$ vanish at $(x_{j_0},y_{j_0},1,\eta)$. The point $(x_{j_0},y_{j_0})$ is computed exactly in $K$. So these are finitely many equalities $P_\ell(\eta)=0$ with explicit $P_\ell\in K[Z]$.

\emph{Step 2: equalities at $\eta$.} The coordinates of $\eta$ are $\xi=v_0F(x_0^e)$ and those of $c=x_0^{-s_0}v_0\widetilde G(x_0)$. So every monomial in $\eta$ is a $K$-linear combination of values at $x_0$ of products of entries of $F(x^e)$ and of $\widetilde G(x)$. The column formed by these entries and the constant $1$ satisfies the block diagonal system in the proof of Lemma~\ref{lem:ar}, and its Kronecker powers satisfy the Kronecker powers of that system. This presents the products as coordinates of power series solutions of explicit systems with invertible rational matrices, in the backward orientation, with computable Taylor coefficients, and convergent at $x_0$. Given such functions $f_1,\ldots,f_n$ and the algebraic point $x_0$, the algorithm of Adamczewski and Faverjon \cite[Algorithme~1.2]{AF18} computes a basis of the space of linear relations over $\A$ between $f_1(x_0),\ldots,f_n(x_0)$. Membership of the coefficient vector of $P_\ell$ in that space decides whether $P_\ell(\eta)=0$.

Steps 1 and 2 with $R_1=R$ and $j_0=b$ settle \textup{(i)}. Assume from now on that $r_k$ survives on $\mathcal P$, and let $\nu=\lambda_R$ be its rate, which exists by Theorem~\ref{th:cut}.

\emph{Step 3: finitely many candidates.} Let $\mathbf m$ be the column of all monomials $y^IZ^{I'}$ with $|I|\le\deg_yR$ and $|I'|\le\deg_ZR$, of length $n_{\mathbf m}$. The fiber update induces $\mathbf m(y_{k+1},\eta)=\mathcal S(x_k)\,\mathbf m(y_k,\eta)$ with a computable matrix $\mathcal S$ over $K(x)$ that is regular along the orbit, and $r_k=\varrho(x_k)\,\mathbf m(y_k,\eta)$ for the row $\varrho$ of coefficients of $R$. For each integer $j\ge0$, the shift $aj$ is a multiple of $a$, so $k+aj\in\mathcal P$ whenever $k\in\mathcal P$. Iteration gives
\[
 r_{k+aj}=\varrho_j(x_k)\,\mathbf m(y_k,\eta),\qquad
 \varrho_j(x)=\varrho(x^{q^{aj}})\,\mathcal S(x^{q^{aj-1}})\cdots\mathcal S(x^q)\,\mathcal S(x),
\]
with the empty product for $j=0$. The $n_{\mathbf m}+1$ rows $\varrho_0,\ldots,\varrho_{n_{\mathbf m}}$ satisfy a nontrivial linear relation over $K(x)$, found by linear algebra. Clearing denominators gives polynomials $p_j\in K[x]$, not all zero, with
\begin{equation}
 \sum_jp_j(x_k)\,r_{k+aj}=0\qquad(k\in\mathcal P).
 \label{eq:raterec}
\end{equation}
Discard the zero polynomials. At least two terms remain, since a single term would force $r_{k+aj}=0$ for all large $k$. As $\log|p_j(x_k)|=-\gamma\,\ord_0p_j\,q^k+O(1)$, the $j$-th summand satisfies
\[
 -q^{-k}\log\bigl|p_j(x_k)\,r_{k+aj}\bigr|\ \longrightarrow\ \gamma\bigl(\ord_0p_j+q^{aj}\nu\bigr).
\]
The smallest of these limits is attained for at least two indices. Otherwise one summand of \eqref{eq:raterec} would eventually exceed the sum of the moduli of the others. Therefore $\nu$ belongs to the finite computable set $\mathcal C$ of the numbers
\[
 \frac{\ord_0p_{j'}-\ord_0p_j}{q^{aj}-q^{aj'}},\qquad j\ne j'.
\]
Relations between the entries of the column do not affect this argument.

\emph{Step 4: a computable truncation.} Lemma~\ref{lem:cuttrunc} chooses its truncation order by means of the constant in \eqref{eq:fd}, which is not computed. Here the candidates take its place. Let $m_y=\deg_yR$. Let $u_R$ be the largest magnitude of a negative $x$-exponent occurring in $R$, or zero if no negative $x$-exponent occurs. Let $h_G$ bound the pole order of $G^{-1}$ as in the proof of Lemma~\ref{lem:tri}. Let $S_J(x,U,Z)$ be obtained from $R$ by substituting $v=cU\,G(x)^{-1}$, with $c$ expressed by the variables $Z$, and replacing $G^{-1}$ by its Laurent terms of degree less than $J$. In the telescoped difference each term contains one factor $O_J(|x_k|^J)$, at most $m_y$ entries of $U_k$, each of modulus at most $\exp(b_0q^k)$ by Lemma~\ref{lem:ar}, at most $m_y$ entries of $G^{-1}$ or of its truncation, each $O_J(|x_k|^{-h_G})$, and a power of $x_k$ of modulus at most $|x_k|^{-u_R}$. Hence, for any rational number $B_R>b_0m_y+\gamma(u_R+h_Gm_y)$,
\[
 \bigl|S_J(x_k,U_k,\eta)-r_k\bigr|\le C_{R,J}\exp\bigl((B_R-\gamma J)q^k\bigr),
\]
and $B_R$ does not depend on $J$. Choose an integer $J\ge0$ with $\gamma J-B_R>\gamma\max\mathcal C$. Since $|r_k|=\exp(-\gamma\nu q^k+o(q^k))$ and $\nu\le\max\mathcal C$, we get $S_J(x_k,U_k,\eta)/r_k\to1$ on $\mathcal P$. So $S=S_J$ has the property of Lemma~\ref{lem:cuttrunc}, and its coefficients are computed by Laurent division from the coefficients of $\widetilde G$. Lemmas~\ref{lem:cutsupport}--\ref{lem:cutrate} apply to this $S$, and $\nu=\lambda_*$.

\emph{Step 5: cuts.} Keep the notation $L$, $n_B$, $\mathcal A$, $J_0$, $E$, $\Lambda$ of Lemma~\ref{lem:cutsupport} for this $S$, and $u_{\max}=\max(\{0\}\cup\mathcal A)$. For $n\ge0$ let $E^{(n)}=\{0\}\cup\{-u/q^j:u\in\mathcal A,\ 1\le j\le n\}$ and let $\Lambda^{(n)}$ be the sum of $J_0$ and $L(n_B-1)$ copies of $E^{(n)}$. This is a finite subset of $\Lambda$, and every point of $\Lambda$ is within $\epsilon_n=L(n_B-1)u_{\max}q^{-n-1}$ of it. A rational number $h$ is certified to lie off the support, with $\dist(h,\Lambda)\ge\delta_h>0$, as soon as $\dist(h,\Lambda^{(n)})-\epsilon_n\ge\delta_h$ for some $n$. Since $\Lambda$ is closed, every rational $h\notin\Lambda$ is certified in this way for large $n$. For a certified cut choose $M$ with $Lu_{\max}q^{-M-1}<\delta_h$. This depth is admissible as $M_h$ in Lemma~\ref{lem:cutprefix}. Expanding $U_k=U_{k-M}B(x_{k-M})\cdots B(x_{k-1})$ with $x_{k-j}=x_{k-M}^{q^{M-j}}$ writes the prefix as
\[
 \Pi_{M,k}(h)=T_h(x_{k-M},U_{k-M},\eta)
\]
for an explicit Laurent polynomial $T_h$ over $K$. For $k\in\mathcal P$ the index $k-M$ runs through the class of $b-M$ modulo $a$. Put
\[
 j_M=\min\{\,j\ge b:\ j\equiv b-M\pmod a\,\}
\]
and apply Steps 1 and 2 to $T_h$ on the arc $j_M+a\mathbb N_0$, starting from the exactly computed point $(x_{j_M},y_{j_M})$. By Lemma~\ref{lem:period}\textup{(i)}, $T_h$ vanishes on this whole arc or at only finitely many of its points. Call the cut \emph{dead} in the first case and \emph{surviving} in the second. This is the alternative of Lemma~\ref{lem:cutprefix} for the stabilized prefix, and by that lemma it does not depend on the admissible depth.

Every cut $h<\lambda_*$ off the support is dead, by the definition of $\lambda_*$ as an infimum. Every cut $h>\lambda_*$ off the support survives. For $h$ in the gap to the right of $\lambda_*$ this is part of Lemma~\ref{lem:cutprefix}. For a larger $h$ take $\epsilon$, $h_-$, $h_+$ as in that lemma and a depth $M$ admissible for $h_-$, $h_+$ and $h$. Then
\[
 \Pi_{M,k}(h)=\Pi_{M,k}(h_-)+\mathcal B_{M,k}+\mathcal E_{M,k},
\]
where $\mathcal E_{M,k}$ collects the displayed terms with exponents between $h_+$ and $h$. The first term eventually vanishes. The tail estimate in the proof of Lemma~\ref{lem:cutrate} applies to every subset of the tail, hence to $\mathcal E_{M,k}$. Comparing it with the lower bound for $|\mathcal B_{M,k}|$ in Lemma~\ref{lem:cutcost}\textup{(b)} gives $|\mathcal E_{M,k}|/|\mathcal B_{M,k}|\to0$ for $\epsilon$ sufficiently small and then $M$ sufficiently large. Thus the prefix is eventually nonzero. These choices of width and depth belong to the proof of correctness. The algorithm uses only the depth attached to each certified cut.

Consequently a dead cut $h_1$ and a surviving cut $h_2$ satisfy $h_1<\nu<h_2$. The complement of $\Lambda$ is dense, so certified cuts of both kinds exist arbitrarily close to $\nu$. Enumerate the rational numbers, certify and classify cuts as above, interleaving all these computations, and stop when a dead cut $h_1$ and a surviving cut $h_2$ have been found for which the interval $(h_1,h_2)$ contains exactly one element of $\mathcal C$. That element is $\nu$, and the algorithm returns it.

\emph{What is computed.} The constants of \eqref{eq:fd} and of Lemmas~\ref{lem:cutcost} and~\ref{lem:cutrate}, and the widths and depths of the preceding paragraph, enter the proof that the output is correct. The algorithm never evaluates them. It uses the existence of the limit, which is Theorem~\ref{th:cut}. That theorem was proved above without reference to this algorithm. Of the two promises of Theorem~\ref{th:eff} only the finiteness of the value is used here.
\end{proof}

\paragraph{The telescoping band again.}
For the matrix $B(x)=\id+(x^{-q}-x^{-1})E_{12}$ and the test $S_k=1+x_k^{-1}(u_k-x_k^{-1})=1-x_0^{-1}x_k^{-1}$ of the paragraph above, Step~3 can be carried out by hand. The quotient $S_{k+a}/S_k$ is the value at $x_k$ of $(1-x_0^{-1}x^{-q^a})/(1-x_0^{-1}x^{-1})$. Clearing denominators gives the two-term relation \eqref{eq:raterec} with $p_0=x_0^{-1}-x^{q^a}$ and $p_1=x^{q^a-1}(x-x_0^{-1})$, of orders $0$ and $q^a-1$ at zero. The two limits $\nu$ and $q^a-1+q^a\nu$ agree only for $\nu=-1$. So $\mathcal C=\{-1\}$, in agreement with the rate $\log x_0=-\gamma$ found there.

\section{The auxiliary polynomials}\label{sec:contact}
In this section we construct the polynomials $Q_k$ of Section~\ref{sec:mechanism}. Their values at $\xi$ are small because an auxiliary function vanishes to high order at $x=0$. Theorem~\ref{th:cut} then shows that these values have an exact exponential rate.

Let $W$ be the variety of Lemma~\ref{lem:period} and let $\mathcal R=K[x,y]/I_K$ be its coordinate ring over $K$, where $y=(v,\operatorname{vec}U)$. By Lemma~\ref{lem:period}\textup{(ii)}, $\mathcal R$ is a domain, $K[x]$ injects into it, and every element of $I_K$ vanishes at $(x_k,y_k)$ for every $k\in\mathcal P$. So an element of $\mathcal R$ has a well-defined value at each of these points, and an identity in $\mathcal R$ holds at each of them. Let $\mathcal R_l$ be the $K[x]$-submodule of $\mathcal R$ generated by the monomials in $y$ of total degree at most $l$.

\begin{lemma}\label{lem:module}
Each $\mathcal R_l$ is finite free of positive rank $h_l$. For each fixed $d$, $h_{l+d}/h_l\to1$ as $l\to\infty$.
\end{lemma}
\begin{proof}
Finite generation is immediate and torsion-freeness follows from the domain property. Apply the finite module structure theorem over the PID $K[x]$. Localizing at $K(x)$ gives the usual degree filtration on a quotient of $K(x)[y]$. Its associated graded algebra is generated by the degree-one initial variables (allowing zero generators). By the Hilbert polynomial theorem for a standard graded algebra over a field \cite[Proposition~10.58.7 and Example~10.58.9]{Stacks}, the dimensions of its graded pieces agree eventually with a polynomial. Summing gives the same assertion for the cumulative dimensions. Equivalently its Hilbert series for cumulative dimensions is a polynomial divided by a power of $1-t$. The cumulative dimensions are positive and nondecreasing. The polynomial is either a positive constant or has positive leading coefficient, which proves the limit.
\end{proof}

We fix an integer $b_1>2b_0$, where $b_0$ is the constant of Lemma~\ref{lem:ar}. It does not depend on the integer $d$ of the next statement.

\begin{proposition}\label{prop:aux}
For every integer $d\ge2$ there is an integer $l\ge0$ such that, for every sufficiently large integer $m$, there exist polynomials $P_0,\ldots,P_{d-1}\in K[x,y]$, not all in $I_K$, and a real number $\lambda\ge\gamma dm/3$ with the following properties. Put $Q_k(T)=\sum_{j<d}P_j(x_k,y_k)T^j\in K[T]$.
\begin{enumerate}
\item[\textup{(i)}] For all sufficiently large $k\in\mathcal P$ the polynomial $Q_k$ is not zero, and as $k\to\infty$ in $\mathcal P$
\begin{equation}
 |Q_k(\xi)|=\exp(-\lambda q^k+o(q^k)).
 \label{eq:two}
\end{equation}
\item[\textup{(ii)}] For all sufficiently large $k\in\mathcal P$ there is a positive integer $D_k$ with $\widehat Q_k=D_kQ_k\in\OK[T]$ and
\begin{equation}
 D_k,\quad B_k:=\max(1,\max_{\sigma:K\hookrightarrow\C}H(\sigma\widehat Q_k))
          \ \le \exp(b_1m q^k).
 \label{eq:cleared}
\end{equation}
\end{enumerate}
\end{proposition}
The integer $l$, the polynomials $P_j$, the number $\lambda$ and the index from which \textup{(i)} and \textup{(ii)} hold depend on $d$ and $m$. The constant $b_1$ does not.
\begin{proof}
The entries of the column $F(x^e)$ are power series in $x$ with coefficients in $K$, convergent on a disk that contains $x_0$. By \eqref{eq:row},
\[
 v_kF(x_k^e)=\xi\qquad(k\ge0).
\]
The auxiliary function will be $\sum_{j<d}P_j\cdot(vF(x^e))^j$. It is a polynomial in $y$ whose coefficients are power series in $x$, and by the last display its value at $(x_k,y_k)$ is $Q_k(\xi)$.

\emph{Choice of $l$ and of bases.} By Lemma~\ref{lem:module} choose $l$ with $h_{l+d-1}\le3h_l/2$. Let $e_1,\ldots,e_{h_l}$ be a basis of $\mathcal R_l$ over $K[x]$ and let $e'_1,\ldots,e'_{h'}$, with $h'=h_{l+d-1}$, be a basis of $\mathcal R_{l+d-1}$ over $K[x]$. Fix polynomials in $K[x,y]$ representing these classes and denote them by the same letters.

\emph{The linear system.} The unknowns are polynomials $p_{ji}\in K[x]$ of degree at most $m$, for $j<d$ and $i\le h_l$. They have $d(m+1)h_l$ coefficients in all. Put $P_j=\sum_ip_{ji}e_i$. For a multi-index $\beta$ on the entries of $v$ we have the expansion
\[
 \bigl(vF(x^e)\bigr)^j=\sum_{|\beta|=j}\frac{j!}{\beta!}\,v^\beta\,F(x^e)^\beta .
\]
For $|\beta|\le d-1$ the class of $e_iv^\beta$ belongs to $\mathcal R_{l+d-1}$. So there are unique polynomials $t_{i\beta s}\in K[x]$ with
\begin{equation*}
 e_i\,v^\beta\equiv\sum_{s\le h'}t_{i\beta s}(x)\,e'_s\pmod{I_K}. \tag{$*$}
\end{equation*}
Define the power series
\[
 c_s(x)=\sum_{j<d}\ \sum_{i\le h_l}\ \sum_{|\beta|=j}\frac{j!}{\beta!}\;p_{ji}(x)\,t_{i\beta s}(x)\,F(x^e)^\beta\in K[[x]]\qquad(s\le h').
\]
They are the coordinates of $\sum_{j<d}P_j\cdot(vF(x^e))^j$ in the basis $e'_1,\ldots,e'_{h'}$ of the free $K[[x]]$-module $\mathcal R_{l+d-1}\otimes_{K[x]}K[[x]]$, and each $c_s$ depends $K$-linearly on the unknown coefficients. Put $N=\lfloor dm/2\rfloor$ and require that
\[
 c_s(x)\equiv0\pmod{x^N}\qquad(s\le h').
\]
We call these the \emph{contact equations} of order $N$. They are $Nh_{l+d-1}$ homogeneous linear equations over $K$, and
\[
 Nh_{l+d-1}\le\frac{dm}2\cdot\frac{3h_l}2<d(m+1)h_l .
\]
So there is a solution with not all $p_{ji}$ equal to zero. We call it the \emph{auxiliary row}. Since $e_1,\ldots,e_{h_l}$ is a basis, the class of $P_j$ in $\mathcal R$ is then nonzero for at least one $j$, that is, $P_j\notin I_K$.

\emph{The polynomials $Q_k$ are not zero.} Let $P_j\notin I_K$. By Lemma~\ref{lem:period}\textup{(ii)}, $I_K=I_\C\cap K[x,y]$, so $P_j$ vanishes at only finitely many of the points $(x_k,y_k)$ with $k\in\mathcal P$. For all large $k\in\mathcal P$ the coefficient $P_j(x_k,y_k)$ of $Q_k$ is therefore nonzero. As $Q_k$ has algebraic coefficients and $\xi$ is transcendental, $Q_k(\xi)\ne0$.

\emph{The upper bound.} Let $k\in\mathcal P$. Every element of $I_K$ vanishes at $(x_k,y_k)$, so $(*)$ gives $e_i(x_k,y_k)\,v_k^\beta=\sum_st_{i\beta s}(x_k)\,e'_s(x_k,y_k)$. Together with $v_kF(x_k^e)=\xi$ this yields
\[
 Q_k(\xi)=\sum_{j<d}P_j(x_k,y_k)\bigl(v_kF(x_k^e)\bigr)^j=\sum_{s\le h'}c_s(x_k)\,e'_s(x_k,y_k).
\]
Each $c_s$ converges on a closed disk containing all the points $x_k$ and is divisible by $x^N$. Hence $|c_s(x_k)|\le C_{m,d,l}|x_k|^N$. The polynomials $e'_s$ do not depend on $m$, and by Lemma~\ref{lem:ar} the coordinates of $(x_k,y_k)$ have absolute value at most $\exp(b_0q^k)$. So $|e'_s(x_k,y_k)|\le\exp(C_{d,l}q^k+O_{d,l}(1))$, where $C_{d,l}$ is $b_0$ times the largest total degree of the $e'_s$. Thus
\[
 \log |Q_k(\xi)|\le(-\gamma N+C_{d,l})q^k+O_{m,d,l}(1)\qquad(k\in\mathcal P).
\]
Since $N\ge dm/2-1$ and $C_{d,l}$ does not depend on $m$, we have $\gamma N-C_{d,l}\ge\gamma dm/3$ for all large $m$.

\emph{The rate.} Apply Theorem~\ref{th:cut} to the test
\[
 R=\sum_{j<d}P_j(x,y)\,Z_0^j\in K[x,v,U,Z],
\]
for which $r_k=Q_k(\xi)$. It survives on $\mathcal P$ by what was shown above. Hence $-q^{-k}\log|Q_k(\xi)|$ has a limit $\lambda=\gamma\lambda_R$ along $\mathcal P$, which is \eqref{eq:two}, and the upper bound gives $\lambda\ge\gamma N-C_{d,l}\ge\gamma dm/3$.

\emph{Heights.} Let $c_l$ be the largest total degree of the polynomials $e_i$. Then each $P_j$ has total degree at most $m+c_l$ in $(x,y)$. Let $e_0\ge1$ be an integer such that $e_0P_j$ has coefficients in $\OK$ for every $j$, and put $D_k=e_0d_k^{m+c_l}$ with $d_k$ as in Lemma~\ref{lem:ar}. As in the proof of Lemma~\ref{lem:cutcost}, a monomial of degree at most $m+c_l$ in the coordinates of $(x_k,y_k)$, multiplied by $d_k^{m+c_l}$, is a product of $m+c_l$ algebraic integers of house at most $\exp(b_0q^k)$. Therefore $\widehat Q_k=D_kQ_k$ has coefficients in $\OK$, and
\[
 D_k,\ B_k\le C\exp\bigl(b_0(m+c_l)q^k\bigr)
\]
with $C$ independent of $k$. Assume in addition that $m\ge c_l+1$. Then $b_0(m+c_l)\le2b_0m-b_0<b_1m$, and \eqref{eq:cleared} holds for all large $k$.
\end{proof}

\section{Proof of the main theorems}\label{sec:transfer}
We now carry out the resultant argument of Section~\ref{sec:mechanism}. For $P\in K[T]$ write $\house(P)=\max(1,\max_\sigma H(\sigma P))$, where $\sigma$ runs over the embeddings of $K$ in $\C$, and write $P(\xi)$ for the value at the fixed embedding. If $k<k'$ are consecutive elements of the progression $\mathcal P$ of Lemma~\ref{lem:period}, then $q^{k'}=q^aq^k$. Fix a rational number $g$ with $0<g<\gamma$, by a certified comparison, and an integer
\[
 A_*\ge\max(2,\,12Db_1/g).
\]
The quantities $q$, $a$, $K$, $D$, $\gamma$, $b_0$, $b_1$, $g$ and $A_*$ are now fixed. They depend only on the function and the point, and not on the degree $s$ below. All of them are computed exactly except $\gamma$, which is known to any precision.

\begin{proposition}\label{prop:res}
There exists $C_1>0$ independent of $s$ such that for every $s\ge1$ there is $c_s>0$ with $|P(\xi)|\ge c_s\house(P)^{-C_1s}$ for all $P\in\OK[T]$ of degree $s$ irreducible over $K$. One may take $C_1=D-1+6q^aDA_*$.
\end{proposition}
\begin{proof}
\emph{The auxiliary polynomials.} Fix $s\ge1$ and put $d=A_*s$, so that $d\ge2$. Apply Proposition~\ref{prop:aux} with this $d$ and with some admissible $m$. It provides polynomials $Q_k$ of degree less than $d$, a number $\lambda$, and integers $D_k$ with $\widehat Q_k=D_kQ_k\in\OK[T]$. Put $\beta_0=b_1m$. Since $A_*\ge12Db_1/g$ and $g<\gamma$,
\[
 \lambda\ge\frac{\gamma dm}3=\frac{\gamma A_*sm}3\ge4Ds\beta_0 .
\]
All these objects depend on $s$, and none depends on the polynomial $P$ considered below. Write $u=q^k$. By Proposition~\ref{prop:aux} there is $k_0\in\mathcal P$ such that for all $k\in\mathcal P$ with $k\ge k_0$ the polynomial $Q_k$ is not zero and
\[
 e^{-5\lambda u/4}\le |Q_k(\xi)|\le e^{-3\lambda u/4},\qquad D_k\le e^{\beta_0u},\qquad B_k\le e^{\beta_0u}.
\]
For these $k$ the polynomial $\widehat Q_k$ is not constant. Indeed, suppose that it is a constant $\varkappa$. Then $\varkappa$ is a nonzero element of $\OK$ whose conjugates have absolute value at most $B_k$, so its norm gives $|\varkappa|\ge B_k^{1-D}\ge e^{-(D-1)\beta_0u}$. On the other hand $|\varkappa|=D_k|Q_k(\xi)|\le e^{(\beta_0-3\lambda/4)u}$. This forces $3\lambda/4\le D\beta_0$, contrary to $\lambda\ge4D\beta_0$. So $t=\deg\widehat Q_k$ satisfies $1\le t\le d-1$.

\emph{The choice of $k$.} Let $P\in\OK[T]$ be irreducible over $K$ of degree $s$, and put $H=\house(P)$. Assume that $H\ge H_0$, where $H_0$ is so large that $(4Dd/\lambda)\log H_0\ge q^{k_0}$; further conditions on $H_0$ are imposed below. Let $k$ be the least element of $\mathcal P$ with $k\ge k_0$ and $u=q^k\ge(4Dd/\lambda)\log H$. If $k>k_0$, then $k-a$ belongs to $\mathcal P$, is at least $k_0$ and violates the last inequality, so $u<q^a(4Dd/\lambda)\log H$. If $k=k_0$, then $u\le(4Dd/\lambda)\log H$ by the choice of $H_0$. In both cases
\begin{equation}
 (4Dd/\lambda)\log H\le u\le q^a(4Dd/\lambda)\log H .
 \label{eq:scale}
\end{equation}
Since $P$ is irreducible, either $P$ and $\widehat Q_k$ are coprime in $K[T]$ or $P$ divides $\widehat Q_k$.

\emph{Coprime branch.} The resultant $\varrho$ of $P$ and $\widehat Q_k$ is a nonzero element of $\OK$. It is the determinant of the Sylvester matrix, formed by the coefficients of the $t$ polynomials $T^iP$, $i<t$, and of the $s$ polynomials $T^i\widehat Q_k$, $i<s$, with the columns in ascending order of the powers of $T$. Add to the first column the $j$-th column multiplied by $\xi^{j-1}$, for $2\le j\le s+t$. The determinant is unchanged, and the first column now consists of the numbers $\xi^iP(\xi)$ and $\xi^i\widehat Q_k(\xi)$. Expanding along this column, and bounding each cofactor by Hadamard's inequality, we get
\[
 |\varrho|\le C_{s,d,\xi}\bigl(H^{t-1}B_k^s|P(\xi)|+H^t B_k^{s-1}|\widehat Q_k(\xi)|\bigr).
\]
At each of the other embeddings $\sigma$ the ordinary expansion of the determinant gives $|\sigma(\varrho)|\le C_{s,d}H^tB_k^s$. The norm of $\varrho$ is a nonzero integer. Hence
\[
 1\le C_{s,d,\xi,K}\big(H^{Dt-1}B_k^{Ds}|P(\xi)|
            +H^{Dt}B_k^{Ds-1}D_k|Q_k(\xi)|\big).
\]
Consider the second term. We have $B_k^{Ds-1}D_k\le e^{Ds\beta_0u}$, $|Q_k(\xi)|\le e^{-3\lambda u/4}$ and $Ds\beta_0\le\lambda/4$. By the lower bound for $u$ in \eqref{eq:scale}, $e^{-\lambda u/2}\le H^{-2Dd}$. So the second term is at most
\[
 C_{s,d,\xi,K}\,H^{D(d-1)}e^{-\lambda u/2}\le C_{s,d,\xi,K}\,H^{-D(d+1)},
\]
which is less than $1/2$ if $H_0$ is large enough. Then the first term is at least $1/2$. With $t\le d-1$, $B_k^{Ds}\le e^{Ds\beta_0u}\le e^{\lambda u/4}$ and the upper bound for $u$ in \eqref{eq:scale}, which gives $e^{\lambda u/4}\le H^{q^aDd}$, we obtain
\[
 |P(\xi)|\ge c_{s,d,\xi,K}\,H^{-D(d-1)-q^aDd}\ge c_{s,d,\xi,K}\,H^{-Dd(1+q^a)} .
\]

\emph{Common-factor branch.} Now $Q_k=PV$ with $V\in K[T]$ of degree at most $d-1$, and $V(\xi)\ne0$ because $Q_k(\xi)\ne0$. For a polynomial $V=A\prod(T-\zeta_i)$ with complex coefficients let $M(V)=|A|\prod\max(1,|\zeta_i|)$ be its Mahler measure. It is multiplicative, $H(V)\le2^{\deg V}M(V)$ by the expression of the coefficients as symmetric functions of the roots, and $M(V)\le\sqrt{\deg V+1}\,H(V)$ by Jensen's formula. Since $M(P)\ge|\lc(P)|$,
\[
 |V(\xi)|\le C_{d,\xi}H(V)\le C_{d,\xi}\frac{M(Q_k)}{M(P)}\le C_{d,\xi}\frac{H(Q_k)}{|\lc(P)|}
                  \le C_{d,\xi} B_k H^{D-1},
\]
with constants $C_{d,\xi}$ that change from one inequality to the next. The last step uses $H(Q_k)\le H(\widehat Q_k)\le B_k$, which holds because $D_k\ge1$, and $|\lc(P)|\ge H^{1-D}$, which holds because $\lc(P)$ is a nonzero element of $\OK$ whose conjugates have absolute value at most $H$. With the lower bound for $|Q_k(\xi)|$ this gives
\[
 |P(\xi)|=\frac{|Q_k(\xi)|}{|V(\xi)|}\ge c_{d,\xi}\,H^{-(D-1)}e^{-(5\lambda/4+\beta_0)u}.
\]
By the upper bound for $u$ in \eqref{eq:scale} and $\beta_0\le\lambda/(4Ds)$,
\[
 \Bigl(\frac{5\lambda}4+\beta_0\Bigr)u\le\Bigl(\frac{5\lambda}4+\frac{\lambda}{4Ds}\Bigr)q^a\,\frac{4Dd}{\lambda}\log H
 =q^a\Bigl(5Dd+\frac ds\Bigr)\log H\le6q^aDd\log H .
\]
Hence $|P(\xi)|\ge c_{d,\xi}\,H^{-(D-1)-6q^aDd}$.

\emph{Conclusion.} In both branches the number $\lambda$ has disappeared from the exponent, because $u$ was chosen proportional to $(d/\lambda)\log H$. With $d=A_*s$ the exponents of $H$ in the two branches are at most $DA_*s(1+q^a)$ and $D-1+6q^aDA_*s$. Both are at most $(D-1+6q^aDA_*)s$, which gives the stated value of $C_1$ for $H\ge H_0$. There are only finitely many $P\in\OK[T]$ of degree $s$ with $\house(P)<H_0$, and $P(\xi)\ne0$ for each of them. Decreasing $c_s$ takes care of these.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Let an integer polynomial of degree $n\ge1$ have leading coefficient $A$ and factor as $P=A\prod_{i=1}^j R_i$ over $K$ with monic irreducibles repeated by multiplicity. At any finite place the polynomial Gauss norm is multiplicative (scale to primitive local polynomials and reduce their product). Each monic factor has norm at least one. Therefore $\|R_i\|_v\le\|P/A\|_v\le |A|_v^{-1}$, so $P_i=AR_i\in\OK[T]$. Under every embedding the corresponding monic measures are at least one and multiply to $M(P)/|A|$. Thus $\house(P_i)\le2^n\sqrt{n+1}H(P)$. Apply Proposition~\ref{prop:res} and use $P=A^{1-j}\prod P_i$, $|A|\le H(P)$, $j\le n$, $\sum\deg P_i=n$. This gives the claimed exponent with $C=C_1+1$. Take the minimum of the finitely many prefactors for all degrees up to $n$, including constant polynomials.

For real $\xi$, the $(H+1)^{n+1}$ distinct values with coefficients from $0$ to $H$ lie in an interval of length $O_{\xi,n}(H)$. Two differ by $O_{\xi,n}(H^{-n})$. For nonreal $\xi$ they lie in a square of side $O_{\xi,n}(H)$, giving a difference $O_{\xi,n}(H^{-(n-1)/2})$ for $n\ge2$ by subdivision. The differences tend to zero in these ranges, hence give infinitely many polynomials. Together with the upper bounds these inequalities give strictly positive finite $S$-type.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:eff}]
The preceding proof is the proof of correctness. The algorithm performs the following computations in this order.
\begin{enumerate}
\item[\textup{1.}] From the input: the cleared system, the solution to any order with its majorant, and the integer $J$, the row and the jet system of Lemma~\ref{lem:jet}.
\item[\textup{2.}] By the search in Lemma~\ref{lem:tri}: $e$, $\Theta$, $s_0$, $\widetilde G$, the radius $\rho_G$, the point $x_0$, the row $v_0$, the field $K$ and its degree $D$.
\item[\textup{3.}] By the search in Lemma~\ref{lem:period}: an admissible prime, the entrance index $b$, the return length $n_0$, the order $n_1$ and the modulus $a=n_0n_1$.
\item[\textup{4.}] A rational number $H_0$ as in \eqref{eq:H0}, an integer $b_0>2DH_0$ and an integer $b_1>2b_0$.
\item[\textup{5.}] A rational number $g$ with $0<g<\gamma$ and an integer $A_*\ge\max(2,12Db_1/g)$.
\end{enumerate}
It returns $a$, $b$ and
\begin{equation}
 \boxed{\,C=D+1+6q^aDA_*\,}
 \label{eq:C}
\end{equation}
Each step is a finite computation or a search that halts, by the lemmas quoted. Proposition~\ref{prop:res} holds with $C_1=D-1+6q^aDA_*$, and the proof of Theorem~\ref{th:main} gives the inequality with the exponent $(C_1+1)n$. Since $H(P)\ge1$ and $C=C_1+2$, the inequality holds with $C$. The argument thus leaves one unit to spare in \eqref{eq:C}.

The two promises are used as follows. Finiteness of the value identifies it with the constant term in Lemma~\ref{lem:jet}. Transcendence gives $Q_k(\xi)\ne0$ in Proposition~\ref{prop:aux}. Neither is tested by the algorithm.

Several quantities in the proof are not computed, and none of them occurs in \eqref{eq:C}. The rate $\lambda$ of the auxiliary row cancels from both exponents in Proposition~\ref{prop:res} through \eqref{eq:scale}. The level $l$, the parameter $m$, the bases and their representatives, the row, the constant $C_L$ of \eqref{eq:fd}, the constants of Lemmas~\ref{lem:cuttrunc}--\ref{lem:cutrate}, the entrance indices and the last zeros of tests affect only the prefactors $c_s$ and $c_n$ and the thresholds on the height. The progression is the one computed in step~3, and at no point is $a$ replaced by a multiple that depends on a test.
\end{proof}

\subsection{Amou's alternative endpoint}
Amou \cite[Lemma~2, pp.~134--135]{Amou} treats a complex $\omega$, an algebraic $z_*$ with $0<|z_*|<1$, and $R_j\in\OK[z,T]$ of $T$-degree at most $m_0$. Write $\chi=[K(z_*):\Q]$, $b_*=\log M(z_*)/[\Q(z_*):\Q]$ with the measure of the primitive minimal polynomial. For an eventually increasing scale $\varphi_j\to\infty$ of successive limsup ratio $\delta<\infty$, the hypotheses are $\log L(R_j)=o(\varphi_j)$ (coefficient length over the embeddings), $\deg_z R_j\le(1+o(1))\varphi_j$, and $\log|R_j(z_*,\omega)|=-(\log E+o(1))\varphi_j$. If $\log E>b_*\chi s$, the conclusion is
\[
 w_s(\omega)\le \delta m_0\chi\,\frac{\log E}{\log E-b_*\chi s}+s-1 .
\]

Use $z_*=1/2$, $\omega=\xi$, and enumerate in increasing order a tail of the progression on which $\widehat Q_k(\xi)\ne0$. For $u=q^k$, the integral-basis coordinates of each coefficient of $\widehat Q_k$ have absolute value at most $C_K e^{\beta_0 u}$. Put
\[
 n_k=\left\lceil\frac{\log D_k+\beta_0u+\log(2\max(1,C_K))}{\log 2}\right\rceil .
\]
Represent each coordinate by signed binary digits, replacing $2^h$ by $z^{n_k-h}$, and recombine using the integral basis. The resulting $R_k$ specializes at $1/2$ to $2^{-n_k}\widehat Q_k$. The digits have absolute value at most one, so $L(R_k)=O_{K,d}(n_k+1)$. Also $L(R_k)\ge1$, since a nonzero algebraic integer coefficient has a conjugate of modulus at least one. Its $z$-degree is at most $n_k\le2\beta_0u/\log2+O(1)$, and its $T$-degree is at most $d-1$. Consequently take
\[
 \varphi=2\beta_0u/\log2,\quad \delta=q^a,\quad
 \log E=(\lambda+\beta_0)\log2/(2\beta_0).
\]
The scale is increasing even if the denominators oscillate. The value estimate follows from \eqref{eq:two} and the cancellation of $\log D_k$ in $n_k\log2$. Here $b_*=\log2$, $\chi=D$, and $\lambda\ge4Ds\beta_0$ makes the quotient in Amou's conclusion at most two. Thus $w_s(\xi)\le2q^a(d-1)D+s-1$. This supplies an independent arithmetic endpoint once the two-sided auxiliary estimate is known. With $d=A_*s$ it reads $w_s(\xi)<(2q^aDA_*+1)s$, in terms of the same computed quantities. An inequality $w_s(\xi)<W$ leaves only finitely many $P\in\Z[T]$ of degree at most $s$ with $|P(\xi)|\le H(P)^{-W}$, and no value $P(\xi)$ with $P\ne0$ is zero. So this route gives the inequality of Theorem~\ref{th:eff} with the smaller coefficient $2q^aDA_*+1$. It depends on Amou's lemma, whereas \eqref{eq:C} comes from the transfer proved above.

\section{Consequences}\label{sec:consequences}
\begin{corollary}[Becker's conjecture]\label{cor:auto}
An irrational real number with automatic digits in an integer base $\beta\ge2$ is an $S$-number.
\end{corollary}
\begin{proof}
Let the digits be $q$-automatic. An indexing shift preserves automaticity, and we may write the fractional part as $\beta^{-1}\sum_{n\ge0}a_n\beta^{-n}$. For each of the finitely many sequences $u$ in the $q$-kernel take $F_u(z)=\sum_{n\ge0}u_n z^n$. Splitting into residue classes gives $F_u(z)=\sum_{j=0}^{q-1}z^jF_{u_{qn+j}}(z^q)$, where the subscript denotes the sequence in $n$. Let $m$ be the kernel size and $V_j$ the $\A(z)$-span of the $F_u(z^{q^j})$. The identities give $V_j\subseteq V_{j+1}$. Hence the first $m+1$ iterates of $f(z)=\sum_{n\ge0}a_nz^n$, starting with $f$ itself, lie in $V_m$ and are linearly dependent since $\dim V_m\le m$. This works even for a singular transition matrix. Clear denominators in the relation. If it starts at index $i_0>0$, separate powers modulo $q^{i_0}$ and retain a residue with nonzero first coefficient. This gives a scalar Mahler equation for $f$. For $N_0+\beta^{-1}f(z)$, where $N_0$ is the integer part, use the first $m+2$ iterates in $V_{m+1}+\A(z)\cdot1$, of dimension at most $m+1$. The series converges at $1/\beta$. Irrational automatic numbers are transcendental by Adamczewski and Bugeaud \cite[Theorem~2]{AB}. Apply Theorem~\ref{th:main}. The automaton base and the expansion base are independent here.
\end{proof}

\begin{corollary}\label{cor:autoeff}
Let $\xi$ be an irrational real number whose digits in an integer base $\beta\ge2$ are generated by a given finite automaton with output reading base-$q$ expansions. A positive integer $C$ with the property of Theorem~\ref{th:eff} for $\xi$ is computable from the automaton, $q$ and $\beta$.
\end{corollary}
\begin{proof}
Use the notation of the preceding proof, and let $F=(F_{u^{(1)}},\ldots,F_{u^{(m)}})^t$ run over the $q$-kernel, which is computed from the automaton, with $u^{(1)}=(a_n)_n$. That proof gives $F(z)=M(z)F(z^q)$ for a matrix $M$ whose entries are sums of powers $z^j$, $0\le j<q$, and $M$ may be singular. Put $f=F_{u^{(1)}}$ and, for $0\le i\le m$, let $\varrho_i(z)$ be the first row of $M(z^{q^i})M(z^{q^{i+1}})\cdots M(z^{q^{m-1}})$, so that $f(z^{q^i})=\varrho_i(z)F(z^{q^m})$. These $m+1$ rows of length $m$ satisfy a nontrivial relation $\sum_ia_i(z)\varrho_i(z)=0$ with $a_i\in\Z[z]$, found by linear algebra, and then $\sum_ia_i(z)f(z^{q^i})=0$. Let $i_0$ be the least index with $a_{i_0}\ne0$. If $i_0>0$, write $a_i(z)=\sum_{0\le\ell<q^{i_0}}z^\ell a_{i,\ell}(z^{q^{i_0}})$. Every $f(z^{q^i})$ with $i\ge i_0$ is a series in $z^{q^{i_0}}$, so each residue $\ell$ gives a relation $\sum_ia_{i,\ell}(w)f(w^{q^{i-i_0}})=0$ in the variable $w=z^{q^{i_0}}$. Choose $\ell$ with $a_{i_0,\ell}\ne0$. The result is an equation for $f$ with nonzero first coefficient, and its last nonzero coefficient belongs to a positive iterate because $f\ne0$. Together with the digits $a_0,\ldots,a_{h-1}$ and the point $\alpha=1/\beta$ this is an input of Theorem~\ref{th:eff}. The value $f(1/\beta)$ is finite, and it is transcendental by \cite[Theorem~2]{AB}, since $\xi=N_0+\beta^{-1}f(1/\beta)$ with an integer $N_0$ is irrational. So both promises hold. Finally, for $P\in\Z[T]$ of degree at most $n$ the polynomial $\beta^nP(N_0+T/\beta)$ has integer coefficients, degree at most $n$ and height $O_{n,\beta,N_0}(H(P))$. Hence the inequality for $f(1/\beta)$ gives the inequality for $\xi$ with the same $C$.
\end{proof}

\subsection{A worked computation}\label{sec:worked}
We carry out the construction of Theorem~\ref{th:eff} for the Baum--Sweet series $X$ of Proposition~\ref{prop:bs} at $\alpha=1/2$. The purpose is to exhibit the steps on an example. For this number Proposition~\ref{prop:bs} gives $w_n\le16n$, which is far sharper than the coefficient obtained here.

\emph{Input and normal form.} Take $q=4$, $F=(X(z),X(z^2))^t$, the selector $u=(1,0)$ and
\[
 A(z)=\begin{pmatrix}1+z^3&z\\z^2&1\end{pmatrix},\qquad\det A=1,
\]
which is the matrix called $B$ in the proof of Proposition~\ref{prop:bs}. The cleared form has $d=1$, $t=0$ and $h=1$, and $F_0=(1,1)^t$ satisfies the one consistency equation $F_0=A(0)F_0$. The value $\xi=X(1/2)$ is finite and transcendental by that proposition. The coefficients of $X$ are $0$ and $1$, so $F$ converges on the open unit disk. Since $A$ and $A^{-1}$ are polynomial, every point is regular, and Lemma~\ref{lem:jet} holds with $J=0$ and $v_0=(1,0)$. In Lemma~\ref{lem:tri} the tuple $e=1$, $\Theta=\id$, $s_0=0$ with initial segment $G_0=\id$ is consistent, and the coefficient $1$ of $\det G$ at order zero is the certificate. Here $G(x)=\prod_{j\ge0}A(x^{4^j})$ and $B=\id$. This product converges on the open unit disk and has determinant one there, so we may keep $x_0=1/2$. Thus $K=\Q$, $D=1$, $\gamma=\log2$, $U_k=\id$, and $v_{k+1}=v_kA(x_k)$ with $x_k=2^{-4^k}$.

\emph{The progression.} The matrices $\mathcal T^{\pm1}$ are polynomial with integer coefficients, so $d_*=1$, and the prime $3$ is admissible. The coordinates $U$ are constant, and it suffices to follow $(x,v_1,v_2)$. Modulo $3$ the orbit is
\[
 (2,1,0),\ (1,0,2),\ (1,2,2),\ (1,0,1),\ (1,1,1),\ (1,0,2),\ \ldots
\]
Hence $b=1$, the return length is $n_0=4$, and the residue disk has the center $z_*=(1,0,2)$. Lifting the center and the three unit directions modulo $9$ shows that the affine reduction of the normalized return map is the translation $w\mapsto w+(0,2,2)$. Its order is $n_1=3$, and $a=12$.

\emph{Heights.} The partial product $\prod_{i<k}A(z^{4^i})$ has nonnegative integer coefficients and degree at most $4^k-1$. So $R_k=2^{4^k}=x_k^{-1}$ is a common denominator of $(x_k,x_k^{-1},v_k,U_k)$. The sum of the entries of $v_k$ is at most $\prod_{j\ge0}(1+2x_j)\le\exp\bigl(2\sum_{j\ge0}2^{-4^j}\bigr)<e^2$. The largest cleared coordinate is therefore at most $\max(R_k^2,e^2R_k)\le\exp(3\cdot4^k)$ for every $k\ge0$, and $b_0=3$ serves in Lemma~\ref{lem:ar}, by the last sentence of the first paragraph of its proof. Take $b_1=7$.

\emph{The coefficient.} With $g=1/2<\log2$ one may take $A_*=12Db_1/g=168$, and \eqref{eq:C} gives
\[
 C=1+1+6\cdot4^{12}\cdot168=2+1008\cdot4^{12}=16\,911\,433\,730 .
\]
At three points, namely the radius of convergence of $F$, the disk on which $G^{\pm1}$ exist, and the constant $b_0$, a bound proved directly for this example replaced the general bound of the algorithm. Each quantity used has the property that the proof of Theorem~\ref{th:eff} requires of it, so this $C$ has the property stated there. The residue orbit, the return map modulo $9$, its order and the value of $C$ are reproduced by the script \texttt{baum\_sweet\_period.py} distributed with the source.

\appendix
\section{Independent elementary proofs}\label{app:restricted}
In the first two settings below an analytic germ determines the two-sided estimate directly. In the third, where the system is irregular, a comparison of Puiseux expansions does. The three proofs use the module construction and arithmetic transfer with their own orbit estimates.
\subsection{Baum--Sweet values}\label{app:bs}
\begin{proposition}\label{prop:bs}
Let $b_0=1$ and for $n\ge1$ let $b_n$ be one if every run of zeros in the binary expansion of $n$ has even length, and zero otherwise. For $X(z)=\sum_{n\ge0}b_nz^n$ and every integer $\beta\ge2$,
\[
                         w_n(X(1/\beta))\le16n\qquad(n\ge1).
\]
\end{proposition}
\begin{proof}
The digit rule is finite-state (track the parity of the current zero run and whether an odd run has ended). Prefixes $101$ yield arbitrarily long intervals of zeros, while indices $2^j-1$ give infinitely many ones. Thus the digits are not eventually periodic, so $\xi=X(1/\beta)$ is irrational and hence transcendental by \cite[Theorem~2]{AB}. Its integer part from $b_0$ does not affect this application. The identities $b_{2n+1}=b_n$, $b_{4n}=b_n$, $b_{4n+2}=0$ imply $X(z)=zX(z^2)+X(z^4)$. For $F=(X,X(z^2))^t$, two iterations give the base-four matrix
\[
 B(z)=\begin{pmatrix}1+z^3&z\\z^2&1\end{pmatrix},\qquad \det B=1 .
\]
The ordered product $M(z)=\prod_{i\ge0}B(z^{4^i})$ converges locally uniformly in the disk by summability of the sup norms of the deviations from $\id$. Its determinant is one. With $\alpha=1/\beta$, $t_k=\alpha^{4^k}$ and $R_k=1/t_k$, the analytic row $v(z)=(1,0)M(\alpha)M(z)^{-1}$ agrees at $t_k$ with the rational row of the partial product through step $k-1$. Thus $v(z)F(z)=\xi$ by the identity theorem. The partial product has integer coefficients and degree $\le3\sum_{i=0}^{k-1}4^i=4^k-1$. The single denominator $R_k$ clears $t_k$ and the bounded coordinates of $v(t_k)$.

Use the kernel of evaluation $V\mapsto v(z)$ in $\Q[z,V]$. This quotient is a domain in analytic germs, and every nonzero class evaluates nontrivially at $t_k$ eventually. Use the bases of Lemma~\ref{lem:module}. Fix $s\ge1$, take $d=2s+1$ and choose $l$ with $h_{l+2s}/h_l<(2s+1)/(2s)$. The construction of Proposition~\ref{prop:aux} at contact $N=2sm$ requires at most $2sm h_{l+2s}<(2s+1)(m+1)h_l$ rational equations. Its multiplication identities have rational polynomial coefficients, independently of the field of the analytic row. Clear the fixed denominators of the resulting representatives, of total degree at most $L=m+c_l$. The denominator $R_k$ clears each coordinate of $(t_k,v(t_k))$ separately, so a representative of total degree at most $L$ is cleared by the power $R_k^L$, which is the scale of the heights below. The germ $\sum_{j<d}P_j(z,v(z))\xi^j$ has order $\nu\ge 2sm$ since the basis representatives are analytic after substitution. This order is finite: some row class is nonzero and its specialization at all late $t_k$ belongs to a nonzero rational polynomial in $\xi$. Thus the integer polynomials
\[
 T_k(T)=R_k^L\sum_{j<d} P_j(t_k,v(t_k))T^j
\]
have degrees at most $2s$, heights $\ll R_k^L$, and $|T_k(\xi)|\asymp R_k^{L-\nu}$. Fix $0<\epsilon<1$, choose $m$ so $L\le(1+\epsilon)m$, and put $g=\nu-sL>0$. The $T_k$ are eventually nonconstant because their nonzero integral constant values could not tend to zero.

For primitive irreducible $P\in\Z[T]$ of degree $s$, $H=H(P)$ large, use the first late $k$ with $R_k^g\ge C_0 H^{2s}$. Thus $g\log R_k\le4(2s\log H+\log C_0)$. In the coprime branch the second cofactor contribution of Proposition~\ref{prop:res} is $O(H^{2s}R_k^{-g})<1/2$ upon fixing $C_0$ large. The first term gives an exponent at most $2s-1+8s^2L/g$. In the other branch $P\mid T_k$. The measure bound gives $|(T_k/P)(\xi)|\ll_s H(T_k)$, so $|P(\xi)|\gg R_k^{-\nu}$ and the exponent is at most $8s\nu/g$. Since $sL/g\le(1+\epsilon)/(1-\epsilon)$ and $\nu/g\le2/(1-\epsilon)$, both exponents are at most $16s/(1-\epsilon)$. Finite bounded heights are absorbed into the prefactor. For general integer polynomials the content has modulus at least one and every primitive factor has height at most $2^n\sqrt{n+1}H(P)$ by the measure inequalities. The factor degrees sum to at most $n$. Consequently $w_n(\xi)\le16n/(1-\epsilon)$ for every $\epsilon$, proving the assertion. This limiting step concerns $w_n$ and requires no common prefactor as $\epsilon\downarrow0$. The proposition bounds the exponent $w_n$. It does not assert an inequality $|P(\xi)|\ge c\,H(P)^{-16n}$ with a positive constant $c$ at the endpoint exponent itself.
\end{proof}

\subsection{Positive-spectrum systems}\label{app:positive}
\begin{proposition}\label{prop:pos}
Suppose $F(z)=A(z)F(z^q)$ as in Section~\ref{sec:data}, $A$ is holomorphic at zero, $C=A(0)$ is invertible, and every eigenvalue $\rho$ of $C$ has $\rho/|\rho|$ a root of unity. If $u\in\A(z)^{1\times r}$ and $uF$ has a finite transcendental value $\xi$ at the given algebraic $\alpha$, the bound of Theorem~\ref{th:main} holds.
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:jet}. For $j>0$, $\mathcal D^jA(0)=0$. Thus the constant jet matrix is block diagonal with blocks $q^j C$, which preserve the phase condition. Choose an iteration length $N$ divisible by all phase orders and pass to the $N$-fold iterate of the system. Renaming its matrix $A$, its base $Q$ and its constant matrix $C$, every eigenvalue of $C$ is now positive. Choose the fixed field containing the point, transition, initial row and Taylor coefficients as in Section~\ref{sec:data}, omitting the triangular gauge data.

Set $G_k(z)=A(z)\cdots A(z^{Q^{k-1}})C^{-k}$. Its next right factor differs from $\id$ by $C^k(A(z^{Q^k})-C)C^{-k-1}$. The differences have summable sup norms $O(L^k r^{Q^k})$ on a small closed disk of radius $r<1$. The product norms are bounded by the product of one plus these norms, and telescoping gives uniform convergence. The limit $G$ satisfies $G(0)=\id$ and $G(z)=A(z)G(z^Q)C^{-1}$; the latter follows by passing to the limit in the product split after its first factor. Shift to a smaller disk of invertibility, updating the algebraic row. For $t_k=t_0^{Q^k}$ one obtains $v_k=v_0G(t_0)C^k G(t_k)^{-1}$.

For a fixed polynomial $R(t,v)$ with arbitrary complex coefficients, expand the Jordan blocks of $C^k$ by the binomial formula. Grouping equal pairs gives a finite expression
\[
 R(t_k,v_k)=\sum_{\rho,j}\rho^k k^j H_{\rho,j}(t_k)
\]
with $\rho>0$ and analytic germs $H_{\rho,j}$. Discard zero germs. If any survive, take their smallest order $\nu$, then the largest $\rho$ at that order, then the largest $j$. The corresponding leading coefficient $c$ is nonzero. After division by $t_k^\nu\rho^kk^j$, all higher-order terms are $O(\exp(-\gamma_0 Q^k+O(k+\log k)))$, where $\gamma_0=-\log|t_0|>0$ and terms of equal order with smaller $\rho$ or $j$ tend to zero. The limit is $c$, including for complex $t_0$. Hence every test is eventually zero or nonzero, and every nonzero test has logarithmic rate $-\nu\log|t_0|$ on the whole tail.

The ideal over $K$ of all eventually zero polynomials in $(t_k,v_k)$ is prime: if both factors survive then so does the product. Its quotient contains $K[t]$, and every nonzero class specializes nontrivially eventually. Use this quotient for Lemma~\ref{lem:module} and the contact equations of Proposition~\ref{prop:aux}, with $y=v$, $e=1$ and $x=t$. The arithmetic height estimate for the rational orbit in Lemma~\ref{lem:ar} applies directly. The logarithmic estimate just proved applies to $\sum_jP_j(t,v)\xi^j$ and supplies \eqref{eq:two}. Equations~\eqref{eq:cleared} and \eqref{eq:scale} and both branches of Proposition~\ref{prop:res} then apply with successive scale ratio $Q$. This proof uses finite lists of analytic germs, and makes no inference about cancellation in an irregular triangular product.
\end{proof}

\subsection{An irregular example}\label{app:irregular}
Let $q\ge2$ be an integer and put
\[
 f(z)=\sum_{j\ge0}z^{q^j},\qquad g(z)=\sum_{0\le i<j}z^{q^j-q^i}.
\]
The exponents $q^j-q^i=q^i(q^{j-i}-1)$ are pairwise distinct, so the coefficients of $g$ are $0$ and $1$.
\begin{proposition}\label{prop:irr}
Let $q\ge2$ and $b\ge2$ be integers. The number
\[
 \xi=g(1/b)=\sum_{0\le i<j}b^{-(q^j-q^i)}
\]
is transcendental, and $w_n(\xi)\le4qn$ for every $n\ge1$. For $q=2$ this reads $w_n(\xi)\le8n$.
\end{proposition}
The proof follows that of Proposition~\ref{prop:bs}, except for the two-sided estimate of the values of the auxiliary polynomials, which is Lemma~\ref{lem:irrrate} below. It uses neither Theorem~\ref{th:cut} nor Theorem~\ref{th:fd}. We first describe the system. Its matrix has a pole at the origin, unlike the matrices in Propositions~\ref{prop:bs} and~\ref{prop:pos}.

\paragraph{The system.}
Separating the term with $j=0$ in the series of $f$, and the terms with $i=0$ in the series of $g$, we find
\begin{equation}\label{eq:irrfe}
 f(z)=f(z^q)+z,\qquad g(z)=g(z^q)+z^{-1}f(z^q).
\end{equation}
So $F=(g,f,1)^t$ satisfies $F(z)=A(z)F(z^q)$ with $A(z)=\id+z^{-1}E_{12}+zE_{23}$, and a direct computation with \eqref{eq:irrfe} shows that \eqref{eq:gauge} holds with
\[
 e=1,\qquad G=\id+g\,E_{13}+f\,E_{23},\qquad B(x)=\id+x^{-1}E_{12}.
\]
The matrices $A$ and $A^{-1}$ have no pole other than $0$. Take $x_0=1/b$ and $v_0=(1,0,0)$, so that $\xi=v_0F(x_0)$, and write
\[
 t_k=x_k=b^{-q^k},\qquad R_k=1/t_k=b^{q^k}.
\]
The rows $v_{k+1}=v_kA(t_k)$ are
\[
 v_k=(1,a_k,c_k),\qquad a_k=\sum_{i<k}R_i,\qquad c_k=\sum_{0\le i<j<k}b^{-(q^j-q^i)},
\]
and \eqref{eq:row} reads
\begin{equation}\label{eq:irrrow}
 \xi=c_k+a_kf(t_k)+g(t_k)\qquad(k\ge0).
\end{equation}
This can also be seen directly: the three terms collect the pairs $i<j$ with $j<k$, with $i<k\le j$, and with $k\le i$. Since $R_{k-r}=t_k^{-q^{-r}}$, we have $a_k=\sum_{r=1}^kt_k^{-q^{-r}}$, a sum of powers of $t_k$ whose exponents increase to $0$.

The matrix $B$ cannot be made constant by a change of gauge. That is, there are no invertible matrix $H$ of Puiseux series in $x$ and no invertible constant matrix $C$ with $B(x)H(x^q)=H(x)C$. Indeed, let $h_1$ and $h_2$ be the first two rows of such an $H$, and let the exponents of $H$ lie in $\frac1{N_0}\Z$. The second row of the equation is $h_2(x^q)=h_2(x)C$. So the coefficient of $x^\rho$ in $h_2$ is $C^{-1}$ applied to the coefficient of $x^{\rho/q}$. If $\rho\ne0$, repeating this leads to an exponent $\rho/q^n$ outside $\frac1{N_0}\Z$, and the coefficient is zero. Hence $h_2$ is a constant row, and it is not zero because $H$ is invertible. The first row is $h_1(x)C=h_1(x^q)+x^{-1}h_2$. In the same way the coefficient of $x^{-1/q}$ in $h_1$ is zero. So the coefficient of $x^{-1}$ in $h_1$ is $h_2C^{-1}\ne0$, and then the coefficients of $x^{-q},x^{-q^2},\ldots$ are all different from zero, which is impossible for a Puiseux series. In the usual terminology, the system is not regular singular at the origin.

\begin{lemma}\label{lem:irrindep}
The series $f$ and $g$ are algebraically independent over $\C(z)$.
\end{lemma}
\begin{proof}
Let $\sigma$ be the endomorphism $h(z)\mapsto h(z^q)$ of the field $\C((z))$. By \eqref{eq:irrfe},
\[
 \sigma f=f-z,\qquad\sigma g=g+1-f/z .
\]
We use two remarks. First, let $L\subset\C((z))$ be a subfield with $\sigma(L)\subset L$, let $u\in L$, and let $y\in\C((z))$ be algebraic over $L$ with $\sigma y=y+u$. Then $u=\sigma r-r$ for some $r\in L$. Indeed, let $T^n+pT^{n-1}+\cdots$ be the minimal polynomial of $y$ over $L$. Applying $\sigma$ to its coefficients and replacing $T$ by $T+u$ gives a monic polynomial of degree $n$ over $L$ that vanishes at $y$, hence the same polynomial. The coefficients of $T^{n-1}$ give $\sigma p+nu=p$, and we take $r=-p/n$. Second, if $r\in\C(z)$ then $r(z^q)-r(z)$ has no simple pole at $0$ or at $\infty$: at each of these points it has either no pole or a pole of order $q$ times that of $r$.

Suppose that $f$ is algebraic over $\C(z)$. The first remark, with $L=\C(z)$ and $u=-z$, gives $r\in\C(z)$ with $r(z^q)-r(z)=-z$. This contradicts the second remark at $\infty$. So $f$ is transcendental over $\C(z)$, and $L=\C(z,f)$ is the field of rational functions in $Y=f$ over $\C(z)$, on which $\sigma$ acts by $z\mapsto z^q$, $Y\mapsto Y-z$. Suppose that $g$ is algebraic over $L$. The first remark gives $r\in\C(z)(Y)$ with
\[
 r(z^q,Y-z)-r(z,Y)=1-Y/z .
\]
Write $r=p+r_0$, where $p\in\C(z)[Y]$ and $r_0$ is a fraction whose numerator has smaller degree in $Y$ than its denominator. The substitution preserves both kinds of functions, so $p$ satisfies the same equation, and $p\ne0$. Write $p=\sum_{i\le n}a_i(z)Y^i$ with $a_n\ne0$. If $n=0$ the left side does not contain $Y$. If $n=1$, the coefficients of $Y$ give $a_1(z^q)-a_1(z)=-1/z$, which contradicts the second remark at $0$. If $n\ge2$, the coefficients of $Y^n$ give $a_n(z^q)=a_n(z)$, so $a_n$ is a constant, because the degree of a rational function is multiplied by $q$ under $z\mapsto z^q$. The coefficients of $Y^{n-1}$ then give
\[
 a_{n-1}(z^q)-a_{n-1}(z)=na_nz\quad(n\ge3),\qquad a_1(z^q)-a_1(z)=2a_2z-1/z\quad(n=2),
\]
which contradicts the second remark at $\infty$. So $g$ is transcendental over $\C(z,f)$.
\end{proof}
By \eqref{eq:irrfe} the field generated over $\A(z)$ by the series $g(z^{q^n})$, $n\ge0$, is $\A(z,f,g)$. So $\tau=2$ in \eqref{eq:intro-compare} for the function $g$, and that bound has the exponent $n^2$ for the number $\xi$.

The number $\xi$ is transcendental. Indeed, its digit in base $b$ at the position $r\ge1$ is $1$ if the expansion of $r$ in base $q$ consists of one or more digits $q-1$ followed by zero or more digits $0$, and it is $0$ otherwise. This sequence of digits is $q$-automatic. It contains infinitely many ones, and for $j\ge2$ it has no one strictly between the positions $q^j-q^{j-1}$ and $q^j-q^{j-2}$. So it is not eventually periodic, $\xi$ is irrational, and $\xi$ is transcendental by \cite[Theorem~2]{AB}.

\paragraph{The two-sided estimate.}
For a rational number $v$ we write $t_k^v$ for the positive real power.
\begin{lemma}\label{lem:irrrate}
The values of polynomials along the orbit $(t_k,a_k,c_k)$ have exact asymptotics, as follows.
\begin{enumerate}
\item[\textup{(a)}] Let $D(t,Y)$ be a nonzero polynomial in $Y$ whose coefficients are germs of meromorphic functions of $t$ at $0$. There are $v\in\Q$ and $A_0\in\C^\times$ such that
\[
 D(t_k,a_k)=A_0\,t_k^{\,v}\,(1+o(1))\qquad(k\to\infty).
\]
\item[\textup{(b)}] Let $S\in\C[t,Y,Z]$ be a nonzero polynomial. There are $v\in\Q$ and $A_0\in\C^\times$ such that $S(t_k,a_k,c_k)=A_0\,t_k^{\,v}\,(1+o(1))$ as $k\to\infty$. In particular $S(t_k,a_k,c_k)\ne0$ for all large $k$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(a)} By the theorem of Newton and Puiseux there is an integer $e\ge1$ such that
\[
 D(t,Y)=D_0(t)\prod_{i=1}^{n}\bigl(Y-\rho_i(t)\bigr),
\]
where $D_0$ is a nonzero meromorphic germ and each $\rho_i$ is a convergent Laurent series in $t^{1/e}$. We evaluate at $t=t_k$, with the positive real value of $t_k^{1/e}$, for $k$ large. Since $D_0(t_k)$ is asymptotic to a nonzero constant times an integral power of $t_k$, it is enough to prove that for each $i$ there are a rational number $\rho<0$ and a number $\delta\ne0$ with
\[
 a_k-\rho_i(t_k)=\delta\,t_k^{\rho}\,(1+o(1)).
\]
Fix $i$. For a rational number $x<0$ let $\alpha_x$ be $1$ if $x=-q^{-r}$ for some integer $r\ge1$ and $0$ otherwise, and let $\beta_x$ be the coefficient of $t^x$ in $\rho_i$. Only finitely many $\beta_x$ with $x<0$ are different from zero, while $\alpha_x=1$ for infinitely many $x$. So the set of $x<0$ with $\alpha_x\ne\beta_x$ is not empty. It is contained in the union of $\{-q^{-r}:r\ge1\}$ and a finite set, so it has a least element $\rho$. Put $\delta=\alpha_\rho-\beta_\rho$. Let $k$ be so large that $q^{-k}<|\rho|$. Then the terms of $a_k=\sum_{r\le k}t_k^{-q^{-r}}$ and of $\rho_i(t_k)$ with exponents smaller than $\rho$ cancel, and the terms with exponent $\rho$ contribute $\delta t_k^\rho$. The remaining terms of $a_k$ are at most $k$ in number, and each is at most $t_k^{\rho'}$, where $\rho'$ is the least number of the form $-q^{-r}$ greater than $\rho$. The remaining terms of $\rho_i(t_k)$ are $O(t_k^{\rho''})$ for some $\rho''>\rho$. Since $kt_k^{\rho'-\rho}\to0$, the claim follows.

\textup{(b)} Put $D(t,Y)=S\bigl(t,Y,\xi-g(t)-Yf(t)\bigr)$. Its coefficients are analytic at $0$, and $S(t_k,a_k,c_k)=D(t_k,a_k)$ by \eqref{eq:irrrow}. Let $n$ be the degree of $S$ in $Z$ and $S_n(t,Y)\ne0$ its leading coefficient. As a polynomial in $g$ over $\C(t,Y,f)$, the series $D$ has the leading term $(-1)^nS_n(t,Y)g^n$. By Lemma~\ref{lem:irrindep}, $g$ is transcendental over $\C(t,f)$, hence over $\C(t,f)(Y)$. So $D\ne0$, and \textup{(a)} applies.
\end{proof}
For example, let $q=2$. Then $a_k=t_k^{-1/2}+t_k^{-1/4}+O(kt_k^{-1/8})$, $f(t)=t+O(t^2)$ and $g(t)=O(t)$, so \eqref{eq:irrrow} gives $\xi-c_k=t_k^{1/2}+t_k^{3/4}+o(t_k^{3/4})$ and
\[
 (\xi-c_k)^2-t_k=2\,t_k^{5/4}(1+o(1)).
\]
The leading terms of $(\xi-c_k)^2$ and of $t_k$ cancel, and the rate $5/4$ is not the one suggested by either of them.

\begin{proof}[Proof of Proposition~\ref{prop:irr}]
\emph{The auxiliary polynomials.} Fix $s\ge1$. Let $h_l=\binom{l+2}2$ be the number of monomials $Y^uZ^v$ with $u+v\le l$. Since $h_{l+2s}/h_l\to1$ as $l\to\infty$, we can fix $l$ with $2s\,h_{l+2s}<(2s+1)h_l$. Let $m\ge1$. For $0\le j\le2s$ let $P_j\in\Z[t,Y,Z]$ have degree at most $m$ in $t$ and total degree at most $l$ in $(Y,Z)$, with coefficients to be determined, and write
\[
 \Phi(t,Y,Z)=\sum_{j=0}^{2s}P_j(t,Y,Z)\bigl(g(t)+Yf(t)+Z\bigr)^j=\sum_{u+v\le l+2s}H_{uv}(t)\,Y^uZ^v .
\]
The $H_{uv}$ are power series with rational coefficients, convergent in the unit disk, and they depend linearly on the $(2s+1)(m+1)h_l$ unknown coefficients. The conditions $\ord_0H_{uv}\ge N$ with $N=2sm$ are $2sm\,h_{l+2s}$ homogeneous linear equations with rational coefficients, and $2sm\,h_{l+2s}<(2s+1)(m+1)h_l$. So there are $P_j$, not all zero, which satisfy them. Put
\[
 Q_k(T)=\sum_{j=0}^{2s}P_j(t_k,a_k,c_k)\,T^j\in\Q[T].
\]
By \eqref{eq:irrrow}, $Q_k(\xi)=\Phi(t_k,a_k,c_k)$. This is the construction of Proposition~\ref{prop:aux} for the orbit $(t_k,a_k,c_k)$.

\emph{The two-sided estimate.} The polynomial $S=\sum_jP_j\,\xi^j\in\C[t,Y,Z]$ is not zero, because the $P_j$ have integer coefficients, not all zero, and $\xi$ is transcendental. By Lemma~\ref{lem:irrrate}\textup{(b)} there are $\nu\in\Q$ and $A_0\ne0$ with
\[
 Q_k(\xi)=S(t_k,a_k,c_k)=A_0\,t_k^{\nu}(1+o(1)).
\]
On the other hand $R_i\le R_{i+1}/2$ gives $0<a_k\le2R_{k-1}\le2R_k^{1/2}$ for $k\ge1$, we have $0\le c_k\le\xi\le1$, and $|H_{uv}(t_k)|\le Ct_k^N$. Hence $|Q_k(\xi)|=|\Phi(t_k,a_k,c_k)|\le C\,t_k^{N-(l+2s)/2}$, and therefore
\[
 \nu\ge2sm-s-\tfrac l2 .
\]

\emph{Integrality and heights.} The number $a_k$ is an integer, and $R_kc_k$ is an integer because $q^j-q^i<q^k$ for $i<j<k$. So for $i\le m$ and $u+v\le l$ the number $R_k^{m+l}\,t_k^{i}a_k^{u}c_k^{v}$ is an integer, of absolute value at most $R_k^{m+l}a_k^u\le2^lR_k^{m+3l/2}$. Put
\[
 T_k=R_k^{m+l}Q_k,\qquad L=m+2l,\qquad\nu_*=\nu+l .
\]
Then $T_k\in\Z[T]$ has degree at most $2s$, and
\[
 H(T_k)\le C\,R_k^{L},\qquad|T_k(\xi)|=|A_0|\,R_k^{L-\nu_*}(1+o(1)).
\]
Moreover
\[
 \vartheta:=\nu_*-sL\ \ge\ sm-s-2sl+\tfrac l2 .
\]
Fix $\epsilon\in(0,1)$. The lower bound for $\vartheta$ does not depend on the choice of the $P_j$, and $L=m+2l$. So we can choose $m$ so large that $\vartheta>0$ and $sL/\vartheta\le1+\epsilon$. From now on $m$ and the $P_j$ are fixed, and the constants $C$ and $c$ below do not depend on $k$ or on the polynomial $P$. Since $L-\nu_*=-\vartheta-(s-1)L<0$, the numbers $T_k(\xi)$ tend to $0$, and they are different from zero for large $k$. A nonzero integer has absolute value at least $1$. So $T_k$ is not constant for large $k$, say for $k\ge k_0$.

\emph{The resultant argument.} Let $P\in\Z[T]$ be primitive and irreducible of degree $s$, and let $H=H(P)$ be large. Let $k$ be the least integer with $k\ge k_0$ and $R_k^{\vartheta}\ge C_0H^{2s}$, where the constant $C_0$ is chosen below. Since $R_k=R_{k-1}^q$, we have for large $H$
\[
 C_0H^{2s}\le R_k^{\vartheta}\le(C_0H^{2s})^q .
\]
Put $e=\deg T_k$, so that $1\le e\le2s$. If $P$ does not divide $T_k$, the resultant of $P$ and $T_k$ is a nonzero integer, and the expansion of the Sylvester determinant used in the proof of Proposition~\ref{prop:res} gives
\[
 1\le C\bigl(H^{e-1}H(T_k)^s\,|P(\xi)|+H^{e}H(T_k)^{s-1}\,|T_k(\xi)|\bigr).
\]
The second term is at most $CH^{2s}R_k^{(s-1)L+L-\nu_*}=CH^{2s}R_k^{-\vartheta}\le C/C_0$, which is less than $1/2$ for a suitable $C_0$. Then, since $R_k^{sL}=(R_k^\vartheta)^{sL/\vartheta}$,
\[
 |P(\xi)|\ge c\,H^{-(2s-1)}R_k^{-sL}\ge c\,H^{-(2s-1)-2qs\cdot sL/\vartheta}\ge c\,H^{-(2s-1)-2qs(1+\epsilon)} .
\]
If $P$ divides $T_k$, write $T_k=PV$ with $V\in\Z[T]$. As in the proof of Proposition~\ref{prop:res}, the multiplicativity of the Mahler measure and $M(P)\ge1$ give $|V(\xi)|\le C\,H(V)\le C\,H(T_k)\le C\,R_k^L$. So
\[
 |P(\xi)|=\frac{|T_k(\xi)|}{|V(\xi)|}\ge c\,R_k^{-\nu_*}\ge c\,H^{-2qs\,\nu_*/\vartheta}\ge c\,H^{-2qs(2+\epsilon)},
\]
because $\nu_*/\vartheta=1+sL/\vartheta\le2+\epsilon$. In both cases $|P(\xi)|\ge c\,H(P)^{-(4q+2q\epsilon)s}$. After decreasing $c$ this holds for every primitive irreducible $P\in\Z[T]$ of degree $s$, since only finitely many have bounded height and none vanishes at $\xi$.

\emph{Conclusion.} As at the end of the proof of Proposition~\ref{prop:bs}, a nonzero integer polynomial of degree at most $n$ is the product of its content and of primitive irreducible factors of height at most $2^n\sqrt{n+1}\,H(P)$, whose degrees have sum at most $n$. Hence $|P(\xi)|\ge c_{n,\epsilon}H(P)^{-(4q+2q\epsilon)n}$ for every such polynomial $P$, so that $w_n(\xi)\le(4q+2q\epsilon)n$ for every $\epsilon\in(0,1)$. As in Proposition~\ref{prop:bs}, this bounds the exponent $w_n$ and asserts no inequality with the exponent $4qn$ itself.
\end{proof}

\section{Independent proof of the fixed-degree estimate}\label{app:fdproof}
This appendix proves Theorem~\ref{th:fd}, in the notation $F=(f_1,\ldots,f_n)^t$, $\alpha$, $L$ and $P$ of its statement. We give a derivation from the published projective intersection inequalities of Nesterenko. His use of an actual contact order for fixed auxiliary degree in \cite[\S3, (22)--(29)]{N87} is relevant here. We allow relations among both functions and values, and a coupled system. No upper bound for a functional multiplicity enters. Apart from that statement and the recursion of Section~\ref{sec:data}, the notation of this appendix is its own: letters such as $D$, $N$, $M$, $a$, $b$, $e$, $m$, $r$ and $Q_k$ have the meanings given below, not those of Sections~\ref{sec:data}--\ref{sec:consequences}.

\subsection{Projective intersection inequalities}
Use $m$-dimensional projective space, a representative $w$ of norm $\|w\|_\infty=1$, and Nesterenko's integral eliminant. For an integral homogeneous unmixed ideal $I$ with $I\cap\Z=0$ and nonempty generic projective cycle, set $r=m+1-\htp I$, so the projective dimension is $r-1$. Write $d_I$ for the degree of its eliminant in one hyperplane block, $h_I$ for the log of the maximum absolute coefficient, and $\ell_I=-\log|I(w)|$. Here $|I(w)|$ is the maximum coefficient modulus after substituting $S_j w$ in the blocks, with independent generic skew-symmetric matrices $S_j$. Write $\rho_I$ for the minimum of $\|w\wedge v\|_\infty/\|v\|_\infty$ on the complex projective zero locus. Take $-\log0=+\infty$. For an unnormalized representative $\omega$, the specialized eliminant coefficient norm is divided by $\|\omega\|_\infty^{r d_I}$, and a homogeneous $Q$ of degree $e$ is evaluated as $|Q(\omega)|/\|\omega\|_\infty^e$. Here $\htp$ denotes Krull height in $\Z[X_0,\ldots,X_m]$. The geometric dimension is that of the generic projective cycle over $\Q$. These choices agree with \cite[\S\S1--2]{N87}.

\begin{proposition}[Projective intersection estimates]\label{prop:nest}
With the preceding conventions the following estimates hold, with $C_m$ depending only on the ambient dimension. The horizontal associated primes $\mathfrak p_i$ with multiplicities $b_i$ satisfy
\begin{align}
 \sum b_i d_i&=d_I,&
 \sum b_i h_i&\le h_I+C_m d_I,&
 \sum b_i\ell_i&\ge\ell_I-C_m d_I .\label{eq:decomp}
\end{align}
In addition,
\begin{equation}
 d_I\log\rho_I\le -\ell_I/r+3m^3 d_I .
 \label{eq:dist}
\end{equation}
Here the indices range over the horizontal components and $b_i$ are their eliminant exponents.

For a nonzero horizontal homogeneous prime $\mathfrak p$ of parameter $r\ge1$, take $0<X\le\ell_{\mathfrak p}$, a nonzero integral homogeneous form $Q$ of positive degree $e$, and $u=-\log|Q(w)|<\infty$. Put $S=\min(X,-\tfrac12\log\rho_{\mathfrak p})$. Suppose
\[
 h(Q)+(2m+2)\log(e+1)\le u\le S,\qquad \sigma=S/u,\qquad h(Q)=\log H(Q).
\]
With $E=e h_{\mathfrak p}+d_{\mathfrak p}h(Q)+C_m e d_{\mathfrak p}$, the intersection estimates give
\begin{align}
 r=1 &: \qquad X/(2\sigma)\le E,\nonumber\\
 r\ge2 &: \qquad d_J\le e d_{\mathfrak p},\quad h_J\le E,\quad
                 \ell_J\ge X/(2\sigma)-E \label{eq:intersection}
\end{align}
for an unmixed intersection ideal $J$ of parameter $r-1$. \end{proposition}
\begin{proof}[Sources and application of the intersection inequalities]
The three displays have separate sources, read in the normalization fixed before the proposition: \eqref{eq:decomp} is the decomposition estimate of \cite{N85,N87}, \eqref{eq:dist} is the distance estimate \cite[Lemma~6]{N87}, and \eqref{eq:intersection} combines \cite[Lemmas~2, 4 and~5]{N87} in the form restated by Becker \cite[\S1, Lemma~3]{Becker91}. The paragraphs below give the locations and check the hypotheses in each case.

Nesterenko proves the primary decomposition estimate in \cite[Proposition~2, pp.~433--434]{N85} and restates it in \cite[\S2, Proposition~2, pp.~548--549]{N87}. Becker cites the former in \cite[Lemma~2]{Becker91}. The estimate has errors $m^2d_I$ and $m^3d_I$ and includes the log modulus of a nonzero integer content on the sum side. Dropping that nonnegative term gives \eqref{eq:decomp}. Nesterenko's Lemma~6 \cite[p.~552]{N87} gives \eqref{eq:dist} with distance taken over the complex locus. The height inequality for the cut has mixed terms $e h_{\mathfrak p}+d_{\mathfrak p} h(Q)$ and additional cost $m(r+1)e d_{\mathfrak p}$ \cite[Lemma~2, p.~549]{N87}; see also \cite[proof of Proposition~3, pp.~440--441]{N85}.

For the next hypersurface the published formulation in Becker \cite[\S1, Lemma~3, (2)--(3) and following display]{Becker91} requires
\[
 |\mathfrak p(w)|\le e^{-X},\qquad
 0<|Q(w)|\le H(Q)^{-1}(e+1)^{-(2m+2)},\qquad S=\sigma u,\quad \sigma\ge1.
\]
These conditions are exactly the inequalities above in normalized coordinates. To check properness, choose a closest zero $v$ with $\|v\|_\infty=|v_j|=1$ and set $v'=(w_j/v_j)v$. Then $\|v'\|_\infty\le1$ and $\|w-v'\|_\infty\le\rho_{\mathfrak p}$. For $\rho_{\mathfrak p}>0$, if $Q$ vanished on the locus, it would vanish at $v'$ by homogeneity. Telescoping each monomial bounds $|Q(w)|$ by $\rho_{\mathfrak p}H(Q)e(e+1)^m$, since the first $m$ exponents determine the last. This is at most $\rho_{\mathfrak p}H(Q)(e+1)^{2m+1}$. This forces $|Q(w)|^2<\rho_{\mathfrak p}$, contrary to $u\le-\tfrac12\log\rho_{\mathfrak p}$.

Use the loss $X/(2\sigma)$ of \cite[Lemma~5, (11) and its proof on pp.~551--552]{N87}. For $\rho_{\mathfrak p}>0$ and $S=X$, the maximum of the two normalized small values is $e^{-u}$, since $\ell_{\mathfrak p}\ge X\ge u$. The estimate of \cite[Lemma~2, p.~549]{N87} gives the loss $u=X/\sigma$.

\emph{Incident point.} If $\rho_{\mathfrak p}=0$, the point $w$ lies on the projective locus, so $|\mathfrak p(w)|=0$ and $Q(w)\ne0$ gives $Q\notin\mathfrak p$. Apply the proper-section estimate of \cite[Lemma~2 and proof of (12)]{N87} directly. The maximum entering that estimate is $|Q(w)|$, giving loss $u$ with error at most $e h_{\mathfrak p}+d_{\mathfrak p}h(Q)+6m^2e d_{\mathfrak p}$. Thus $\ell_J\ge u-E$ for $r\ge2$, and $u\le E$ in the terminal case $r=1$. Section~\ref{sec:lastcut} uses $X=u$ and $\sigma=1$. The weaker loss $u/2$ suffices there.

When $S<X$ we have $\rho_{\mathfrak p}>0$ and $e^{-u}=\rho_{\mathfrak p}^{1/(2\sigma)}$. This bounds $|Q(w)|$ by the same power of the distance to every zero. Nesterenko's distance estimate \cite[Lemma~4, p.~550]{N87} applies with $\mu=1/(2\sigma)$ and yields the loss $\mu\ell_{\mathfrak p}\ge X/(2\sigma)$. The log-value error in either branch is bounded by the mixed terms plus $8m^2e d_{\mathfrak p}$. For $r=1$ the nonzero integral eliminant has modulus at least one. For $r\ge2$ the proper section has a nonempty generic projective cycle. None of these intersection statements imposes algebraic independence on the coordinates of $w$.
\end{proof}

\subsection{Transport of a single auxiliary form}
Use forward orientation $F(z^q)=A(z)F(z)$. A fixed number field $K$ contains the system, point and all the Taylor coefficients by scalar elimination and the recursion of Section~\ref{sec:data}. Write $t=\trdeg_{\A(z)}\A(z,F)$ and $t_\alpha=\trdeg_{\A}\A(F(\alpha))$. One has $t_\alpha\le t$: for any $t+1$ coordinates divide a polynomial functional relation by the largest common power of $z-\alpha$ in its coefficients and specialize at the regular point. If $n=t$ the inequality follows from the number of coordinates. Regularity gives analytic values by iteration from the small disk. If $t_\alpha=0$, a fixed integer clears denominators of the algebraic tuple. Its $L$-th power clears $P(F(\alpha))$ at degree $L$; all conjugates of the integral numerator are $O_L(H(P))$. The norm proves the claim. If $t=0$, then $t_\alpha=0$ by specialization and this finishes the proof. For every $t\ge1$ we now construct the rank bounds, even if $t_\alpha=0$. The nonvanishing used below is that of a functional auxiliary at sufficiently late orbit points near zero. It requires no independent coordinates at $\alpha$.

Reorder so $f_1,\ldots,f_t$ are algebraically independent over $\A(z)$. The functions $z^i f_1^{j_1}\cdots f_t^{j_t}$, $0\le i\le N$, $\sum j_\ell\le N$, are linearly independent over $K$. Annihilate the first $(N+1)\binom{N+t}{t}-1$ Taylor coefficients in a nontrivial linear combination. Clearing one denominator and homogenizing in $V=(1,F)$ gives $R_0(z,X)\in\OK[z,X]$ of $X$-degree $N$, $z$-degree at most $N$. The nonzero analytic $R(z)=R_0(z,V(z))$ has order $v_N\ge c_t N^{t+1}$ and $v_N<\infty$. Fix one such combination at each $N$.

Let $M(z)=a(z)\diag(1,A(z))$ be polynomial integral, using a common reduced denominator and constant clearing so $a$ has no zero on the orbit. Define $R_{k+1}(z,X)=R_k(z^q,M(z)X)$. Homogeneity gives
\[
 R_k(z,V(z))=\left(\prod_{i<k}a(z^{q^i})\right)^N R(z^{q^k}).
\]
In this paragraph products indexed by $i<k$ start at zero. Choose an integer $C_0>1+\deg M/(q-1)$. Since $\deg_z R_{k+1}\le q\deg_z R_k+N\deg M$, iteration gives $\deg_z R_k\le Nq^k+N(\deg M)(q^k-1)/(q-1)\le D_k=C_0Nq^k$. The coefficient $\ell^1$-norm after any embedding is at most $\|R_0\|_1 C^{Nk}$ with the maximum taken over conjugates, since substituted linear forms have bounded length and $z\mapsto z^q$ preserves length. In particular arbitrary growth of $\|R_0\|_1$ with $N$ costs only a fixed additive constant when $k$ varies.

Choose $b\ge1$ with $b\alpha\in\OK$, an integral primitive element $\theta$ of $K$, and $i_0\ge1$ with $i_0\OK\subseteq\Z[\theta]$. The coefficients of $i_0 b^{D_k} R_k(\alpha,X)$ belong to $\Z[\theta]$ and have conjugate moduli bounded by $\exp(C_1 N q^k+O_N(1))$ by the length bound, including the factor $\max(1,|\tau\alpha|)^{D_k}$ at each embedding $\tau$. Expand the coefficients on $1,\theta,\ldots,\theta^{e_0-1}$ with $e_0=[K:\Q]$. A fixed inverse Vandermonde matrix bounds their integer coordinates by the same estimate up to a constant. Replace each $\theta^j X^I$ by $Z^j X_0^{e_0-1-j}X^I$. The resulting integer form $Q_k$ on $\mathbb P^m$, $m=n+1$, has degree $N+e_0-1$. At $W=(1,F(\alpha),\theta)$ its value is exactly $i_0 b^{D_k}R_k(\alpha,V(\alpha))$.

Put $w=W/\|W\|_\infty$, $\gamma_\alpha=-\log|\alpha|$ and $j_0=\ord_0 a$. Since $a(z)=a_*z^{j_0}(1+O(z))$, the log modulus of the product of $a$ along the first $k$ orbit points equals $-\gamma_\alpha j_0(q^k-1)/(q-1)+O(k+1)$. The error from the analytic units on the tail is summable. The log modulus of $R(\alpha^{q^k})$ is $-v_N\gamma_\alpha q^k+O_N(1)$ eventually. Thus
\[
 u_k=-\log|Q_k(w)|=\lambda_Nq^k+o_N(q^k),\qquad
 \lambda_N=\gamma_\alpha(v_N+j_0N/(q-1))-C_0N\log b .
\]
The projective normalization contributes a constant at fixed $N$. For sufficiently large $N$, on a tail depending on $N$,
\begin{equation}
 e_k=\deg Q_k\ll N,\quad h(Q_k)\ll Nq^k,\quad
 u_k\gg N^{t+1}q^k,\quad u_k<u_{k+1}\le2q u_k .
 \label{eq:auxfd}
\end{equation}
The constants in these four bounds are independent of $N$. Increase the lower bound for $N$ to have $h(Q_k)+(2m+2)\log(e_k+1)<u_k$. For fixed such $N$ every sufficiently large $S$ admits $u_k\le S<u_{k+1}$, giving $\sigma=S/u_k\le2q$. No assertion about the size of the initial tail uniformly in $N$ is used.

\subsection{Intersection induction}
For $1\le s\le t$ put $\nu_s=s/(t-s+1)$. We prove that there exists $K_s$ independent of the integer degree cap $D\ge1$ such that for each $D$ there is $Y_0(s,D)$ with
\begin{equation}
 \ell_I\le K_s D^{\nu_s}(h_I+Yd_I/D)
 \quad(r=s,\ d_I\le D,\ h_I\le Y,\ Y\ge Y_0(s,D)).
 \label{eq:profile}
\end{equation}
The degree--height profile \eqref{eq:profile} follows the rank induction of Nesterenko \cite[\S3]{N87} and Becker \cite[Theorem~3, (1)]{Becker91}. In his (1) put $r=s$, replace the functional dimension $m$ by $t$, and take his degree parameter $B=D^{1/(t-s+1)}$ and $\log H=Y/B^{t-s}$. Up to fixed factors the two terms become $B^s h_I$ and $B^sYd_I/D$. Here the coupled functions may satisfy relations. The independent functional subtuple supplies contact, and the full system transports the resulting form. At fixed auxiliary degree its actual finite order suffices; the height threshold may depend on that degree. All ideals here have the hypotheses of \eqref{eq:decomp}. Write $a=1/(2t+2)$ and $c=1/(t-s+1)$. Induct in increasing $s$. Take $K=K_s$ large in terms of the fixed data and $K_{s-1}$ if $s>1$. Fix $D$ next. Throughout the subsequent limit in $Y$ keep the auxiliary degree fixed at $N=\lfloor K^aD^c\rfloor$, with $N\ge K^aD^c/2$ above the lower bound in \eqref{eq:auxfd}. If \eqref{eq:profile} fails for unbounded $Y$ at this $D$, \eqref{eq:decomp} gives, for each sufficiently large violation, a horizontal prime $\mathfrak p$ with
\[
 \ell_{\mathfrak p}>X=(K/2)D^{\nu_s}(h_{\mathfrak p}+Yd_{\mathfrak p}/D),
 \qquad d_{\mathfrak p}\le D,\quad h_{\mathfrak p}\le2Y.
\]
Indeed the reverse inequalities for all the components would sum to the asserted bound with leading constant $K/2$ and errors $O_m((1+KD^{\nu_s})d_I)$, absorbed since $Y/D\to\infty$. The prime is nonzero because $s\le t\le n<m+1$. The extraction also covers an infinite $\ell_I$.

For $S=\min(X,-\tfrac12\log\rho_{\mathfrak p})$, \eqref{eq:dist} gives $-\tfrac12\log\rho_{\mathfrak p}\ge X/(2s d_{\mathfrak p})-3m^3/2$. Since $X/d_{\mathfrak p}\ge(K/2)D^{\nu_s-1}Y$, we have $S\to\infty$ at this fixed $D$. Choose $k$ by \eqref{eq:auxfd}. Here $Q_k$ is integral homogeneous of positive degree, its value is nonzero, and its height plus $(2m+2)\log(e_k+1)$ is strictly below $u_k$. The choice $u_k\le S<u_{k+1}$ gives $1\le\sigma=S/u_k\le2q$. The prime satisfies $0<X<\ell_{\mathfrak p}$. These verify the cut hypotheses, and $q^k\ll X/N^{t+1}$. The mixed cost is $E\ll N(h_{\mathfrak p}+q^k d_{\mathfrak p})$. Dividing the summands by $X$ gives
\[
 \frac{Nh_{\mathfrak p}}X\ll K^{a-1}D^{c-\nu_s}\le K^{a-1}O(1),
 \qquad \frac{Nq^k d_{\mathfrak p}}X\ll D/N^t\ll K^{-at}.
\]
Here $tc\ge1$ and $\nu_s\ge c$. Choose $K$ with $E<X/(4\sigma)$. At $s=1$ this contradicts the terminal inequality. At $s\ge2$ obtain an ideal $J$ satisfying
\[
 d_J\ll Nd_{\mathfrak p},\quad h_J\ll N(h_{\mathfrak p}+q^k d_{\mathfrak p}),
 \qquad \ell_J\ge X/(4\sigma).
\]
Because $X\ll KD^{\nu_s}Y$ and $\nu_s+1=(t+1)c$, one has $q^kD\ll K^{1-a(t+1)}Y=K^{1/2}Y$. Use caps $D'=\lceil C_2ND\rceil$ and $Y'=C_3K^{1/2}NY$ with sufficiently large fixed $C_2,C_3$. They bound $d_J,h_J$, respectively. At the fixed $D'$ the threshold in the previous induction step is eventually surpassed. Substitution in \eqref{eq:profile} at $s-1$ gives
\[
 \ell_J\ll K_{s-1}K^{1/2}N^{\nu_{s-1}+1}D^{\nu_{s-1}}
                 (h_{\mathfrak p}+Yd_{\mathfrak p}/D).
\]
Here $Y'd_J/D'\ll K^{1/2}NYd_{\mathfrak p}/D$. Since
\[
 \nu_{s-1}+c(\nu_{s-1}+1)=\nu_s,\qquad
 a(\nu_{s-1}+1)=1/(2(t-s+2))\le1/4,
\]
division by $X$ gives an upper bound $O(K_{s-1}K^{-1/4})$. Choose $K$ so that this is less than $1/(8q)$, contradicting the lower bound for $\ell_J$. All implied constants in this induction are independent of $K,D,Y$ and the selected prime. The impossibility of violations at unbounded $Y$ establishes~exactly~\eqref{eq:profile}.

\paragraph{Consequence for specialization.} Let $\mathfrak p_0$ be the kernel of evaluation $X_i\mapsto W_i T$ in $\C[T]$ on the integral homogeneous coordinate ring. It is a horizontal prime of parameter $t_\alpha+1$: the fraction field over $\Q$ of the image is $\Q(F(\alpha),\theta)(T)$. It is nonzero because the homogenized minimal polynomial of $\theta$ belongs to it. Its degree and height are fixed; $\rho_{\mathfrak p_0}=0$ and $\ell_{\mathfrak p_0}=+\infty$ since all the substituted hyperplanes pass through $w$. If $t_\alpha<t$, the same prime would have parameter $s=t_\alpha+1\le t$. Fix $D\ge\max(1,d_{\mathfrak p_0})$ and then a finite $Y$ above its height and the threshold in \eqref{eq:profile}. The finite right side would bound $\ell_{\mathfrak p_0}=+\infty$. This gives $t_\alpha=t$ for $t\ge1$, including the exclusion of $t_\alpha=0$; equality for $t=0$ was immediate. This is the regular-point equality of Nishioka \cite[Theorem~1]{AF23}, obtained here as a consequence. For the arithmetic estimate the algebraic case was settled by a norm, and otherwise the final cut uses only $1\le t_\alpha\le t$.

\subsection{Cut by the given polynomial}\label{sec:lastcut}
For $0<d=\deg P\le L$ let $u=-\log|P^h(w)|$ using ordinary homogenization. If $u\le h(P)+(2m+2)\log(d+1)+1$, the claimed bound follows. Otherwise $P^h$ is integral of positive degree with $H(P^h)=H(P)$ and $P^h(w)\ne0$. For the incident prime $\mathfrak p_0$ take $X=u>0$. The effective minimum is then $S=X$ and $\sigma=S/u=1$. The incident-point argument in Proposition~\ref{prop:nest} applies to $P^h$ directly; we retain the weaker loss in \eqref{eq:intersection}. This gives a rank-parameter $t_\alpha$ ideal $J$ with
\[
 d_J\le d_{\mathfrak p_0}L,\quad h_J\le E,\quad
 \ell_J\ge u/2-E,\qquad E\le C_W(L+h(P)).
\]
Use \eqref{eq:profile} with $D=\max(1,d_{\mathfrak p_0}L)$ and $Y=\max(1,Y_0(t_\alpha,D),C_W(L+h(P)))$. Then $u\le2E+4K_{t_\alpha}D^{\nu_{t_\alpha}}Y$. For fixed $L$ the right side is affine-majorized in $\log H(P)$. Finally $-\log|P(F(\alpha))|=u-d\log\|W\|_\infty\le u$. Nonzero integer constants are immediate. This proves Theorem~\ref{th:fd}.

\section*{Acknowledgments}
Several generative AI systems were used substantially in developing and checking the arguments, in writing the text, and in preparing the programs and a partial Lean formalization. The author is responsible for all content.

\filbreak
\begingroup\makeatletter\@itempenalty\@M\interlinepenalty\@M\makeatother

\endgroup

\begin{thebibliography}{10}

\bibitem{AB}
Boris Adamczewski and Yann Bugeaud.
\newblock On the complexity of algebraic numbers {I}. {E}xpansions in integer
  bases.
\newblock {\em \href{https://annals.math.princeton.edu/2007/165-2/p04}{Ann. of
  Math. (2)}}, 165:547--565, 2007.

\bibitem{AB11}
Boris Adamczewski and Yann Bugeaud.
\newblock Nombres r{\'e}els de complexit{\'e} sous-lin{\'e}aire: mesures
  d'irrationalit{\'e} et de transcendance.
\newblock {\em \href{https://doi.org/10.1515/CRELLE.2011.061}{J. Reine Angew.
  Math.}}, 658:65--98, 2011.

\bibitem{AF18}
Boris Adamczewski and Colin Faverjon.
\newblock M{\'e}thode de {Mahler}, transcendance et relations lin{\'e}aires:
  aspects effectifs.
\newblock {\em \href{https://www.numdam.org/item/JTNB_2018__30_2_557_0/}{J.
  Th{\'e}or. Nombres Bordeaux}}, 30(2):557--573, 2018.

\bibitem{AF23}
Boris Adamczewski and Colin Faverjon.
\newblock A new proof of {Nishioka}'s theorem in {Mahler}'s method.
\newblock {\em \href{https://doi.org/10.5802/crmath.458}{C. R. Math. Acad. Sci.
  Paris}}, 361:1011--1028, 2023.

\bibitem{AF25}
Boris Adamczewski and Colin Faverjon.
\newblock Algebraic independence measures for values of {$E$}-functions and
  {$M$}-functions, 2025.
\newblock Preprint,
  \href{https://arxiv.org/abs/2502.09999v1}{arXiv:2502.09999v1}.

\bibitem{AF26}
Boris Adamczewski and Colin Faverjon.
\newblock A {Liouville}-type inequality for values of {Mahler} {$M$}-functions,
  2026.
\newblock Preprint,
  \href{https://arxiv.org/abs/2604.08208v1}{arXiv:2604.08208v1}.

\bibitem{Amou}
Masaaki Amou.
\newblock An improvement of a transcendence measure of {Galochkin} and
  {Mahler}'s {$S$}-numbers.
\newblock {\em \href{https://doi.org/10.1017/S1446788700032912}{J. Austral.
  Math. Soc. Ser. A}}, 52:130--140, 1992.

\bibitem{Becker91}
Paul-Georg Becker.
\newblock Effective measures for algebraic independence of the values of
  {Mahler} type functions.
\newblock {\em \href{https://doi.org/10.4064/aa-58-3-239-250}{Acta Arith.}},
  58(3):239--250, 1991.

\bibitem{ESS}
Jan-Hendrik Evertse, Hans~Peter Schlickewei, and Wolfgang~M. Schmidt.
\newblock Linear equations in variables which lie in a multiplicative group.
\newblock {\em \href{https://annals.math.princeton.edu/2002/155-3/p04}{Ann. of
  Math. (2)}}, 155(3):807--836, 2002.

\bibitem{FP}
Colin Faverjon and Marina Poulet.
\newblock Computing basis of solutions of any {Mahler} equation, 2025.
\newblock Preprint,
  \href{https://arxiv.org/abs/2511.18877v1}{arXiv:2511.18877v1}.

\bibitem{FRH}
Colin Faverjon and Julien Roques.
\newblock Hahn series and {Mahler} equations: algorithmic aspects.
\newblock {\em \href{https://doi.org/10.1112/jlms.12945}{J. Lond. Math. Soc.
  (2)}}, 110:e12945, 2024.
\newblock \href{https://arxiv.org/abs/2412.04928v1}{arXiv:2412.04928v1}.

\bibitem{FR}
Colin Faverjon and Julien Roques.
\newblock A purity theorem for {Mahler} equations.
\newblock {\em \href{https://doi.org/10.1112/plms.70119}{Proc. Lond. Math. Soc.
  (3)}}, 132(1):e70119, 2026.
\newblock \href{https://arxiv.org/abs/2512.10661v1}{arXiv:2512.10661v1}.

\bibitem{Gal}
A.~I. Galochkin.
\newblock Transcendence measure of values of functions satisfying certain
  functional equations.
\newblock {\em \href{https://doi.org/10.1007/BF01143003}{Math. Notes}},
  27:\href{https://www.mathnet.ru/eng/mzm6534}{83--88}, 1980.

\bibitem{GX}
Dragos Ghioca and Junyi Xie.
\newblock The dynamical {Mordell--Lang} conjecture for skew-linear self-maps.
\newblock {\em \href{https://doi.org/10.1093/imrn/rny211}{Int. Math. Res. Not.
  IMRN}}, 2020(21):7433--7453, 2020.
\newblock With an
  \href{https://personal.math.ubc.ca/~dghioca/papers/DML-2-final.pdf}{appendix
  by Michael Wibmer}.

\bibitem{N85}
Yu.~V. Nesterenko.
\newblock On algebraic independence of algebraic powers of algebraic numbers.
\newblock {\em \href{https://doi.org/10.1070/SM1985v051n02ABEH002868}{Math.
  USSR-Sb.}}, 51:\href{https://www.mathnet.ru/eng/sm2030}{429--454}, 1985.

\bibitem{N87}
Yu.~V. Nesterenko.
\newblock On a measure of the algebraic independence of the values of certain
  functions.
\newblock {\em \href{https://doi.org/10.1070/SM1987v056n02ABEH003051}{Math.
  USSR-Sb.}}, 56:\href{https://www.mathnet.ru/eng/sm2175}{545--567}, 1987.
\newblock Russian original, 1985.

\bibitem{Poonen}
Bjorn Poonen.
\newblock {$p$}-adic interpolation of iterates.
\newblock {\em \href{https://math.mit.edu/~poonen/papers/p-iteration.pdf}{Bull.
  Lond. Math. Soc.}}, 46(3):525--527, 2014.

\bibitem{Stacks}
{The Stacks Project Authors}.
\newblock The {Stacks Project}, {C}ommutative {A}lgebra.
\newblock \href{https://stacks.math.columbia.edu/tag/00K1}{Proposition 10.58.7
  (00K1)} and \href{https://stacks.math.columbia.edu/tag/00K2}{Example 10.58.9
  (00K2)}.

\end{thebibliography}
\end{document}